%% file: paper/compact.tex
\documentclass{article}
\usepackage{times}
\usepackage[T1]{fontenc}
\usepackage{microtype,graphicx,booktabs}
\usepackage{xcolor}
\definecolor{ink}{HTML}{15334C}
\definecolor{ocean}{HTML}{006F70}
\definecolor{clay}{HTML}{A74C24}
\usepackage[hyperfootnotes=false]{hyperref}
\usepackage{bookmark}

\ifdefined\ICMLReview
  \usepackage{icml2027}
\else
  \usepackage[preprint]{icml2027}
\fi
\usepackage{amsmath,amssymb,mathtools,amsthm,bm}
\usepackage{enumitem}
\usepackage[capitalize,noabbrev]{cleveref}
\hypersetup{colorlinks=true,citecolor=ocean,linkcolor=ink,urlcolor=ocean,
 pdfsubject={Statistical learning theory and arithmetic tensor geometry}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\ifdefined\newcounteralias
\newcounteralias{lemma}{theorem}
\newcounteralias{proposition}{theorem}
\newcounteralias{corollary}{theorem}
\else
\usepackage{aliascnt}
\newaliascnt{lemma}{theorem}
\newaliascnt{proposition}{theorem}
\newaliascnt{corollary}{theorem}
\fi
\newtheorem{lemma}[lemma]{Lemma}
\newtheorem{proposition}[proposition]{Proposition}
\newtheorem{corollary}[corollary]{Corollary}
\theoremstyle{definition}

\ifdefined\aliascntresetthe
 \aliascntresetthe{lemma}
 \aliascntresetthe{proposition}
 \aliascntresetthe{corollary}
\fi
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\theoremstyle{remark}

\crefname{section}{Section}{Sections}
\crefname{appendix}{Appendix}{Appendices}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\fn}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\e}{\mathrm e}

\newcommand{\fig}[2]{\includegraphics[width=#1]{figures/#2.pdf}}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\renewcommand{\today}{December 2026}
\icmltitlerunning{When Do Larger Candidate Sets Require Higher-Dimensional Embeddings?}
\makeatletter
\ifdefined\ispreprint
\renewcommand{\printAffiliationsAndNotice}[1]{%
  \global\icml@noticeprintedtrue
  {\let\thefootnote\relax\footnotetext{\hspace*{-\footnotesep}#1%
    \stepcounter{@affiliationcounter}%
    \forloop{@affilnum}{1}{\value{@affilnum}<\value{@affiliationcounter}}{%
      \ifnum\value{@affilnum}>1\relax\quad\fi
      \textsuperscript{\arabic{@affilnum}}\csname @affilname\the@affilnum\endcsname}%
    \par\Notice@String}}}
\fi
\makeatother

\newcommand{\av}{\operatorname{av}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\KLd}[2]{D_{\rm KL}(#1\,\|\,#2)}
\newcommand{\dd}{\mathop{}\!\mathrm d}

\newcommand{\OO}{\mathbb P_0}
\newcommand{\EE}{\mathbb E_0}
\newcommand{\proj}{\mathsf P}
\newcommand{\ct}{\mathcal C}
\newcommand{\Ivec}{\mathbf I}
\newcommand{\Xvec}{\mathbf X}
\newcommand{\cutoff}{\zeta}
\newcommand{\Vlim}{V_d}
\begin{document}
\input{compactbookmarks}
\twocolumn[
\icmltitle{When Do Larger Candidate Sets Require\texorpdfstring{\\}{ }Higher-Dimensional Embeddings?}
\begin{icmlauthorlist}
\ifdefined\ICMLReview
  \icmlauthor{Anonymous Authors}{anon}
\else
  \icmlauthor{Kaiwen Yang}{tongji}
  \icmlauthor{Yanpeng Gao}{tsinghua}
  \icmlauthor{Zihao Yao}{tongji}
\fi
\end{icmlauthorlist}
\ifdefined\ICMLReview
  \icmlaffiliation{anon}{Anonymous Institution}
  \icmlcorrespondingauthor{Anonymous Author}{anon.email@domain.com}
\else
  \icmlaffiliation{tongji}{Tongji University}
  \icmlaffiliation{tsinghua}{Tsinghua University}
\fi
\icmlkeywords{retrieval, probability estimation, representation capacity, contrastive learning, arithmetic tensor geometry}
\vskip 0.3in
]
\printAffiliationsAndNotice{}

\input{compact/story}
\input{compact/related}
\input{compact/law}
\input{compact/transition}
\input{compact/why}
\input{compact/experiments90}
\input{compact/outlook}
\clearpage
\input{compact/notice}
\hypertarget{references}{}\bibliography{references}
\bibliographystyle{icml2027}
\clearpage
\appendix
\renewcommand{\thesection}{\Alph{section}}
\renewcommand{\theHsection}{\thesection}
\onecolumn
\input{compact/fixed8}
\input{compact/general85}
\input{compact/parity92}
\input{compact/pair92}
\input{compact/elementary92}
\input{compact/moment93}
\input{compact/geometry}
\input{compact/cells8}
\input{compact/precision}
\input{compact/decoding}
\input{compact/weak8}
\input{compact/finite90}
\input{compact/protocol90}
\input{compact/evidence88}

\input{compact/appendix92}
\input{compact/fusion93}
\input{compact/limits92}
\input{compact/calibration93}
\input{compact/reversal93}
\end{document}

%% file: paper/compactbookmarks.tex
\bookmark[dest=section.1,level=0]{1\space Introduction}
\bookmark[dest=section.2,level=0]{2\space Related Work}
\bookmark[dest=section.3,level=0]{3\space Problem Setup}
\bookmark[dest=subsection.3.1,level=1]{3.1\space Candidate Lists and Scoring Width}
\bookmark[dest=subsection.3.2,level=1]{3.2\space The Two-Lookup Model}
\bookmark[dest=section.4,level=0]{4\space Main Results}
\bookmark[dest=subsection.4.1,level=1]{4.1\space A Width Transition at Fixed Accuracy}
\bookmark[dest=subsection.4.2,level=1]{4.2\space Optimal Loss at a Given Width Exponent}
\bookmark[dest=subsection.4.3,level=1]{4.3\space Finite-Size Bounds}
\bookmark[dest=section.5,level=0]{5\space Proof Overview}
\bookmark[dest=section.6,level=0]{6\space Experiments}
\bookmark[dest=subsection.6.1,level=1]{6.1\space Candidate Priors and Additive Refitting}
\bookmark[dest=subsection.6.2,level=1]{6.2\space Width Selection and Feasible Constructions}
\bookmark[dest=subsection.6.3,level=1]{6.3\space A Strong Competitor at a Random Position}
\bookmark[dest=subsection.6.4,level=1]{6.4\space Evidence Prediction with Frozen Encoders}
\bookmark[dest=section.7,level=0]{7\space Discussion}
\bookmark[dest=section.8,level=0]{8\space Conclusion}
\bookmark[dest=disclosure,level=0]{AI Disclosure Statement}
\bookmark[dest=impact,level=0]{Impact Statement}
\bookmark[dest=references,level=0]{References}
\bookmark[dest=appendix.A,level=0]{A\space Proof of the Optimal Loss Formula}
\bookmark[dest=subsection.A.1,level=1]{A.1\space Bounded Minimizers for Arbitrary List Distributions}
\bookmark[dest=subsection.A.2,level=1]{A.2\space Score Control on Regular Address Pairs}
\bookmark[dest=subsection.A.3,level=1]{A.3\space Transfer to the Original Sampling Distribution}
\bookmark[dest=subsection.A.4,level=1]{A.4\space Vanishing Coefficients for Omitted Effects}
\bookmark[dest=subsection.A.5,level=1]{A.5\space A Common Fit Across Lists}
\bookmark[dest=subsection.A.6,level=1]{A.6\space Extension to Arbitrarily Long Lists}
\bookmark[dest=subsection.A.7,level=1]{A.7\space Finite Bounds for the Full List Model}
\bookmark[dest=subsection.A.8,level=1]{A.8\space Regularity of the Omitted Sign Components}
\bookmark[dest=subsection.A.9,level=1]{A.9\space A Within-Address Diagnostic}
\bookmark[dest=subsection.A.10,level=1]{A.10\space Width Exponents Requiring No Moment Bound}
\bookmark[dest=subsection.A.11,level=1]{A.11\space Sensitivity to Large Scores Below the Interaction Threshold}
\bookmark[dest=appendix.B,level=0]{B\space Arithmetic Tensor Geometry for Two Factorizations}
\bookmark[dest=subsection.B.1,level=1]{B.1\space Geometric Bounds and the Crossing Construction}
\bookmark[dest=subsection.B.2,level=1]{B.2\space Rectangular Address Spaces and a Finite Bound}
\bookmark[dest=subsection.B.3,level=1]{B.3\space Sparse Corrections for Arbitrary Exceptional Values}
\bookmark[dest=subsection.B.4,level=1]{B.4\space Comparison of Sparse Corrections}
\bookmark[dest=appendix.C,level=0]{C\space The Cost of Omitting the Interaction}
\bookmark[dest=subsection.C.1,level=1]{C.1\space Adding a Distractor and Refitting the Score}
\bookmark[dest=subsection.C.2,level=1]{C.2\space Certified Thresholds and a Ranking Control}
\bookmark[dest=subsection.C.3,level=1]{C.3\space Prior Weights at Fixed List Length}
\bookmark[dest=subsection.C.4,level=1]{C.4\space The First Length Beyond a Fixed Width Budget}
\bookmark[dest=appendix.D,level=0]{D\space Arbitrary Candidate Priors and Unbounded Scores}
\bookmark[dest=subsection.D.1,level=1]{D.1\space Width When the Accuracy Target Tightens}
\bookmark[dest=subsection.D.2,level=1]{D.2\space Competition from an Additional Distractor}
\bookmark[dest=subsection.D.3,level=1]{D.3\space Centering a Score Using Its Competitors}
\bookmark[dest=subsection.D.4,level=1]{D.4\space Proof of the Width Bound for Shrinking Tolerances}
\bookmark[dest=appendix.E,level=0]{E\space A Robust Correlation Bound for Nonlinear Features}
\bookmark[dest=appendix.F,level=0]{F\space Weak Signals Without a Score Bound}
\bookmark[dest=appendix.G,level=0]{G\space Finite Width Bounds with Both Branches Free}
\bookmark[dest=subsection.G.1,level=1]{G.1\space A Control Using TREC-COVID Relevance Judgments}
\bookmark[dest=appendix.H,level=0]{H\space Changing the Prior Weight of One Candidate}
\bookmark[dest=subsection.H.1,level=1]{H.1\space Population Thresholds for the Two Prior Sequences}
\bookmark[dest=subsection.H.2,level=1]{H.2\space Training Inputs and Evaluation Protocols}
\bookmark[dest=subsection.H.3,level=1]{H.3\space A Common Narrow Score for Both Eighth-Position Priors}
\bookmark[dest=subsection.H.4,level=1]{H.4\space Learning the First Correction from Labeled Choices}
\bookmark[dest=subsection.H.5,level=1]{H.5\space Fitting the Corrective Features on Fresh Samples}
\bookmark[dest=subsection.H.6,level=1]{H.6\space Search Strategies at Fixed Width}
\bookmark[dest=subsection.H.7,level=1]{H.7\space Conditional Loss Under Random Arrival}
\bookmark[dest=subsection.H.8,level=1]{H.8\space Predicting Width at Unseen Task Sizes}
\bookmark[dest=subsection.H.9,level=1]{H.9\space An Explicit Width Comparison Under the Experimental Distribution}
\bookmark[dest=appendix.I,level=0]{I\space Evidence Prediction with Frozen Encoders}
\bookmark[dest=subsection.I.1,level=1]{I.1\space Exact Widths from Paired Positions}
\bookmark[dest=subsection.I.2,level=1]{I.2\space Predicting Evidence from the Visible Prefix}
\bookmark[dest=subsection.I.3,level=1]{I.3\space Refitting Frozen Paragraph Similarities}
\bookmark[dest=appendix.J,level=0]{J\space Width Under Separate Branch Constraints}
\bookmark[dest=subsection.J.1,level=1]{J.1\space A Continuum of Branch Budgets}
\bookmark[dest=appendix.K,level=0]{K\space Width Requirements Under Monotone Calibration}
\bookmark[dest=subsection.K.1,level=1]{K.1\space Exact Calibration of the Two Main Effects}
\bookmark[dest=subsection.K.2,level=1]{K.2\space A Calibrated Width Increase with Fixed Rankings}
\bookmark[dest=subsection.K.3,level=1]{K.3\space A Larger Calibrated Increase with Uniform Priors}
\bookmark[dest=subsection.K.4,level=1]{K.4\space A Reversal Under Bounded Changes of Scale}

%% file: paper/compact/story.tex
\begin{abstract}
Adding one candidate can increase the scoring width needed to estimate posterior probabilities at fixed accuracy, even when the original width suffices for perfect ranking.
In our model, the query and item each look up one binary attribute of the other. Width counts coordinates in two inner products whose sum enters a prior-weighted softmax.
For density ratios uniformly bounded above and away from zero, we characterize the optimal excess log loss under a moment condition on the sum that allows cancellation and rare extreme scores.
At noncritical width exponents, a convex fit with at most four coefficients per candidate type approximates this optimum. The error vanishes uniformly over list lengths and priors as the number of attributes grows.
With uniform priors and $n$ attributes per side, this result shows that an eighth candidate can raise the minimum width from $n^{1+o(1)}$ to $n^{\sqrt2+o(1)}$ even after all features are refitted.
In a separate experiment, a refitted additive score first misses its loss target at eleven candidates. Raising only the eighth candidate's prior weight shifts this threshold to eight.
\end{abstract}

\section{Introduction}
A retriever may use relevance probabilities to select documents for a downstream model.
Even a perfect ranking leaves them undetermined. Doubling all logits preserves the ranking but squares the pairwise odds.
Can adding a document increase the scoring width needed to estimate these probabilities at fixed accuracy?

For exact prediction, consider one positive item placed uniformly among i.i.d.\ distractors. The log density ratio is a Bayes score \citep{ma2018}.
On common finite support, any pair can co-occur. Its posterior odds fix the same score difference at every length $m\ge2$, so the minimum width is independent of $m$.

With a positive tolerance for expected excess log loss, list length can matter.
Let the query and item each read one binary attribute of the other.
A score additive in these \emph{lookups} can rank all four outcomes correctly yet undervalue a joint match.
The loss may be small when one item dominates but exceed the tolerance when a close competitor enters, even after both coefficients are refitted.

Whether this forces a wider model depends on the cost of representing the interaction between lookups.
Our model pairs queries with items in a dual encoder and addresses with contents in a second branch.
Width counts coordinates in both inner products, whose sum enters a prior-weighted softmax directly. We allow refitting at each length.

\textbf{Optimal loss at a given width.}
At noncritical width exponents, we approximate the optimal excess log loss over all admissible features by a convex fit with at most four coefficients per type. The error vanishes uniformly over list lengths and priors (\cref{thm:fixed8}).

\textbf{A lower bound with exceptional pairs.}
The branches can cancel, and removing rare address pairs with extreme scores can increase rank.
Our sparse correction bounds correlation with the crossing tensor representing the interaction \citep{euclidean,houlberg} using the original ranks and the norm of the sum after removal (\cref{sec:repair8}).

\textbf{Width transitions.}
In our uniform-prior example, the interaction becomes necessary at eight candidates, when the best additive loss first exceeds $0.0327$ nats.
With $n$ attributes per side, the minimum width exponent rises from $1$ at seven to $\sqrt2$ at eight (\cref{cor:threshold}).
Linear width suffices for exact ranking and, with shared nonlinear calibration, for exact probabilities (\cref{sec:discuss}).

At $n=100$, 101 coordinates suffice at both lengths. With a different prior and a tolerance of $0.0001$ nats, the eighth candidate requires at least 32 more coordinates (\cref{sec:finite}).
In a separate experiment at $n=19$, validation selects 40 coordinates, yet 20 meet the looser test target (\cref{sec:width94}).
Model selection can thus overstate the required width.

%% file: paper/compact/related.tex
\section{Related Work}\label{sec:related}
In contrastive learning, the number of training negatives affects estimation and downstream accuracy \citep{cpc,poole,negash,negawa}. We vary the list length at prediction time and minimize width at a fixed loss tolerance.

Retrieval capacity results characterize attainable top-$k$ sets and margins \citep{weller,wangtop,retrievalmargin}. Even a full ranking leaves posterior odds undetermined, motivating calibration \citep{menon}. The softmax bottleneck links probability estimation to logit rank \citep{bottleneck}. A monotone map can change this rank \citep{ganea}, with consequences for our model in \cref{sec:discuss}.

Our two branches constrain rank in different matrix arrangements of one tensor. For squared error, the crossing construction \citep{euclidean} and a correlation bound for tensor sums \citep{atg} yield sharp thresholds on squares with unequal ranks \citep{feng} and rectangles with a common budget \citep{houlberg}. List log loss requires a bound using ranks before exceptional blocks are removed and the norm afterwards. For separate branch limits we adapt the construction of \citet{pei}.

%% file: paper/compact/law.tex
\section{Problem Setup}\label{sec:setup}
\subsection{Candidate Lists and Scoring Width}

Given a query $q$ and $m\ge2$ candidates, we predict the position $T$ of the unique positive item.
Before observing item fields, a first stage supplies $W=(\pi,c_1,\ldots,c_m)$, with any joint law. Here $\pi$ is a prior over positions. Each type $c_j$ belongs to a fixed finite set $\ct$ and specifies the query fields and positive item law for position $j$.

An address selects an attribute in a content vector. The query $q=(\Ivec,\Xvec)$ supplies an address $I_c$ and vector $X_c$ per type. An item of type $c$ has address $J$ and content $U$. Its score is
\begin{equation}\label{eq:class}
 S_c=f(\Ivec,\Xvec)^\top g_c(J,U)
      +\phi_c(\Ivec,J)^\top\psi_c(\Xvec,U).
\end{equation}
The dual encoder maps the query and item separately to $\R^r$, so item embeddings can be indexed in advance.
The field branch maps $(\Ivec,J)$ and $(\Xvec,U)$ separately to $\R^s$.
All four maps are arbitrary. Features may be shared across types, and the two branches may cancel.
The \emph{scoring width} $w=r+s$ counts coordinates in the final inner products. It does not measure storage or the cost of computing features.

Write $S_j=S_{c_j}(q,J_j,U_j)$. The scoring maps are shared across lists. Given the item types, list context enters only through the prior-weighted softmax
\[
 Q_j(S)=\frac{\pi_j e^{S_j}}{\sum_k\pi_k e^{S_k}} .
\]
Zero prior mass gives zero posterior and predicted mass.
Let $p$ be the posterior of $T$ given $W$, the query and the list.
A correct ranking matches the order of $p$, including ties. The sampled positive need not rank first.

The expected Kullback--Leibler divergence from $p$ to $Q(S)$ equals excess log loss in nats.
Write $w_m^*(\eps)$ for the least width attaining loss at most $\eps$ under the stated score constraints. Both branches may refit at each length. This minimum imposes no ranking constraint.

\subsection{The Two-Lookup Model}\label{sec:lookup}

The query reads one entry of the item's vector $Y$ of length $n_c$, and the item reads one entry of $X_c$ of length $N_c$. In the square case $n_c=N_c=n$. The number of attributes $n$ and list length $m$ vary independently.

Under the background law $\OO$, draw $W$, then draw query fields across types and items across positions independently.
Addresses $I_c,J$ are uniform on $[n_c],[N_c]$ and may repeat. All entries of $X_c,Y$ and an item sign $B$ are independent uniform signs, independent of the addresses.
With $U=(Y,B)$, the two tests and their interaction are
\begin{equation}\label{eq:fields}
 K=B Y_{I_c},\quad L=B X_{c,J},\quad
 H=KL=X_{c,J}Y_{I_c}.
\end{equation}
Each test checks agreement with $B$. Given the query and addresses, $B$ makes $L$ uniform, and $Y_{I_c}$ makes $K$ uniform even given $L$. Thus each outcome $(K,L)$, or \emph{cell}, has probability $1/4$.
The sign $B$ cancels in $H$. Direct multiplication of the two tests would cost one coordinate, but neither branch receives both test results as inputs.

A positive item has cell probabilities $h_c(K,L)/4>0$.
The density ratio $h_c$ has background mean one and admits the representation
\[
 h_c(K,L)=\frac{\exp\{\tau(a_cK+b_cL+t_cH)\}}{Z_c}.
\]
Here $a_c,b_c$ weight the main effects, $t_c$ weights their interaction, $\tau>0$ sets the signal scale and $Z_c$ normalizes the mean.
Given $W,q$, draw $T$ from $\pi$ and reweight only item $T$ by its density ratio. Since the four cells are uniform under $\OO$ for every query, the law of $W,q$ is unchanged.

With $h_j=h_{c_j}(K_j,L_j)$, the list density relative to $\OO$ is $\bar h=\sum_j\pi_j h_j$. Bayes' rule gives
\begin{equation}\label{eq:risk}
 p_j=\pi_j h_j/\bar h,\quad
 D_m(S)=\EE\big[\bar h\,\KLd p{Q(S)}\big].
\end{equation}
Here $\EE$ averages under $\OO$ and $\bar h$ converts the expectation to the observed list law.
The score $S_j=\ln h_j$ has zero excess loss at every length.
For one type, $\ln Z_c$ cancels. Omitting $H$ leaves the additive score $S=\alpha K+\beta L$ with two free coefficients.

%% file: paper/compact/transition.tex
\section{Main Results}\label{sec:transition}
\subsection{A Width Transition at Fixed Accuracy}\label{sec:example}

Consider a single square type with $\pi_j=1/m$ and $h=(80,21,20,19)/35$ in the order $(++,+-,-+,--)$. The score $2K+L$ takes values $3,1,-1,-3$ and ranks every list correctly.

Switching $L$ from $-1$ to $+1$ multiplies the likelihood by $80/21$ for $K=+1$ but by $20/19$ for $K=-1$. An additive score predicts $e^{2\beta}$ for both. The term $KL$ lets these ratios differ.
Weights $(6,3,2,1)$ preserve the order with both ratios equal to $2$, making an additive score exact (\cref{app:cells8}).

For the original weights, the best additive loss is
\[
 A_m=\min_{\alpha,\beta}D_m(\alpha K+\beta L).
\]
Summing over cell counts at $\eps=0.0327$ nats gives
\[
 A_7\simeq0.032424<\eps<0.032979\simeq A_8.
\]
The best additive refit meets the target at seven candidates and fails at eight. A width lower bound must cover every score in \cref{eq:class}.

\begin{figure*}[t]
\centering\fig{.98\textwidth}{threshold8}
\caption{\textbf{The cost of omitting the interaction.}
(A) Under uniform priors, the best additive loss $A_m$ crosses $0.0327$ nats between seven and eight candidates.
(B) First length exceeding each tolerance. Other features can delay failure at finite sizes (\cref{sec:finite}).}
\label{fig:threshold8}
\end{figure*}

We cap the combined score range per query at $2\Delta$, where $\Delta=\ln(\max h/\min h)$. The branches may cancel. Rescaling $2K+L$ preserves the order and can meet the cap. For probability estimation, \cref{cor:threshold} gives
\[
 w_7^*(\eps)=n^{1+o(1)},\qquad
 w_8^*(\eps)=n^{\sqrt2+o(1)}.
\]
Here $n$ grows at fixed $m$. The tolerance determines the threshold (\cref{fig:threshold8}). At $0.025$ nats the first failure is at three since $A_2\simeq0.019445$ and $A_3\simeq0.025835$. At $0.036$ it is at 53 since $A_{52}<0.036<A_{53}$. All three crossings persist under small changes in the weights (\cref{app:cells8}).

\subsection{Optimal Loss at a Given Width Exponent}

For each type let $n_c=d^{u_c+o(1)}$, $N_c=d^{v_c+o(1)}$ with $0<u_c,v_c\le1$. For $w=d^{\lambda+o(1)}$, the width exponent $\lambda$ is the limit of $\ln w/\ln d$.
An effect's \emph{cost} is the exponent needed to represent it (\cref{tab:effectcost}). Taking the inner product of the $I_c$th unit vector with $BY$ realizes $K$ in $n_c$ coordinates. Likewise $L$ uses $N_c$. The interaction costs more (\cref{sec:repair8}).

\begin{table}[htbp]
\caption{Width exponents for the two lookups and their interaction. In the square case both lookups together cost exponent $1$.}
\label{tab:effectcost}
\centering\small
\begin{tabular}{@{}lcc@{}}
\toprule
Effect & Cost & $n_c=N_c=d$\\
\midrule
Item lookup $K$ & $u_c$ & $1$\\
Query lookup $L$ & $v_c$ & $1$\\
Interaction $H=KL$ & $\kappa_c=\sqrt{u_c^2+v_c^2}$ & $\sqrt2$\\
\bottomrule
\end{tabular}
\end{table}

To define the comparison fit, retain only effects with cost strictly below $\lambda$. Let $R_m(\lambda)$ be the minimum loss over their coefficients and the type intercepts, fitted jointly under the law of $W$. This convex program uses at most $4|\ct|$ variables and requires only that law and four density ratios per type.
For $u_c<\lambda<v_c$, type $c$ uses only $K$ and an intercept, tying $(+,+)$ and $(+,-)$. The theorem bounds the gain from richer features.

\textbf{Competition.}
When scores are similar and one candidate has nearly all the prior mass, a small change in its score barely alters its probability. Guided by the curvature of log loss (\cref{eq:curvature} in \cref{app:fixed8}), we measure competition for type $c$ and across the list by
\[
\begin{aligned}
 \omega_c(m)&=\EE\sum_{j:c_j=c}\pi_j(1-\pi_j),\\
 \chi&=\sum_c\omega_c(m)=\EE(1-\|\pi\|_2^2).
\end{aligned}
\]
For two candidates, $\chi$ falls from $0.5$ for equal priors to $0.0198$ for $(0.99,0.01)$.
It scales the error bound, but $R_m(\lambda)$ depends on the full prior.
For the weights in \cref{sec:example}, $(37,37,19)/93$ and $(25,25,43)/93$ give equal $\chi$ yet refitted additive losses of about $0.024983$ and $0.025012$ nats (\cref{app:priors8}). Only the first meets $0.025$ nats.

\textbf{Moment condition.}
A common query baseline $b_0(q)$ cancels in the softmax. At fixed addresses $\Ivec=\mathbf i,J=b$, write the mean absolute deviation over signs as
\[
 \ell_c(\mathbf i,b)=\E_{\Xvec,U}|S_c-b_0(q)|.
\]
Write $x_c=\max(u_c,v_c)$, $y_c=\min(u_c,v_c)$ and $\cutoff_c=x_cy_c/(2x_c+y_c)$.
Fix $\Vlim\to\infty$ with $\ln\Vlim=o(\ln d)$.
With $\ind$ denoting an indicator, we require a common $b_0$ and, for each type, a set $\Omega_c$ of exceptional address pairs $(I_c,J)$ such that
\begin{equation}\label{eq:block}
 \begin{aligned}
 \E_{\Ivec,J}\big[\ind_{\{(I_c,J)\notin\Omega_c\}}\ell_c(\Ivec,J)^2\big]&\le\Vlim,\\
 |\Omega_c|/(n_cN_c)&\le d^{-\cutoff_c}.
 \end{aligned}
\end{equation}
A bounded centered second moment suffices. For $n_c=N_c=d=n$, up to $n^{5/3}$ pairs may be exceptional. They still count in the loss. A term of magnitude $n^{3/4}$ on the diagonal may be added to a bounded score despite the term's second moment of $n^{1/2}$ (\cref{app:cap84}).

\begin{theorem}[Optimal loss by width exponent]\label{thm:fixed8}
Let $w=d^{\lambda+o(1)}$ with $\lambda>0$ distinct from every effect cost. For positive cell density ratios uniformly bounded above and away from zero, there exists $\nu>0$ such that
\[
 \inf_{r+s\le w,\;S\ {\rm satisfying}\ \eqref{eq:block}}
 D_m(S)=R_m(\lambda)+O(\chi d^{-\nu}).
\]
The bound is uniform over $m\ge2$ and the law of $W$, both of which may depend on $d$. At a critical exponent, including tied effects gives a lower bound up to the same error and omitting them gives an upper bound.
\end{theorem}

\textbf{Minimum width.}
For each law of $W$, a single fit applies to all lists. Away from critical exponents, the gain from arbitrary features vanishes. Suppose including all effects at a given cost reduces $R_m$ from above $\eps$ to below it, with fixed gaps on both sides. Exponents just below this cost fail and those just above it succeed. The cost therefore identifies the minimum width exponent even if the bounds differ at the critical value.
For a single type, the lower bound requires no score condition below $x_c$. Between $x_c$ and $\kappa_c$, it requires control only of the interaction component (\cref{app:parity92,app:unbounded92,app:moment93}).

For one square type with $d=n$, fixed $h$ and uniform priors, let $C_m=D_m(0)$ denote the loss from the prior alone. Then
\[
 R_m(\lambda)=
 \begin{cases}
 C_m,&0<\lambda<1,\\
 A_m,&1<\lambda<\sqrt2,\\
 0,&\lambda>\sqrt2.
 \end{cases}
\]

When the prior alone misses the target, $A_m$ determines whether the interaction is necessary.

\begin{corollary}[List length threshold]\label{cor:threshold}
Fix $0<\eps<C_2$. For each fixed $m$, under \cref{eq:block},
\[
 w_m^*(\eps)=
 \begin{cases}
 n^{1+o(1)},& A_m\le\eps,\\
 n^{\sqrt2+o(1)},& A_m>\eps .
 \end{cases}
\]
If $A_{M-1}\le\eps<A_M$ for a fixed $M\ge3$, the first rate holds for $2\le m<M$ and the second uniformly for all $m\ge M$.
\end{corollary}

\begin{proof}
Deleting a uniformly chosen negative gives $D_{m+1}(S)\ge D_m(S)$ by the KL chain rule (\cref{eq:delete8}). Hence $C_m\ge C_2$. Apply \cref{thm:fixed8} with arbitrarily small fixed exponent slack. At equality the finite minimizer of $A_m$ attains the tolerance with at most $2n$ coordinates. Above the transition, a single exact representation works for every length, while deletion propagates the lower bound at $M$ even if features are refitted.
\end{proof}

The $2\Delta$ cap gives the same rates because it implies \cref{eq:block} and retains an optimal comparison fit (\cref{app:cap84}).

If $\ln h$ contains an interaction, $A_m$ increases strictly to $I_+$, the mutual information between $K,L$ under $h/4$ (\cref{app:cells8}).
For our weights $C_2>0.103$ and $I_+<0.037$. Thus any fixed $M\ge3$ can be the first failure by choosing $\eps\in[A_{M-1},A_M)$. Varying priors with $m$ can break monotonicity.

For unequal exponents $u,v$ and uniform priors, even the better single test costs over $0.052>I_+$ at length two (\cref{app:cells8}).
Deletion rules out either test alone, so the exponent rises from $\max(u,v)$ to $\sqrt{u^2+v^2}$ at the same $M$.

In the square case fix a width exponent between $1$ and $\sqrt2$. If $I_+-\eps$ shrinks more slowly than any inverse power of $n$, the first failing length grows in proportion to $1/(I_+-\eps)$ (\cref{app:horizon84}).

\subsection{Finite-Size Bounds}\label{sec:finite}
In the uniform example, \cref{cor:threshold} rules out linear width at eight candidates as $n$ grows. At $n=100$, a score with 101 coordinates uses averages of signs to close the gap of $A_8-\eps\simeq0.00028$ nats at tolerance $0.0327$.

\Cref{tab:finite} varies the prior and tolerance separately. The second prior gives positions one and eight weight $1$, position two $0.001$ and positions three through seven $0.00001$ each. We normalize each prefix.

\begin{table}[htbp]
\caption{Feasibility at width 101 for $n=100$ in \cref{sec:example}. Each Yes gives a construction. Each No rules out all refits.}
\label{tab:finite}
\centering\small
\begin{tabular}{@{}lccc@{}}
\toprule
Prior weights & $\eps$ & $m=7$ & $m=8$\\
\midrule
Uniform & 0.0327 & Yes & Yes\\
Uniform & 0.0001 & No & No\\
Two high weights & 0.0327 & Yes & Yes\\
Two high weights & 0.0001 & Yes & No\\
\bottomrule
\end{tabular}
\end{table}

Only the last row forces the width above 101 when the eighth candidate enters. Projecting a main effect and its interaction off both item feature spaces yields a finite lower bound without a moment assumption.
Together with a construction at seven, this gives, for $100\le n\le1600$ (\cref{app:full89}),
\[
 w_7^*(\eps)\le n+1,\qquad w_8^*(\eps)>1.29n.
\]
At $n=100$, the sharper bound $w_8^*(\eps)\ge133$ guarantees at least 32 extra coordinates.

\textbf{Dependence on attribute structure.}
Replacing independent signs with TREC-COVID judgments preserves cell probabilities and uniform priors \citep{treccovid,beir}. For each of 50 topics, frozen MiniLM and BGE \citep{miniembed,bge} rank a shared sample of 100 relevant and 100 nonrelevant documents.

Column averages of the full relevance tables yield a 100-coordinate score (\cref{app:judgments90}). Across 20 draws, the upper bounds range from $0.02711$ to $0.02799$ nats uniformly in list length. Ordering the second table by document ID gives upper bounds of $0.03575$ to $0.03598$, leaving feasibility at $0.0327$ open. The score exploits variation within cells. We next show where the lower bound uses independence.

%% file: paper/compact/why.tex
\begin{figure*}[t]
\centering\fig{.98\textwidth}{sharing8}
\caption{\textbf{Correcting exceptional blocks.}
(A) The origin stores a correction for each exceptional pair. The decoder shares column $j$ and row bucket $h$ and sends the row's position within its bucket.
(B) Upper endpoints of the excluded width exponents for at most $n^{2-\xi}$ exceptional blocks. Only the two-label construction reaches $\sqrt2$ at $\xi=1/3$.}
\label{fig:sharing8}
\end{figure*}

\section{Proof Overview}\label{sec:repair8}
Concatenating the retained effects gives the upper bound in \cref{thm:fixed8}. For the lower bound, first consider one type with bounded score differences and $x_c<\lambda<\kappa_c$. Both main effects fit within this width. The key step is to bound how much of their interaction arbitrary features can recover.

\textbf{The interaction coefficient.}
Conditioning on $W$ and all cells fixes both the posterior and the list density in \cref{eq:risk}.
Under $\OO$, items are independent given the query and every cell has probability $1/4$ for every query. Hence the other cells reveal nothing about an item's score given its own cell.
By convexity of log-sum-exp, loss can only decrease if we replace each score by its conditional mean
\[
 \EE[S\mid K,L]=a_0+a_1K+a_2L+a_3H.
\]
Dropping $a_3H$ leaves an additive score and changes each log probability by at most $2|a_3|$.
Hence $D_m(S)\ge A_m-2|a_3|$ for the same prior. It remains to bound $a_3=\EE[SH]$.

\textbf{Correlation under two rank constraints.}
Fix $I_c=i,J=j$. Projecting $S_{ij}$ and $H$ onto the orthonormal products $Y_kX_l$ of independent signs gives
\[
 M_{ijkl}=\EE[S_{ij}Y_kX_l],\qquad
 C_{ijkl}=\ind_{\{i=k\}}\ind_{\{j=l\}}.
\]
The \emph{crossing tensor} $C$ selects the products read by the lookups, so $a_3=\ip C M/(n_cN_c)$.
The dual branch has rank at most $r$ with rows $(i,l)$ and columns $(j,k)$. The field branch has rank at most $s$ with rows $(i,j)$ and columns $(k,l)$.
Cancellation makes it essential to control the correlation of their sum with $C$.

The crossing construction \citep{euclidean} attains exponent $\kappa_c$.
Below this cost, the arithmetic correlation bound for the sum \citep{atg,houlberg} and Bessel's inequality give, for some $\nu>0$,
\[
 |a_3|\le d^{-\nu}\frac{\fn M}{\sqrt{n_cN_c}}
 \le d^{-\nu}\sqrt{\EE[(S-b_0(q))^2]} .
\]
Here $\|\cdot\|_{\mathrm F}$ is the Frobenius norm. Any query baseline has zero projection. With bounded score differences, centering thus makes $a_3$ vanish as $d$ grows.

\textbf{Exceptional address pairs.}
Under \cref{eq:block}, rare pairs can make $\fn M$ arbitrarily large. Zeroing their blocks gives $M^\circ$. This zeros rows in the field arrangement but can increase the dual rank.
For any allowed exceptional set and fixed exponent below $\kappa_c$, our sparse correction gives
\begin{equation}\label{eq:highlevel}
 |\ip C{M^\circ}|\le d^{-\nu}\sqrt{n_cN_c}\,\fn{M^\circ}.
\end{equation}
The ranks apply \emph{before} deletion and the norm \emph{after} it.

In the square case, suppose at most $n^{2-\xi}$ pairs are exceptional, $0<\xi\le1$.
We set aside heavily affected columns and group rows into buckets. Each remaining column has $O(\ln n)$ exceptional rows \emph{per bucket}.
Given column $j$ and bucket $h$, a short index identifies the row (\cref{fig:sharing8}A).
Sharing both labels lets us cancel exceptional blocks in the proof while leaving the predictor unchanged (\cref{lem:sparse,eq:tri}).

\begin{table}[htbp]
\caption{Conditions for excluding $\lambda<\sqrt2$ in the square case. The final column gives the strict upper endpoint at $\xi=1/3$.}
\label{tab:repair}
\centering\small
\begin{tabular}{@{}lcc@{}}
\toprule
Correction & Required bound & At $\xi=1/3$\\
\midrule
Count affected rows & $\lambda^2<4\xi-\xi^2$ & $\sqrt{11}/3$\\
Share column only & $\lambda^2<6\xi-2\xi^2$ & $4/3$\\
Share both labels & $\lambda^2<8\xi/(1+\xi)$ & $\sqrt2$\\
\bottomrule
\end{tabular}
\end{table}

At $\xi=1/3$, the first two corrections in \cref{tab:repair} leave width $n^{1.4}$ uncovered. Sharing both labels excludes every fixed exponent below $\sqrt2$ (\cref{fig:sharing8}B, \cref{app:optimaldecoder}).

\textbf{From correlation to excess loss.}
To apply \cref{eq:highlevel}, we modify the score on rare events while preserving both factorizations up to one centering coordinate. Concentration of signed bilinear forms bounds each retained block's projected norm by its mean absolute score times a logarithmic factor, up to a negligible error.
By \cref{eq:block,eq:highlevel}, the modified score's interaction coefficient on retained blocks vanishes.
The original loss is at least the auxiliary loss up to a small error on short lists (\cref{eq:transfer8}). Ordinary matrix bounds cover omitted main effects.

\textbf{Uniformity in list length.}
A long list can contain an exceptional pair with high probability. We draw $k$ positions from $\pi$ with replacement and merge repeats.
Concavity in $\pi$ bounds the original density-weighted loss below by its average on these shorter lists. The same cell coefficients serve all lists.
Sampling costs the bounded comparison fit only $O(\chi/k)$. The short-list error is zero for a single distinct position, and the probability of two or more is at most $(k-1)\chi$.
Taking $k$ to be a small power of $d$ gives the uniform bound in \cref{thm:fixed8} (\cref{app:round84}).

%% file: paper/compact/experiments90.tex
\section{Experiments}\label{sec:checks}
We test the predicted additive loss thresholds, compare selected widths with explicit constructions and study how encoding and calibration affect evidence prediction.

\subsection{Candidate Priors and Additive Refitting}\label{sec:learn90}

The next three experiments use a different signal and tolerance from \cref{sec:example}. We fix one square type with $h\propto\exp(0.05(3K+2L+H))$ and report $F(S)=800D_m(S)$. The target $F\le0.51$ corresponds to $0.0006375$ nats of excess loss.

\begin{figure*}[t]
\centering\fig{\textwidth}{width91}
\caption{\textbf{A stronger eighth candidate shifts the additive loss threshold from eleven to eight.}
(A) Test loss after refitting the two main effects at each length.
(B) Smallest tested width passing validation. The curves for seven candidates and an ordinary eighth coincide at all 19 sizes.
(C) Eight-candidate test loss with the seven-candidate model frozen under either prior and with width reselected for the stronger competitor.
Panels A and C report median test loss over three runs. Dashed lines mark $F=0.51$.}
\label{fig:width90}
\end{figure*}

Position one has weight 20, position eight has weight 1 (ordinary) or 7 (strong), and all others have weight 1.
We normalize over each prefix of length $m=2,\ldots,16$. At length eight, the new candidate receives mass $1/27$ or $7/33$.
Both priors use the same conditional item laws and paired background draws, each with its own $\bar h$ in \cref{eq:risk}.

The score $u=0.15K+0.10L$ preserves the full Bayes order under both priors. It orders the cells correctly, and distinct weights differ by a factor of at least $20/7$, exceeding the largest likelihood ratio $e^{0.5}$.

\textbf{Population thresholds.}
With ordinary weights, $F(u)<0.43912$ at eight but $F(u)>0.51062$ at ten. At ten, refitting restores accuracy since $F(0.1534K+0.1051L)<0.50285$.
At eleven, every additive fit exceeds $0.532$.
With a strong eighth candidate, the best additive loss already exceeds $0.55742$ at eight (\cref{app:protocol90}).
Thus raising only the eighth weight shifts the first failure after refitting from eleven candidates to eight.
Under \cref{eq:block}, \cref{thm:fixed8} turns each crossing into an increase in the optimal width exponent from $1$ to $\sqrt2$ as $n$ grows.

\textbf{Refitting from labeled lists.}
After inspecting the frozen scores and computing these bounds, we fit both coefficients from zero on $2^{20}$ labeled lists per length and run. We evaluate on $2^{18}$ fresh background lists per fit.
All three runs first miss the target at the predicted lengths (\cref{fig:width90}A). Median losses are $0.504$ and $0.533$ at ten and eleven ordinary candidates and $0.570$ at eight with the strong competitor.

\subsection{Width Selection and Feasible Constructions}\label{sec:width94}

The learner knows the two lookups and the background law. From four cell counts in $2^{24}$ positive draws, it estimates the log density and fits both branches by alternating low-rank updates to minimize squared error in a product basis.
The prior enters only at validation and testing, where we use the true posterior to evaluate \cref{eq:risk}.

Before drawing test lists, we select the smallest tested width with median validation loss at most $0.5049$ across three runs, a 1\% margin below the test target. A run passes if its mean test loss is at most $0.51$.

Across 19 sizes from 6 to 40, the frozen seven-candidate model passes 56 of 57 tests with an ordinary eighth and none with a strong eighth. Reselecting width and refitting for the latter yields 55 passes (\cref{fig:width90}B,C).
At $n=40$, median loss for the frozen 42-coordinate fit rises from $0.442$ to $0.580$. A 124-coordinate fit reaches $0.505$. All selected fits satisfy $\EE S^2<0.034$ (\cref{app:protocol90}).

A search can skip a width or miss a feasible score at a tested width. At $n=40$, the search tests 40 and 42 but skips 41, where $F(u)<0.397107$ for seven candidates (\cref{app:fit81,app:protocol90}). At $n=19$, the selected width doubles from 20 to 40 with a strong eighth, yet 20 coordinates suffice under all three priors (\cref{tab:widths}).

The construction shares $n+1$ coordinates between the main effects and uses averages of signs to capture part of the interaction. The first version works through $n=13$ on the tested grid, with loss bounded by $0.50928$ there under the stronger prior.
Rescaling one vector and adding a centered product extends the guarantee through $n=19$, covering ten of 19 sizes.
At $n=19$, the population upper bound of $0.509666$ certifies the $0.51$ target but leaves the stricter $0.5049$ cutoff unresolved. At $n=20$, the bound of $0.512602$ leaves feasibility open (\cref{app:same92}).

\begin{table}[htbp]
\caption{Widths selected by validation and achieved by construction. The final row meets $F\le0.51$ under all three priors.}
\label{tab:widths}
\centering\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Task size $n$ &6&12&13&18&19\\
\midrule
Selected at seven &7&13&14&19&20\\
Selected, strong eighth &8&17&20&34&40\\
Feasible in all settings &7&13&14&19&20\\
\bottomrule
\end{tabular}
\end{table}

We refit this construction at width $n+1$ across 40 sizes.
Least squares and list cross-entropy pass all three tests in 62 and 73 of 200 runs, respectively. At $n=19$ the counts are zero and three out of five.
The median cross-entropy run scores $0.50996$ with a Monte Carlo standard error of $0.00164$ (\cref{app:budget91,app:study92,app:dense92}). This standard error exceeds the margin of $0.00004$, so we rely on the population bound to establish feasibility.

For the same priors and tolerance, \cref{app:scale90} gives an analytical comparison at $n=2^{100000}$. Width $n+1$ suffices at seven and with an ordinary eighth. Under \cref{eq:block} with $\Vlim=\ln(2+n)$, the strong eighth requires at least $n^{1.36}$ coordinates. This bound leaves open when width $n+1$ first fails as $n$ grows.

The exponents in \cref{sec:learn90} describe how the minimum width grows. \Cref{fig:width90}B reports widths selected by one search. Regressing log width on $\ln n$ with equal weight for all 19 sizes gives slopes of $0.943$ at seven candidates and $1.504$ with a strong eighth, within $0.058$ and $0.090$ of $1$ and $\sqrt2$. Even $n+1$ has slope $0.936$ on this grid.

For the strong eighth, a retrospective fit on the first 15 sizes predicts the four largest with root mean squared errors in log width of $0.0195$ for $an+bn^2$, $0.0902$ for $an^p$ and $0.1280$ for $an^{\sqrt2}$. A search using one coordinate per retained address pair passes all 30 runs on six sizes from 6,144 to 32,768. Its slope of $2.013$ reflects the nearly constant fraction of the $n^2$ pairs retained (\cref{app:slopes93}). The fitted slopes alone cannot identify the optimal exponent.

\subsection{A Strong Competitor at a Random Position}\label{sec:arrival}

We randomize the weight-7 candidate's position uniformly from 6 to 12. Holding the ordinary seven-candidate fit of width $n+1$ fixed, we update only the prior (five runs per size, 32,768 shared lists per run, \cref{app:arrival92}).

At eight candidates, the competitor is present with probability $3/7$. For $n=40$, median loss is $0.4115$ without the competitor and $0.5408$ with it. Averaging over positions before taking the median gives $0.4670$. The median first exceeds $0.51$ at seven conditional on arrival and nine overall. At $n\in\{40,100,4096\}$, all fits pass overall at eight but fail when the competitor is present.

\subsection{Evidence Prediction with Frozen Encoders}\label{sec:transfer88}

We identify supporting paragraphs with frozen MiniLM and BGE \citep{miniembed,bge} on HotpotQA and 2WikiMultihopQA \citep{hotpot,twowiki}. Each visible support counts once per prefix ($m=2,\ldots,10$). Each dataset has 12,440 training and 3,111 validation questions. We previously inspected the disjoint test sets (7,345 and 9,438 questions) in the paired-position study.

\textbf{Winning positions.}
We add an encoder-specific bonus to the highest-scoring paragraph in each prefix. Excess loss is relative to empirical test entropy given the encoder and winning position. At ten paragraphs, refitting the bonus learned at two reduces excess loss from $0.02172$ to $0.00285$ nats on HotpotQA and from $0.01481$ to $0.00264$ on 2WikiMultihopQA. Transfer from HotpotQA meets the $0.006$-nat target at all nine lengths. Reverse transfer fails at nine and ten (\cref{app:prefix92}).

On both tables, separate encodings of winner and candidate positions require width $m-1$ at tolerance $0.006$. Refitted bonuses incur less than $0.00532$ nats of excess loss, while every narrower fit exceeds $0.0063$. Shared monotone calibration reduces the minimum to $\min(2,m-1)$ (\cref{app:prefix92}).

An earlier control paired consecutive positions and used the winner over all ten paragraphs. For even prefixes, swapping parity (address) and pair index (content) lowers the minimum from $m/2$ to $\min(2,m/2)$ without calibration (\cref{app:evidence88,app:paired88}). Direct equality testing needs one coordinate.

\textbf{Paragraph similarities.}
We fit nonnegative scales separately and jointly. Since labels vary with length, we compare cross-entropy on identical prefixes. Validation selects BGE throughout. All 18 joint fits give MiniLM zero weight (\cref{app:fusion93}).

\begin{table}[htbp]
\caption{BGE cross-entropy at ten paragraphs, in nats. The frozen multiplier was learned at two paragraphs. Gains use paired losses by question with pointwise 95\% intervals.}
\label{tab:similarity}
\centering\small
\begin{tabular}{@{}lrrc@{}}
\toprule
Dataset & Frozen & Refit & Gain [95\% interval]\\
\midrule
HotpotQA &1.5388&1.5157&$0.0231\ [0.0205,0.0257]$\\
2Wiki &1.5589&1.5372&$0.0217\ [0.0193,0.0242]$\\
\bottomrule
\end{tabular}
\end{table}

At ten paragraphs, refitting the BGE scale reduces cross-entropy by $0.0231$ and $0.0217$ nats without changing either ranking (\cref{tab:similarity}). The width bound applies only to the position encoding.

%% file: paper/compact/outlook.tex
\section{Discussion}\label{sec:discuss}
\textbf{Calibration.}
Any fixed positive temperature can be absorbed into the features (\cref{app:pair92}). A shared nonlinear map can change the width.
In \cref{sec:example}, an increasing map sends the four values of $2K+L$ to their log likelihoods, giving exact probabilities at linear width.
In \cref{sec:learn90}, $u^2=0.0325+0.03H$, so $G(u)=u+\tfrac53(u^2-0.0325)$ is increasing on the attained range and recovers the exact logit before adding the log prior.
On another task the minimum width rises from one at seven candidates to two at eight even with unrestricted monotone calibration (\cref{app:order93}).

\textbf{Branch constraints.}
On a square task, improving on the best additive loss by a fixed margin requires quadratic width if each branch has bounded root mean square.
Allowing each root mean square to grow as $n^{b+o(1)}$ gives optimal exponent $2-2b$ for $0\le b\le\frac14\log_2(8/5)$ (\cref{prop:trade92}).
At exponent $\sqrt2$, achieving the same margin with a bounded second moment for the sum requires increasing cancellation.

\textbf{Shrinking tolerance.}
Width transitions can persist without a moment bound. In \cref{app:tightening}, longer lists increase competition for one type at fixed signal. Once its interaction becomes necessary, the exponent rises from $1/\sqrt2$ to $\sqrt2$ (\cref{thm:exponent}).
For a weak signal, take one square type with uniform priors, $(a,b,t)=(3,2,1)$ and $\tau=d^{-\delta+o(1)}$ for $\delta\ge1/6$.
For $1<\lambda<\sqrt2$ and fixed $m$, the optimal loss divided by $\tau^2$ tends to $(1-1/m)/2$ (\cref{app:weak8}).
The rise from $1/4$ to $1/3$ forces a transition at three candidates for a target of $0.29\tau^2$.

\textbf{Open question.}
The minimum width for unrestricted scores at fixed signal and tolerance remains an open problem.
Even vanishing loss need not imply \cref{eq:block}, and clipping the sum can destroy both factorizations (\cref{app:parity92}).
One approach is to approximate each near-optimal score by a regular score with vanishing additional loss and subpolynomial width overhead.

\section{Conclusion}\label{sec:conclusion}
The convex fit and matching lower bound identify when competition forces an increase in width even after both branches are refitted.
In the uniform example, the eighth candidate raises the best additive loss from about $0.032424$ to $0.032979$ nats, crossing the $0.0327$ tolerance. Under \cref{eq:block}, the minimum width exponent for probability estimation rises from $1$ to $\sqrt2$. Linear width still suffices for the correct ranking.

The exponent alone does not determine the width at a fixed size. At $n=100$, 101 coordinates still suffice at eight under uniform priors. With a different prior and tighter tolerance, 101 suffice at seven but eight require at least 133, an increase of at least 32 (\cref{tab:finite}). In a separate search at $n=19$, changing features avoids the apparent doubling from 20 to 40 (\cref{tab:widths}).

%% file: paper/compact/notice.tex
\hypertarget{disclosure}{}
\section*{AI Disclosure Statement}
We used OpenAI Codex to reorganize the manuscript, draft and revise English prose, and edit the LaTeX source and plotting scripts.

\hypertarget{impact}{}
\section*{Impact Statement}
When a retrieval system uses probabilities to decide which results to display or pass to a downstream model, an accurate ranking can conceal errors in those probabilities.
Our analysis may help practitioners assess whether changing the scoring model is warranted.
A width budget chosen from average loss can disadvantage users whose queries are rare or poorly covered by relevance judgments.
Evaluating loss separately for these groups and reporting annotation coverage can help identify such disparities.

%% file: paper/compact/fixed8.tex
\section{Proof of the Optimal Loss Formula}\label{app:fixed8}
We derive \cref{thm:fixed8} by bounding the two errors in the finite comparison \cref{eq:finitegeneral}. The only geometric input to the converse is the sparse estimate in \cref{lem:sparse}, proved in the next appendix. We use $D_m$ also for auxiliary scores that need not be realizable by the architecture.

\para{Curvature and competition.}
For a given list let $e_j=S_j-\ln h_j$ and $q(z)=Q(\ln h+ze)$ for $0\le z\le1$.
The second derivative of the log normalizer is the variance of $e$ under $q(z)$, so Taylor's formula gives
\begin{equation}\label{eq:curvature}
 \KLd p{Q(S)}=\int_0^1(1-z)
 \sum_{i<j}q_i(z)q_j(z)(e_i-e_j)^2\,\dd z.
\end{equation}
As $h_j\to1$ uniformly and errors vanish, averaging conditionally centered independent errors given the query and $W$ under $\OO$ gives leading quadratic weights $\pi_j(1-\pi_j)$. The following proofs use $g(q)$ as shorthand for the common query baseline $b_0(q)$ of \cref{eq:block}.

\subsection{Bounded Minimizers for Arbitrary List Distributions}\label{app:cap84}
Fix the effects available in the cell program. Their scores, with type intercepts, form a linear subspace of $\R^{4|\ct|}$ containing the all-ones vector. Write $\underline h,\overline h_*$ for common positive lower and upper bounds on the cell densities. We claim that the program has a minimizer of uniformly bounded size, independently of the number of slots, their types and their prior masses. The bound applies only to a comparison fit in this subspace. We never clip the learned logits.

Fix an ordering of the cells and shift the smallest score to zero. The ordered scores of range one form a compact polytope. Every point is a convex combination of its finitely many vertices. Indeed, unless the current equalities determine a single point, one can move along a direction preserving them until an additional tie is reached at each endpoint, and then recurse. Rescaling by the original range writes every nonconstant score as a nonnegative combination of finitely many such ordered vectors $v$.

For a given $v$ let $b_v$ be the smallest positive difference between its cell values. Cap its coefficient at $\ln(\overline h_*/\underline h)/b_v$. While the coefficient is at or above this cap, $v_i>v_j$ on two slots implies a score gap at least $\ln(h_i/h_j)$, since all other vectors respect the same order. Thus $Q_i p_j-Q_j p_i\ge0$. On each list the derivative of the divergence along $v$ is
\[
 \sum_{i<j}(Q_i p_j-Q_j p_i)(v_i-v_j)\ge0 .
\]
The coefficient can be reduced to its cap without increasing loss. Repeating this step and taking the maximum over finitely many orderings and effect sets proves the claim by compactness. Ties and zero prior entries cause no difficulty.

\para{An explicit range for one type.}
Set $\Delta=\ln(\max h/\min h)$. At each budget in \cref{thm:fixed8} a minimizing cell score can be chosen with range at most $2\Delta$, uniformly over priors and list lengths. With no effects use zero, with one main effect cap its gap at $\Delta$ as above, and with all effects use $\ln h$. It remains to bound $aK+bL$. If $\chi=0$ or $\Delta=0$, zero suffices. Otherwise we show that at the optimum
\[
                        2\max(|a|,|b|)\le\Delta .
\]
Reverse or exchange sign coordinates to take $a\ge b\ge0$. In the order $++,+-,-+,--$ write the scores as $s=(u,v,-v,-u)$, where $u=a+b$, $v=a-b$. Suppose $u+v>\Delta$. We construct an additive direction along which the derivative is positive, contradicting optimality.

Let $p_i'$ be the total prior of slots in cell $i$ and put $Z=\sum_i p_i'e^{s_i}$. Under $\OO$ the four masses are exchangeable, conditional on any slot prior. For the direction $d'=(1,c,-c,-1)$ with $0\le c\le1$, the risk derivative is $\sum_i h_i\gamma_i(c)$, where
\[
 \gamma_i(c)=\EE\left[p_i'\left(\frac{\sum_j p_j'e^{s_j}d_j'}{Z}-d_i'\right)\right].
\]
Always $\gamma_1\le0$ and $\gamma_4\ge0$. At $c=0$, both $\gamma_2$ and $\gamma_3$ are nonnegative. Indeed the fraction is the derivative of $\ln Z$ in $u$ with $v$ fixed, hence nondecreasing in $u$, and its expectation weighted by either middle mass is zero at $u=0$ by exchanging cells 1 and 4. At $c=1$, $\gamma_2\le0$ and $\gamma_3\ge0$. By linearity choose $c$ with $\gamma_2=0$ and $\gamma_3\ge0$.

Replacing $h/\min h$ in this derivative by $h'=(e^\Delta,e^{2v},1,1)$ can only decrease it. The ratios $e^{s_i}/h'_i$ are now $(e^{u-\Delta},e^{-v},e^{-v},e^{-u})$, in the same weak order as $d'$, with a strict gap between the extreme cells. The derivative with these weights equals
\[
 \EE\sum_{i<j}\frac{p_i'p_j'h_i'h_j'}{Z}
       (e^{s_i}/h'_i-e^{s_j}/h'_j)(d_i'-d_j')>0,
\]
since $\EE[p_1'p_4']=\chi/16>0$. This proves the claim. In particular $2u\le2\Delta$ and the conditional variance of this fit under the background is $a^2+b^2\le\Delta^2/2$.

For clarity, let $S,S'$ score two independent background items given the same query. With $g(q)=\EE[S\mid q]$, Jensen gives
\[
 \E_{I,J}\ell(I,J)^2\le\EE[(S-g(q))^2]=\tfrac12\EE[(S-S')^2].
\]
Thus the class with range at most $2\Delta$ is covered eventually by \cref{eq:block}, and it contains all the comparison fits just proved sufficient. Away from breakpoints the lower bound for the larger class and the upper bound for this smaller one agree up to the stated error. At a breakpoint the same two bounds apply with their respective effect sets. The conclusion persists for any intermediate class within \cref{eq:class}. No range reduction is applied to arbitrary low-rank scores.

\para{Sufficiency and cost boundaries.}
An intercept uses one separate coordinate per type. The score $B Y_I$ is the inner product of the $I$th unit vector and $BY$. The score $B X_J$ is the inner product of $X$ and $B$ times the $J$th unit vector. For the product, contract the third and fourth indices of $C$ against $Y,X$. The two matrix decompositions of \cref{lem:rect} contract to the two factorizations in \cref{eq:class}. Hence every fixed coefficient vector on effects costing strictly less than $\lambda$ fits the width eventually. Concatenation over finitely many types does not change an exponent. These scores are bounded and eventually satisfy \cref{eq:block}. Apply the construction to the bounded minimizer above. If only intercepts are available, zero minimizes the risk since the expected posterior mass of each slot given $W$ equals $\pi_j$. For $\lambda>\max_c\kappa_c$ the exact log density works. In the converse we only discard effects of cost strictly greater than $\lambda$, giving the stated boundary convention.

\para{A rare address match.}
The exceptional blocks allow a large reward or penalty for a match on a rare key. For one square type with $d=n$, take any uniformly bounded score $S$ and add one field coordinate
\[
 T=n^{3/4}\ind_{\{I=J\}}X_1Y_1 .
\]
The diagonal occupies a fraction $1/n$ of address pairs, so $S+T$ satisfies \cref{eq:block} for large $n$. Yet $\EE[T\mid q]=0$ and $\EE T^2=n^{1/2}$. For every query shift $g$ the triangle inequality gives $\|S+T-g\|_2\ge n^{1/4}-\|S\|_\infty$. Even the coefficient array projected onto $X_lY_k$ has this growing normalized norm, since $T$ lies in that subspace and the shift projects to zero. A global subpolynomial second moment argument therefore misses this example. For fixed $m$, the list loss changes by at most $2\|h\|_\infty\sum_j\EE|T_j|=2\|h\|_\infty m n^{-1/4}$, by the Lipschitz bound for log softmax. Here the exceptional set is explicit. The lower bound allows unknown sets and arbitrary entries on them.

\subsection{Score Control on Regular Address Pairs}
Center all scores by the same $g(q)$ from \cref{eq:block}, writing $V_c=S_c-g$. A query shift changes no posterior and adds at most one separate coordinate, shared over types. The case $\lambda>\max_c\kappa_c$ is settled, so assume $\lambda\le\sqrt2$. Let $G_c$ be the set of full address tuples $(\mathbf i,j)$ with $(i_c,j)\notin\Omega_c$. The expectation below is over background signs. For $a=(\mathbf i,j)\in G_c$ write $\ell_{ca}=\EE|V_{ca}|$. Choose a fixed integer $P>10+|\ct|$. There are at most $d^P$ such tuples summed over all types for large $d$. Thus
\[
 \E_{\Xvec}\sum_c\sum_{a\in G_c}\E_U |V_{ca}(\Xvec,U)|
 \le d^{P+o(1)}
\]
by Cauchy--Schwarz and \cref{eq:block}. Retain the common set of $\Xvec$ where the inner sum is at most $d^{3P}$. Its complement has probability at most $d^{-2P+o(1)}$.

We construct a score $W_c'$ of the two original cuts with ranks at most $r+1,s$ such that on every $a\in G_c$
\begin{equation}\label{eq:modified}
 |W_{ca}'|\le d^{16P},\qquad \EE |W_{ca}'|\le \ell_{ca}+d^{-6P}.
\end{equation}
At a fixed type let $A$ be the matrix of address features of the field branch on all full address tuples and $A_G$ its restriction to $G_c$. Let $P_G$ be the orthogonal projection off the columns of $A_G$. Treat $V_G$ as a vector over these tuples at each $(\Xvec,U)$. For retained $\Xvec$, each coordinate of $P_GV_G$ has $L^1(U)$ norm at most $d^{3P}$, since every projection entry has modulus at most one. All coordinates for all $\Xvec$ lie in the same span of the separate item features at all $j$, of dimension at most $(r+1)N_c\le d^P$. The field term is annihilated.

For any $k$-dimensional space of functions on a finite probability space there exists a nonnegative envelope $E$ of mean at most $k$ with $|f|\le E\|f\|_1$ pointwise throughout the space. In a fixed basis maximize the absolute determinant of $k$ columns in the compact unit ball. Every coefficient of a unit vector in this maximizing basis is bounded by one by replacing the corresponding column. Sum the absolute values of the basis functions. Use $E=0$ for dimension zero. This argument uses only points of positive probability.

Use this envelope separately for each type. Set the entire score to zero if $\Xvec$ was discarded or if $E(U)>d^{4P}$. The second event has probability at most $d^{-3P}$. Elsewhere the projected entries have magnitude at most $d^{7P}$. Whenever $\max_{a\in G_c}|V_{ca}|>d^{16P}$ on the retained product set, replace the field coefficient vector $\psi_c$ by
\[
                 \psi_c-A_G^\dagger V_G ,
\]
where the dagger denotes the Moore--Penrose inverse. This change is defined at \emph{all} addresses using only $(\Xvec,U)$. It puts $P_GV_G$ on the regular tuples. The separate term is unchanged there. Zeroing outside the product set preserves each factorization. In particular the separate query mask is common to every type. For each retained $\Xvec$ the replacement probability over $U$ is at most $d^{-13P}$ by Markov's inequality. Its contribution to any regular entry's mean absolute value is at most $d^{-6P}$, proving \cref{eq:modified}.

\subsection{Transfer to the Original Sampling Distribution}
Define $T_c=\ind_{G_c}W_c'$ on each tuple. Only $W_c'$ must have low ranks. Ignore zero-prior slots. Let $\mathcal B$ be the event of any discarded query, exceptional address, discarded item or replacement on the remaining slots. Off $\mathcal B$, $T$ and $S$ give identical probabilities. Write $k$ for an upper bound on the number of remaining slots. Uniformly conditional on $W$, $\Pr_0(\mathcal B)$ is polynomially small in $d$ for fixed $k$. The list density is uniformly bounded by $\max_c\|h_c\|_\infty$. Also, by expanding the log ratio with the common priors,
\[
 \KLd p{Q(T)}\le 2\max_{j}|\ln h_j|+2\sum_j|T_j|.
\]
This bound does not require positive priors bounded away from zero. For a fixed slot, the contribution of a discarded query or its own discarded item or exceptional address to $\EE[\ind_{\mathcal B}|T_j|]$ is zero. Its own replacement contributes at most $d^{-6P}$. Conditional on retained query signs, addresses and types, another item's discard or replacement has probability at most $d^{-3P}+d^{-13P}$ independently of this item's signs. The unconditional mean of $|T_j|$ is at most $\sqrt{\Vlim}+d^{-6P}$. For another slot of type $c$ hitting an exceptional address, condition on \emph{all} addresses and types. The conditional first moment of $|T_j|$ has root mean square at most $\sqrt{\Vlim}+d^{-6P}$ by \cref{eq:modified}. Cauchy--Schwarz bounds this contribution by $d^{-\cutoff_c/2}(\sqrt{\Vlim}+d^{-6P})$. Summing over at most $k$ slots gives, for some $c_0>0$ independent of $k$,
\begin{equation}\label{eq:transfer8}
 D_m(S)\ge D_m(T)-O(k^2d^{-c_0}).
\end{equation}
We used only nonnegativity of the original divergence on $\mathcal B$. The constants are uniform in $W$ because all bounds above use at most one term per slot or ordered pair. In particular this inequality holds when $k$ depends on $d$.

\subsection{Vanishing Coefficients for Omitted Effects}
For a given type average $W_c'$ over the other query fields, keeping $i=I_c,j=J,X=X_c,Y,B$. Denote the result by $W_{ij}$. This preserves both cuts because the two sets of unused addresses and signs are independent, and the separate term is averaged only on its query side. Averaging commutes with deletion because $\Omega_c$ uses only $(i,j)$. Write $n=n_c$, $p=N_c$ locally. Let $\ell'_{ij}$ be the average of $\ell_{ca}$ over the other query addresses on regular blocks. Then
\[
 \frac1{np}\sum_{(i,j)\notin\Omega_c}(\ell'_{ij})^2\le\Vlim .
\]
For each block form the three arrays
\[
 M_{ijkl}=\EE W_{ij}Y_kX_l,\quad
 U_{ijk}=\EE W_{ij}BY_k,\quad
 V_{ijl}=\EE W_{ij}BX_l .
\]
A circle superscript zeros the exceptional blocks after these projections. For each regular block the Euclidean norm of any of its three projected arrays is at most
\begin{equation}\label{eq:coef}
       C_P\ln d\,(\ell'_{ij}+d^{-6P})+O(d^{-5P}).
\end{equation}
Indeed test the first array against any deterministic matrix $D$ of unit Frobenius norm. By the sign moment generating function each row satisfies $|(DX)_k|\le\sqrt{100P\ln d}\,\|D_{k:}\|$ except with probability $2d^{-50P}$. Take the union over rows and then condition on $X$ to bound $|Y^\top DX|$ by $100P\ln d$ except with probability $2(n+1)d^{-50P}$. The deterministic bound is $\sqrt{np}$. Multiply by \cref{eq:modified} on the two events and take the supremum over $D$. For the other arrays use the one-vector sign bound and $|B|=1$. Hence each deleted array has Frobenius norm at most $\sqrt{np}\,d^{o(1)}$.

The $il\mid jk$ and $ij\mid kl$ ranks of the two summands of $M$ are at most $r+1$ and $s$, by independence of $X$ and $(Y,B)$. For $\lambda<\kappa_c$, \cref{lem:sparse} applies with both rank exponents $\lambda$, since $B_{x_c,y_c}(\cutoff_c)=\kappa_c^2$. If needed exchange the two addresses and the corresponding sign indices. Consequently
\[
 \EE[T_c H]=\frac{\ip C{M^\circ}}{np}=o(1).
\]
For $K$, hold $j$ fixed. The matrix $U_{\cdot j\cdot}$ has rank at most $w+1$ by factoring each term and averaging separately. Deletion zeros whole rows on this slice. Bound the absolute trace by $\sqrt{w+1}$ times its Frobenius norm and sum over $j$. This yields $|\EE[T_cK]|\le d^{o(1)}\sqrt{(w+1)/n}$. With $i$ fixed the same proof on the $j,l$ matrix yields $|\EE[T_cL]|\le d^{o(1)}\sqrt{(w+1)/p}$. Thus any effect costing more than $\lambda$ has vanishing coefficient.

\subsection{A Common Fit Across Lists}
Condition under $\OO$ on $W$ and all slot sign pairs $(K_j,L_j)$. Given the query, the pairs have the same uniform law and the items are independent. Other sign pairs therefore do not change a slot's conditional mean, even with repeated types. The model is shared across lists. The conditional mean of $T_j$ is precisely the type-specific four-cell function $\EE[T_{c_j}\mid K_j,L_j]$. In the orthonormal basis $1,K,L,H$ its nonconstant coefficients are the pairings above. Both density and target posterior are fixed by the conditioning. Jensen's inequality for log-sum-exp gives a lower bound by the loss of this set of conditional means. All excluded coefficients are $O(d^{-c_1})$ for some $c_1>0$, by the strict exponent margins in \cref{lem:sparse} and the two trace bounds. Dropping them changes the loss by $O(d^{-c_1})$ since a uniform score perturbation of size $a$ changes list loss by at most $2a$. With $c_2=\min(c_0,c_1)$, the total error is $O(k^2 d^{-c_2})$ conditional on any $W$ with at most $k$ positive entries. On a singleton the error is zero. The resulting cell fit is common across all lists, before averaging over $W$.

\subsection{Extension to Arbitrarily Long Lists}\label{app:round84}
Fix the reference items, types and query. For any vector of scores $Y$ write $A=\sum_j\pi_j h_j$, $B=\sum_j\pi_j e^{Y_j}$. The density-weighted loss is
\[
 \Phi_\pi(Y)=\sum_j\pi_jh_j(\ln h_j-Y_j)-A\ln(A/B).
\]
It is concave in $\pi$ since $a\ln(a/b)$ is convex. Draw $k$ indices independently from $\pi$ and use their empirical frequencies $\widehat\pi$. Merge repeated indices, keeping the same item at each selected slot. This draw is independent of all item and query fields conditional on $W$. Jensen gives
$\Phi_\pi(S)\ge\E[\Phi_{\widehat\pi}(S)\mid W,q,\mathrm{items}]$
even for arbitrarily large scores.

For bounded $Y$, the Hessian of $a\ln(a/b)$ is bounded on the rectangle of possible means. With $z_j=(h_j,e^{Y_j})$, the mean squared change of $(A,B)$ equals
\[
 k^{-1}\sum_{i<j}\pi_i\pi_j\|z_i-z_j\|^2
 \le C k^{-1}(1-\|\pi\|_2^2).
\]
The linear Taylor term averages to zero. Thus the Jensen gap for the bounded cell minimizer of the \emph{rounded} problem is at most $C\chi/k$ in expectation. In particular its optimum is at least the full cell optimum minus $C\chi/k$. Both problems use a single refit for the entire law.

The probability of selecting at least two distinct indices is at most $(k-1)\chi$ by comparing every draw with the first. Applying the preceding conditional bound to the rounded problem therefore costs at most $C k^3d^{-c_2}\chi$. In \cref{eq:finitegeneral} this amounts to taking $R=d^P$ and retaining the effects below the budget. We have $E(k)=O(k^2d^{-c_0})$ and $B(D)=O(d^{-c_1})$ by the estimates above. For $k=\lceil d^{c_2/4}\rceil$ the two errors together are $O(\chi d^{-c_2/4})$. The same proof with tied effects retained gives the lower bound at a cost. The case $\chi=0$ is exact since almost surely just one slot has positive mass.

%% file: paper/compact/general85.tex
\subsection{Finite Bounds for the Full List Model}\label{app:general85}
We give the finite version of the argument in \cref{app:fixed8}. It applies directly to \cref{eq:block}, including arbitrary type assignments, priors and exceptional blocks. The bounds may overlap. A change of prior or type law with $m$ need not yield a single threshold.

\para{Two tests of a proposed width.}
Choose sets $D_c\subseteq\{K,L,H\}$ of retained effects. Let $A(D)$ be the minimum cell loss under the given list law, allowing type intercepts and precisely these features. For an upper bound use any feasible cell coefficients with risk at most $\eps$ and check \cref{eq:block}, for example by checking that in every type the mean absolute value of the four scores is at most $\sqrt{\Vlim}$. Concatenation gives
\[
 w_m^*(\eps)\le1+\sum_c\big(n_c\ind_{K\in D_c}+N_c\ind_{L\in D_c}+J_c\ind_{H\in D_c}\big).
\]
One common constant query feature supplies the intercepts. For $J_c$ take $n_cN_c$ by storing the entire interaction, or any verified total rank for an exact decomposition of the crossing in \cref{app:plane}. For one square type the two main effects together fit in $n+1$ coordinates by \cref{app:fit81}.

For the lower bound let $\delta_c=d^{-\cutoff_c}$, $\delta=\max_c\delta_c$, $h_+=\max h_c$, $h_-=\min h_c$ and $L_0=\max|\ln h_c|$, taking all cells and types. Select
\[
 R\ge\max\{2,\;(\prod_c n_c)(\sum_c N_c)\max(1,\sqrt{\Vlim}),\;(w+1)\max_c N_c\}.
\]
For $j$ positive-prior slots or fewer put
\[
 E(j)=2h_+\left[L_0\{R^{-2}+j(\delta+R^{-3}+R^{-13})\}
 +jR^{-6}+j(j-1)(R^{-3}+R^{-13}+\sqrt\delta)(\sqrt{\Vlim}+R^{-6})\right].
\]
Write $n=n_c,p=N_c$ locally. Let $\rho_c$ bound the absolute cosine with $C$ \emph{after} deletion when each summand has rank at most $w+1$ on its own cut \emph{before} deletion. We compute such a bound below. Put
\[
 F_c=100\ln R\,(\sqrt{\Vlim}+R^{-6})+2(n+1)\sqrt{np}\,R^{-34},
\] 
\[
 (b_{cK},b_{cL},b_{cH})=
 \left(\min\{1,\sqrt{(w+1)/n}\},\min\{1,\sqrt{(w+1)/p}\},\rho_c\right).
\]
For $B(D)=\max_c F_c\sum_{e\notin D_c} b_{ce}$, where $e$ ranges over the three effects, the exclusion test is
\begin{equation}\label{eq:finitegeneral}
 \inf_{r+s\le w,\ S\ {\rm satisfying}\ \eqref{eq:block}}D_m(S)
 \ \ge\ A(D)-E(m)-2B(D).
\end{equation}
A right side strictly above $\eps$ implies $w_m^*(\eps)\ge w+1$ for integer $w$. The upper and lower tests may use different sets. They apply separately at each length. If an upper bound at one length is smaller than a lower bound at another, every allowable refit at the latter needs more coordinates.

\para{Proof with explicit errors.}
Replace $d^P$ by $R$ throughout the construction of \cref{eq:modified}. The sum of regular first moments is at most $R$ by Cauchy--Schwarz. Thus the discarded query, discarded item and replacement probabilities are bounded by $R^{-2},R^{-3},R^{-13}$ respectively. The replacement contribution per regular block is at most $R^{-6}$. A union bound on the bad event and the ordered-pair estimate preceding \cref{eq:transfer8} give exactly $E(j)$ as an upper bound for the transfer error. In \cref{eq:coef} the regular event costs $100\ln R$ times the first moment. The bad event costs at most $2(n+1)R^{-50}\sqrt{np}R^{16}$. This proves the normalized Frobenius bound $F_c$ on each deleted array. The trace and cosine estimates of \cref{app:fixed8} now bound the excluded coefficients by $F_c b_{ce}$. Conditional Jensen and a uniform change of at most $B(D)$ in the cell scores prove \cref{eq:finitegeneral}.

Let $M$ bound the range of the rounded cell minimizer as in \cref{app:cap84}. For long lists one may replace $E(m)+2B(D)$ by the following quantity for any integer $j\ge2$.
\[
 \min\{1,(j-1)\chi\}\{E(j)+2B(D)\}
 +\frac{\chi}{4j}(1/h_-+h_+)\big[(h_+-h_-)^2+(e^{M}-1)^2\big].
\]
Indeed sample $j$ prior indices as in \cref{app:round84}. Only samples containing at least two distinct indices incur the first error since singleton losses vanish. Shift the rounded cell minimizer into $[0,M]$ using the finite cap in \cref{app:cap84}. The positive semidefinite Hessian of $a\ln(a/b)$ has trace $1/a+a/b^2\le1/h_-+h_+$ for $b\ge1$. Taylor's factor $1/2$ and the sum of pair weights $\chi/2$ in expectation give the second error.

\para{A finite cosine bound with exceptional blocks.}
Use natural logs. For this cosine calculation only we may exchange $(i,k,n)$ with $(j,l,p)$ since this preserves both cuts and $C$. Put the larger address exponent first for the limiting bound. Average $a\ge1$ copies of the deleted tensor under independent random signed permutations, using the same permutation and signs on legs $i,k$ and another such pair on $j,l$ \citep[Section 2]{houlberg}. Each transform fixes $C$. Averaging the signs kills off-diagonal entries, and permutation averaging projects the diagonal onto $C$. The parallel component is unchanged and the expected squared orthogonal norm of the average is divided by $a$. For an original squared cosine $f>0$, some average thus has squared cosine at least $af/(1+(a-1)f)$. Write this average as the average of the original summands plus an arbitrary correction supported on the union of the permuted exceptional sets. This union has at most $a np\delta_c$ entries. For any integer $1\le K_0\le n$ discard columns with more than $K_0$ entries in this union. Their fraction is at most $\eta=\min(1,an\delta_c/(K_0+1))$. Set $L_1=\lceil n/K_0\rceil$ and choose an integer $t\ge1$ with $p K_0(2\e/t)^t<1$. The partition in \cref{lem:sparse} has bucket sizes at most $L_1$ and load at most $t$ on the remaining columns.

For nonparallel unit vectors $U,V$, choose $z,z_+,z_-$ inside the convex hull of $\{\pm U,\pm V\}$. Write $\Delta=\|U+V\|+\|U-V\|$ and use the triangle costs in \cref{app:correction}. Define
\[
 P_\pm=2\|U-z_\pm\|\ln n+2\|\pm V-z_\pm\|\ln p+2\|z_\pm\|\ln(a(w+1)),
\]
\[
 P_0=\ln(np)+\Delta_V(z)\ln p+\Delta_U(z)\ln K_0+
       \|U-z\|\ln L_1+\|z\|\ln t,\qquad
 \Delta_U(z)=(1+\|z\|+\|U-z\|)/2
\]
and define $\Delta_V$ similarly. Each original branch has rank at most $a(w+1)$ after averaging. Placing the two internal sites at $\pm z_\pm$ gives $P_\pm$. The two shared indices, within-bucket position and ordinal in \cref{lem:sparse} give $P_0$. All three estimates concern the retained columns. The correction there can have arbitrary values. With $P=\max(P_+,P_-,P_0)$ use
\[
 q=\min\{1,\sqrt\eta+\sqrt3\exp[(P-2\ln(np))/(2\Delta)]\},
 \qquad \rho_c=\frac{q}{\sqrt{a-(a-1)q^2}} .
\]
In fact \cref{eq:external} bounds the retained cosine contribution by the second term in $q$ and Cauchy--Schwarz bounds the discarded contribution by $\sqrt\eta$, both relative to the norm of the average. The averaging argument gives $af/(1+(a-1)f)\le q^2$ for the original squared cosine $f$. Solving gives the stated bound. Any one choice suffices. There is no need to optimize the site locations.

%% file: paper/compact/parity92.tex
\subsection{Regularity of the Omitted Sign Components}\label{app:parity92}

For a fixed type $c$, multiply each whole query vector $X_b$ by a sign $\sigma_b$, the whole item vector $Y$ by $\eta$, and $B$ by $\beta$. All these signs are independent and fair. Addresses stay fixed. For $e=K,L,H$ put
\[
 P_e S_c=\E_{\sigma,\eta,\beta}
 [\gamma_e S_c(\Ivec,\sigma\Xvec,J,\eta Y,\beta B)],
 \qquad
 (\gamma_K,\gamma_L,\gamma_H)=(\eta\beta,\sigma_c\beta,\sigma_c\eta).
\]
Each character factors into a query sign and an item sign, so the two dual factors can be averaged separately. In the field branch only the second factor changes. Thus each projection preserves both rank bounds and kills any function of the query and item address.

\para{A weaker sufficient condition.}
In \cref{thm:fixed8} it suffices to impose \cref{eq:block} on each $P_e S_c$ of cost strictly above $\lambda$, with zero shift and separate exceptional sets. This includes the breakpoint bounds. The original condition implies this one by flip invariance and the triangle inequality. For $x_c\le\lambda<\kappa_c$ only $P_H S_c$ is tested. It is odd in each of $X_c,Y$ and even in $B$. Main effects of arbitrary size are allowed in this range.

\begin{proof}
We first describe a reduction also used in \cref{app:unbounded92}. Retain a common set of queries of probability $p_Q$, then independently restrict each background item of type $c$ to an event $G_c$ of conditional probability $p_c(q)$. Suppose both probabilities are at least $1-O(d^{-b})$ for some $b>0$, uniformly on retained queries. Require all events to be invariant under the flips above and independent of the list design. Denote expectation in the resulting reference law by $\E_*$. Given a retained query, flipping $\eta,\beta$ acts transitively on the four cells. Thus cells remain conditionally independent and uniform. In particular the tilt still has mean one.

Suppose every omitted coefficient satisfies
\[
 \big|\E_*[eS_c]\big|=\big|\E_*[eP_eS_c]\big|=O(d^{-a})
\]
for some $a>0$, where equality follows by flip invariance. On any law of lists with at most $k$ positive slots, let $p_2$ be the probability of at least two. Conditional Jensen as in \cref{app:fixed8} gives one cell fit shared by all lists. Removing its omitted coefficients costs $O(p_2 d^{-a})$. The original risk dominates the restricted risk times $(1-O(d^{-b}))^{k+1}$, by nonnegativity and the density ratio on the retained events. Since the cell optimum is $O(p_2)$ by testing zero, the total error is $O(p_2(d^{-a}+kd^{-b}))$. This argument uses no bound on the other cell coefficients. For the rounded law of \cref{app:round84}, $p_2\le(k-1)\chi$ and returning to the full cell law costs $O(\chi/k)$. Taking $k$ a sufficiently small positive power of $d$ proves the desired rate once the restrictions are constructed.

\para{Constructing the restrictions.}
For each type take the union of its exceptional sets, of density at most $3d^{-\cutoff_c}$, and call the other address tuples regular. Apply the construction of \cref{eq:modified} jointly to the omitted projections. Use the sum of their regular first moments conditional on $\Xvec$ for the query threshold $d^{3P}$, and the sum of their item envelopes for the threshold $d^{4P}$ within each type. Close both discard events under the finitely many flips. Their probabilities remain $O(d^{-2P+o(1)})$ and $O(d^{-3P})$. Zero each modified component on the discarded signs.

On the retained product set trigger replacement for a type if any omitted component exceeds $d^{16P}$ in absolute value at any regular tuple. This is flip invariant by the character law and has conditional probability $O(d^{-13P})$ given any retained $\Xvec$. Replace each component by its residual off its own field span as in \cref{eq:modified}. These auxiliary scores $W'_{ce}$ are analyzed separately. Each keeps both ranks, has residual bounded by $d^{7P}$ on regular tuples and gains at most $O(d^{-6P})$ in regular block first moment. For the regular address event $R_c$, the trace or sparse bound in \cref{app:fixed8} now gives
\[
 |\EE[\ind_{R_c}eW'_{ce}]|=O(d^{-a_0})
\]
for some $a_0>0$. The constant factor three in the exception count changes no exponent.

Retain queries with nondiscarded signs for which the exceptional fraction in row $I_c$ is at most $d^{-\cutoff_c/2}$ in every type. For each item require a regular address, nondiscarded signs and no replacement trigger. Markov's inequality on the row fractions gives the required probability bounds for some $b>0$. On retained tuples $W'_{ce}=P_eS_c$. To compare the last display to the restricted mean, discarded signs already contribute zero and replacements cost $O(d^{-6P})$. Dropped rows cost $O(d^{-b/2+o(1)})$ by Cauchy--Schwarz over addresses, since this extra query restriction depends only on addresses. Finally $1/(p_Qp_c(q))=1+O(d^{-b})$ multiplies a regular first moment of size $d^{o(1)}$. This proves the coefficient bound. The bounded constructions in \cref{app:cap84} still apply.
\end{proof}

\para{Why log loss alone does not imply the condition.}
For two equal-prior slots and one square type, add to a uniformly bounded score the one-coordinate field penalty
\[
 -n^{\alpha-\epsilon}\ind_{\{J\le\lfloor n^{1-\alpha}\rfloor\}}\ind_{\{X_1\ne Y_1\}},
 \qquad 0<2\epsilon<\alpha<1/3.
\]
The log normalizer can only decrease. The expected penalty magnitude at the positive slot is $O(n^{-\epsilon})$, bounding any risk increase. Yet its $H$ projection on the flagged columns is $n^{\alpha-\epsilon}X_1Y_1/2$. Even after deleting a fraction $n^{-1/3}$ of the blocks, the mean squared block first moment grows as $n^{\alpha-2\epsilon}$. This example obstructs a direct deduction of the hypothesis from risk. It leaves open a different proof of the width law.

The same construction can violate \emph{every} fixed moment of order $q>1$ at once. Fix a nonadditive $\ln h$, start from this Bayes score and replace the amplitude by $n^\alpha/\ln n$. Then $D_2=O(1/\ln n)$, whereas the averaged $q$-th power of the projected block first moment is at least a constant times
\[
                         n^{\alpha(q-1)}/(\ln n)^q .
\]
Indeed a fraction $(1+o(1))n^{-\alpha}$ remains flagged after the allowed deletion. On each such block the bounded initial projection changes the new first moment by at most a constant. A query shift has zero $H$ projection, and the projection cannot increase the block first moment. Thus neither \cref{eq:block} nor the test of \cref{app:moment93} follows even from vanishing loss. Starting instead from a best additive fit gives the same violations at width at most $2n+1$ and loss at most $A_2+O(1/\ln n)$. This fit reaches every fixed tolerance above $A_2$. Neither construction gives a cheaper fit below $A_2$.

A mismatch penalty of size $n^{1/4}$ on any $\lfloor n^{5/3}\rfloor$ address pairs has divergent projected second moment before deletion and satisfies the block condition after deletion. Its risk increase is at most $O(n^{-1/12})$, and the support and sign factors again use one field coordinate.

\para{Additional structured exceptions.}
The flagged columns in the first example have a rank-one indicator, which permits a separate treatment. For each type allow, in addition, a set of local pairs with probability $O(d^{-\eta})$ for any fixed $\eta>0$ whose binary indicator has real rank $d^{o(1)}$, with a common prescribed subpolynomial rank envelope and a uniform probability bound. Multiply the projected components by its complement mask. The field branch absorbs the mask into its address features. Expanding the mask in rank-one terms multiplies the dual rank by at most $d^{o(1)}$. Apply the preceding proof to these components, excluding the extra pairs also in the retained sampling law and using row threshold $d^{-\min(\eta,\cutoff_c)/2}$. On the extra pairs the modified components are zero except at replacements, whose first moments are negligible. On retained tuples they still equal the original projections.

Even this test need not follow from low risk. Replace the category by a table of flagged pairs, still using one field coordinate. Draw entries independently with probability $n^{-\alpha}$. With high probability there are at most $2n^{2-\alpha}$ flags. Outside any fixed binary deletion mask of density at most $1/2$, at least $n^{2-\alpha}/4$ remain except with probability $\exp(-\Omega(n^{2-\alpha}))$ by the exponential Markov bound for binomials. Indeed at mean $\mu$ the probability of at most half the mean is bounded by $2^{\mu/2}\exp(-\mu/2)$, using the moment of $2^{-X}$ for the count $X$. There are at most $\exp(O(n^{3/2}))$ binary masks of rank at most $\sqrt n$. For rank $r$, choose the indices of a nonsingular $r\times r$ minor and specify the $r$ full rows and $r$ full columns meeting it. Their product with the inverse minor between them recovers the table, giving at most $n^{2r}2^{2nr}$ possibilities. A union bound thus works simultaneously for all such masks. Deleting a further $O(n^{5/3})$ arbitrary pairs leaves order $n^{2-\alpha}$ flags. The same vanishing-risk perturbation still has divergent projected block moment.

%% file: paper/compact/pair92.tex
\subsection{A Within-Address Diagnostic}\label{app:pair92}
Fix a type $c$ and addresses $(\mathbf i,j)$. Draw the query signs and two independent item sign fields $U,U'$ at address $j$ under the background law. With equal priors let $B_c(\mathbf i,j)$ be the mean KL from the binary posterior to the prediction, averaged under these draws without a density weight. Their odds are $h(U)/h(U')$ and $\exp(S(U)-S(U'))$, suppressing the common arguments. This auxiliary comparison requires no observed pairs at that address.

Replacing $\ell_c$ by $B_c$ in \cref{eq:block} suffices for \cref{thm:fixed8}. Indeed, both target probabilities are at least a constant $a>0$. With $v=S(U)-S(U')$ the binary cross-entropy lies between $a|v|$ and $\ln 2+|v|$. The target entropy lies in $[0,\ln 2]$. Hence
\[
 \E_{\Xvec,U}|P_e S_c|
 \le \E_{\Xvec,U,U'}|v|
 \le (B_c+\ln 2)/a,\qquad B_c\le\ln 2+2\ell_c .
\]
For the first inequality subtract the item mean at fixed query and address, which the projection annihilates, and apply Jensen and flip invariance. The last inequality holds for every query shift. Squaring and averaging on regular blocks changes the moment envelope by at most a constant factor plus a constant. Bounded upper constructions satisfy the diagnostic eventually. An address bias taking values $\pm d$ on two nearly equal halves of the columns leaves the diagnostic unchanged but violates the original condition even after any query shift and permitted deletions.

\para{A check from fitted coefficients.}
For the product basis in \cref{app:protocol90}, the only part surviving $P_H$ at a given address pair is $Z=X^\top C_{ij}Y$. Here $C_{ij}$ is the matrix of mixed coefficients of the \emph{sum}, including the logit scale. Write $b_{ij}=\fn{C_{ij}}^2$. Then
\[
 b_{ij}/9\le (\EE|Z|)^2\le b_{ij}.
\]
Indeed independence gives $\EE Z^2=b_{ij}$. Conditional on $X$, expansion of the fourth power in $Y$ gives at most $3\|C_{ij}^\top X\|^4$. In averaging this over $X$, apply Cauchy--Schwarz to each pair of squared linear forms, whose fourth moments are bounded by three times their squared second moments. Thus $\EE Z^4\le9b_{ij}^2$. Interpolation $\EE Z^2\le(\EE|Z|)^{2/3}(\EE Z^4)^{1/3}$ proves the lower bound, including the zero case.

Drop the allowed number of largest $b_{ij}$ and divide the remaining sum by the original number of pairs. The result bounds the best projected block statistic from above and is at most nine times that statistic, since the inequalities hold for every deletion set. This gives a deterministic sufficient test without enumerating any sign vectors. In the 57 selected strong-eighth fits even the untrimmed statistic is below $.034$ by orthogonality and the total second moment recorded in \cref{app:protocol90}. The coefficient test does not require small main effects.

%% file: paper/compact/elementary92.tex
\subsection{Width Exponents Requiring No Moment Bound}\label{app:unbounded92}

Suppose every type satisfies $\lambda<x_c$ or $\lambda\ge\kappa_c$. Then \cref{thm:fixed8} holds for unrestricted scores, including its convention at cost boundaries. In particular a square type cannot beat the null loss by a fixed gap at any exponent below one. The lower bound here uses a count of sign patterns.

\begin{proof}
It suffices to take $\chi>0$ and scores no worse than zero, so $D_m(S)=O(\chi)$ by \cref{eq:curvature}. Write $\theta_c=\omega_c/\chi$. For $\theta_c>0$, average the competitor centers in \cref{eq:hub8} as in \cref{app:weak8}. Since the log densities are bounded and $|v|\le1+\varphi(v)$, the resulting query function satisfies $\theta_c\EE|S_c-g_c(q)|=O(1)$. Hence $\theta_c\EE|P_e S_c|=O(1)$ for each omitted effect.

If no effects are omitted the lower bound is zero. Otherwise choose $\zeta>0$ with $8\zeta$ smaller than every positive difference between a main-effect cost and $\lambda$. Round to $k$ draws as in \cref{app:round84}. Discard nonsingleton samples containing a type with $\theta_c<d^{-\zeta}$. Their probability is $O(k^2\chi d^{-\zeta})$, by summing over ordered pairs of draws with distinct indices and the first of such a type. This bounds the change in the cell optimum up to a constant. Indeed a bounded minimizer for the retained law exists by \cref{app:cap84} and has bounded loss on discarded samples. We use unnormalized expectations on the retained samples and ignore singletons.

For each remaining type let $G_c$ require every omitted $P_eS_c$ to have magnitude at most $T=d^{3\zeta}$. Its complement has probability $O(d^{-2\zeta})$. Keep the queries for which $p_c(q)=\Pr_0(G_c\mid q)\ge1-d^{-\zeta}$ simultaneously for all these types. By Markov the retained probability $p_Q$ is $1-O(d^{-\zeta})$. Both restrictions are flip invariant. The omitted coefficients in \cref{app:parity92} are
\[
 \EE[A_c(q)\ind_{G_c}eP_e S_c],\qquad
 A_c(q)=1/(p_Q p_c(q))
\]
on retained queries, with $A_c=0$ elsewhere. Thus $0\le A_c\le2$ for large $d$.

For $K$ when $u_c>\lambda$, and for $H$ in this case, fix $\Xvec,J,B$ and all query addresses except $i=I_c$. Each omitted projection $P_f S_c$, viewed as a matrix on $i$ versus $Y$, has rank at most $w$ by the two factorizations. Put $N=n_c$. All its possible columns $v_f$ lie in a fixed subspace of dimension at most $w$ for each $f$. Up to a fixed sign the coefficient averages
\[
 N^{-1}\sum_{i=1}^N Y_i A_c(q_i)
     \ind_{\{\max_f |v_{f,i}|\le T\}}v_{e,i}.
\]
Here $q_i$ uses address $i$. The weights are fixed independently of $Y$.

At level $0<t<T$, consider the sets of indices passing the mask with $v_{e,i}>t$ or $v_{e,i}<-t$. Across all columns these sets are described by $O(N)$ affine inequalities on at most $3w$ coordinates. There are at most $(CN)^{Cw}$ patterns. Indeed $L$ hyperplanes in $D$ dimensions give at most $\sum_{j=0}^D\binom Lj$ open regions, since adding a plane splits at most as many regions as its induced arrangement has. For a face choose up to $D$ independent active equations defining its affine span, then count regions on that span. Each fixed weighted sign sum has moment generating function at most $\exp(2Nt'^2)$ at argument $t'$. Summing exponentials for both signs and optimizing gives an expected maximum absolute sum at most $C\sqrt{Nw\ln(2N)}$. This maximum permits the actual columns to depend on $Y$. Integrate the difference of the two indicators over $0<t<T$ to recover the masked value. After division by $N$ the bound is
\[
 O\big(T\sqrt{w\ln(2N)/N}\big)=O(d^{-\zeta}).
\]

For $L$ when $v_c>\lambda$, and for $H$ if needed, fix all addresses except $J$ and all signs except $X_c$. Use rows $J$ and columns $X_c$. Now $A_c(q)$ is a scalar per column, bounded by two, so take the absolute value of the unweighted sum before averaging. The same estimate holds with $N=N_c$. This covers every omitted effect. The reduction in \cref{app:parity92}, including discarded lists and rounding, costs $O(\chi(k^2d^{-\zeta}+1/k))$. Take $k=\lceil d^{\zeta/3}\rceil$. Bounded upper constructions still apply.
\end{proof}

\para{Combining the ranges.}
If types with $x_c\le\lambda<\kappa_c$ coexist with types below their main-effect costs, one can leave the latter unrestricted under a small additional condition on the former. On each intermediate type require the $P_H$ block condition of \cref{app:parity92} and, for some fixed $\delta>0$,
\[
 \EE\!\left[\ind_{R_c}\big(\E_U|P_H S_c|\big)^{1+\delta}\right]\le d^{o(1)}
\]
with a common prescribed envelope, where $R_c$ denotes regular addresses. Take the intersection of the two query restrictions and retain each type's own item restriction. The sign-pattern proof still sees bounded weights. On the intermediate types, excluding extra queries of probability $O(d^{-\zeta})$ now costs $O(d^{-\zeta\delta/(1+\delta)+o(1)})$ in the retained pairing by H\"older, since $p_c(q)$ is bounded below there. Renormalization costs $O(d^{-\zeta+o(1)})$. A smaller positive power for $k$ absorbs these errors. This extra argument is needed because the added query exclusion can depend jointly on addresses and signs, while the original block condition averages over signs first.

%% file: paper/compact/moment93.tex
\subsection{Sensitivity to Large Scores Below the Interaction Threshold}\label{app:moment93}

For one type write $x=x_c$, $y=y_c$, $\kappa=\kappa_c$, $\zeta=xy/(2x+y)$ and let the query and item addresses have sizes $n,p$, respectively. We keep this orientation for conditioning. Only in the geometric bound do we exchange $(i,k)$ with $(j,l)$ if necessary to put the larger pair first. This exchange preserves each cut up to transpose. Assume $x\le\lambda<\kappa$. The only omitted effect for the lower bound is $H$. Set
\[
       m_{ij}=\E_{X,Y,B}|P_H S(i,X,j,Y,B)|.
\]
\begin{proposition}\label{prop:moment93}
For this budget the conclusion of \cref{thm:fixed8} holds with \cref{eq:block} replaced by
\[
       \frac1{np}\sum_{i,j}m_{ij}^{q}\le\Vlim,\qquad
       1+\frac{\zeta}{\zeta+2(\kappa-\lambda)}<q\le2 .
\]
Here the sum is over all pairs. One can also omit a fraction $d^{-\zeta-t+o(1)}$ with fixed $q,t$ as in the proof and a common prescribed $o(1)$ envelope. The exponent convention at equality with a main-effect cost is unchanged.
\end{proposition}
Equivalently the proof needs $\lambda<\kappa-\zeta(2-q)/(2(q-1))$. For $x=y=1$, $q=1.6$ covers $\lambda=1.3$ but stops at $\sqrt2-1/9$ (excluded). This is a trade between integrability and the allowed number of arbitrary exceptions. One fixed $q<2$ does not reach the endpoint by this proof. Requiring every $q$ arbitrarily close to two with a uniform subpolynomial bound at each fixed $q$ would already give a subpolynomial trimmed second moment. Indeed, dropping the largest allowed fraction $d^{-\zeta}$ bounds that moment by $d^{\zeta(2/q-1)+o(1)}$ for each such $q$, by the same threshold calculation as below.

\begin{proof}
Choose $0<t<\kappa-\lambda$ so that
\[
         (\zeta+t)(2/q-1)<t .
\]
Such a choice is equivalent to the strict lower bound on $q$. Write $\xi=\zeta+t$. Besides any permitted initial exceptions, delete the blocks with $m_{ij}>d^{\xi/q}$. Markov bounds the total deleted fraction by $d^{-\xi+o(1)}$. On the remaining blocks the mean square, divided by the original number of pairs, is at most $d^{\xi(2/q-1)+o(1)}$.

Apply the bounded modification of \cref{app:parity92} to $P_H S$ on these regular blocks. That construction up to replacement uses only a subpolynomial average of the regular first moments, now supplied by H\"older. Write $A$ for its array of $Y_k X_l$ coefficients and $M$ for the array after deletion. Write $A=A_D+A_F$. The $il\mid jk$ rank of $A_D$ is at most $r$ and the $ij\mid kl$ rank of $A_F$ is at most $s$, by separate projection of the dual factors and projection of the sign factor in the field term. The sign tail estimate of \cref{app:fixed8} bounds each retained block norm by $O(\ln d)(m_{ij}+O(d^{-6P}))+O(d^{-P})$. Hence
\[
             \fn M/\sqrt{np}\le d^{\xi(1/q-1/2)+o(1)}.
\]

We need the following observation about \cref{lem:sparse}. Its conclusion holds with $M^\circ$ replaced on both sides by $A+E$, where $A$ is admissible and $E$ is \emph{any} array supported on the exceptional blocks. Indeed discard heavy columns by the same projection. In the remaining columns put the entries of $E$ at the origin of the correction network in place of the negated entries of $A$. Neither the index sets nor the cost change. The corrected tensor is exactly $A+E$ there. The discarded columns are bounded by Cauchy--Schwarz using $\fn{A+E}$. In particular, the corrected array need not vanish on the indicated blocks.

We adapt the signed permutation averaging for a full crossing \citep[Section 2]{houlberg}. Apply the same random signed permutation to indices $i,k$ and an independent one to $j,l$. This orthogonal action fixes $C$ and preserves the rank of each summand on its own cut. The signs kill all entries except $i=k,j=l$ in expectation, and permutations average those remaining entries. Thus a random copy of $M$ has expectation $\mu C$ for $\mu=\ip C M/(np)$. Each copy has the same pairing with $C$. For $L=\lceil d^t\rceil$ independent copies, their average $\bar M$ satisfies
\[
         \E\fn{\bar M}^2\le np\,\mu^2+\fn M^2/L .
\]
Choose a realization no larger than this mean bound. The two averaged summands have ranks at most $Lr$ and $Ls$ on their respective cuts. The average of the copies of $M-A$ is an additive correction supported on a fraction at most $L d^{-\xi+o(1)}=d^{-\zeta+o(1)}$. The supports can differ, which is why the additive form is needed. Apply \cref{lem:sparse} at exponent $\lambda+t<\kappa$ on both cuts, since $B_{x,y}(\zeta)=\kappa^2$. For some $c>0$,
\[
 |\mu|\le d^{-c}\fn{\bar M}/\sqrt{np}
       \le d^{-c}\big(|\mu|+d^{\xi(1/q-1/2)-t/2+o(1)}\big).
\]
The last exponent has negative limit. Absorbing the first term gives a polynomially small pairing.

Finally discard rows with exceptional fraction above $d^{-\xi/2}$. Their proportion is $O(d^{-\xi/2+o(1)})$. By H\"older the regular first moment lost there is $O(d^{-(\xi/2)(1-1/q)+o(1)})$. The sign exclusions, replacements and renormalization of \cref{app:parity92} still cost polynomially little. Its retained-law argument and rounding therefore give the required lower bound, including the factor $\chi$. The bounded upper fits meet the moment test for large $d$.
\end{proof}

To see the difference, take the random flagged table from \cref{app:parity92} with $0<\alpha<1/3$ in the square case. Use a mismatch penalty of amplitude $n^{\alpha/q}$ on these flags, added to a bounded score. The averaged $q$-th moment stays bounded and the added risk is at most $O(n^{-\alpha(1-1/q)})$. Even after both kinds of deletion allowed in \cref{app:parity92}, order $n^{2-\alpha}$ flags remain. For $q<2$ their squared block statistic grows at least as $n^{\alpha(2/q-1)}$ up to a constant. In the other direction the original condition allows arbitrarily large scores on a fraction $n^{-1/3}$, so it does not imply the untrimmed test here.

%% file: paper/compact/geometry.tex
\section{Arithmetic Tensor Geometry for Two Factorizations}\label{app:plane}

This appendix states the external results and derives the estimates needed for retrieval. Lowercase $i,j,k,l$ index four orthonormal bases in that order. The first and third have size $n$, the other two size $p$. The target is
\[
       C_{ijkl}=\ind_{\{i=k\}}\ind_{\{j=l\}},\qquad \fn C^2=np .
\]
The two matrix ranks refer to $ij|kl$ (field branch, budget $s$) and $il|jk$ (separate branch, budget $r$). A tensor is admissible if it is the \emph{sum} of two tensors obeying their respective rank bounds. There is no bound on the size of either summand. Contractions at the four sites preserve both rank restrictions.

\subsection{Geometric Bounds and the Crossing Construction}\label{app:input}

We use the ordinary spectral systems on a Euclidean plane over $\R$. Write $\Delta(F)$ for half the perimeter of the convex hull of a finite set of sites $F$, with distance as the two-point value. A label of size $q$ shared on $D$ is the tensor $\sum_{v=1}^q\bigotimes_{z\in D}e_v$. Write $\mathcal P$ for the supremum of the ordinary logarithmic spectral functionals on the whole plane. We use natural units, multiplying the external base-two prices by $\ln 2$.

\begin{enumerate}[leftmargin=1.6em]
\item A product of shared labels has price $w=\sum_D\Delta(D)\ln q_D$, with multiplicities. Applying linear maps independently at the sites or contracting internal legs locally cannot increase this price \citep[Theorem 4.2, p.~10]{atg}.
\item For $k$ summands on terminal set $F$, the price of the sum is at most the largest price plus $\Delta(F)\ln k$. This follows by taking a direct sum, then identifying the output blocks locally \citep[Eq.~(3.2), p.~9]{atg}. Auxiliary sites can be retained with trivial output legs inside the hull.
\item The existence theorem and real correlation theorem of \citet[Theorems 5.8 and 8.3, pp.~16 and 31]{atg} give, for terminal sets with $\Delta(F)>0$, a product $C$ of shared labels and a nonzero tensor $M$ of the same format,
\begin{equation}\label{eq:external}
 \frac{|\langle C,M\rangle|^2}{\fn C^2\fn M^2}
 \ \le\ \exp\!\left(-\frac{w(C)-\mathcal P(M)}{\Delta(F)}\right).
\end{equation}
Specifically, Theorem 5.8 supplies the modular flat for $k=2$. Theorem 8.3 uses ordinary systems on that entire flat and allows real inputs. With $\gamma$ the absolute Frobenius cosine it gives $w_2(C)-\mathcal P_2(M)\le\Delta(F)\log_2(\gamma^{-2})$ for $\gamma>0$. Here the subscript denotes bits. Multiplication by $\ln2$ gives \cref{eq:external}, with the zero-cosine case immediate. Each target label joins two distinct sites. Omit any size-one label. Auxiliary sites have trivial output factors, so only terminal sites enter the sum rule. The same inequality is stated in \citet[Eq.~(12.3)]{feng}. For several networks their Eq.~(12.8) gives a sharper sum bound that implies the maximum bound above. Thus the norm in the denominator is that of the \emph{sum}. The arithmetic input enters through existence of the modular spectral plane. All learned scores in this paper can be real.
\end{enumerate}

For achievability we use the integral shifted crossing of \citet[Theorem 4.1]{euclidean}, based on the construction of \citet{khoruzhii}. For $x,y>0$, $S=x^2+y^2$ and $|z|<S$, there are dimensions $d^{x+o(1)},d^{y+o(1)}$ at which $C$ is exactly a sum with field and separate ranks bounded by $d^{\sqrt{S+z}+o(1)}$ and $d^{\sqrt{S-z}+o(1)}$. Take the integer parameter $\lceil\log_2 d\rceil$ in that theorem. For the corresponding square converse see \citet[Sections 12 and 14]{feng}. For the clean rectangular case with a common rank budget, the threshold also follows from \citet[Theorem 1 and Section 2]{houlberg}. Uniform spectra on the two address sets give limiting log indices $x,y$ in base $d$. We give the rectangular and sparse estimates explicitly because both the location of the errors and the normalization of the inner product matter here.

\subsection{Rectangular Address Spaces and a Finite Bound}\label{app:rectangle}

Set $x=\log_d n$, $y=\log_d p$, $a=\log_d(s\vee1)$ and $b=\log_d(r\vee1)$. Define
\[
 F_{a,b}(x,y)=\min\left\{x+y-\max(a,b),\
       \sqrt{2(x^2+y^2)}-\sqrt{a^2+b^2}\right\}.
\]
If one branch is absent, its exponent is set to zero. The sign test then reduces to the sign of $x+y-\max(a,b)$ away from equality.

\begin{lemma}[Rectangle]\label{lem:rect}
Suppose $x+y\le M_0$ with $M_0>0$. If $F_{a,b}(x,y)>\epsilon>0$, the squared cosine in \cref{eq:external} of any admissible tensor with $C$ is at most
\begin{equation}\label{eq:one}
             2d^{-\epsilon^2/(8\sqrt2 M_0)} .
\end{equation}
Conversely, for fixed limiting exponents with $F_{a,b}(x,y)<0$, $C$ can be represented exactly with a strict exponent saving in each used branch. Both assertions apply uniformly on compact sets a fixed distance from the boundary.
\end{lemma}
\begin{proof}
Take nonparallel unit vectors $U,V$ and put $i,j,k,l$ at $U,V,-U,-V$. The price of $C$ in units of $\ln d$ is $2(x+y)$, and $\Delta=\|U+V\|+\|U-V\|\le 2\sqrt2$. Choose the angle such that
\[
           g_+=\|xU+yV\|>a+\epsilon/2,\qquad
           g_-=\|xU-yV\|>b+\epsilon/2 .
\]
Both cutoffs are below $x+y$. Their squared sum is less than $2(x^2+y^2)$ by the triangle inequality. The two squared lengths add to $2(x^2+y^2)$, and varying the angle covers the open interval between $(x-y)^2$ and $(x+y)^2$. If one dimension is one, this cosine estimate follows directly. With $y=0$ the target reduces to an identity matrix of size $n$, and the sum has rank at most $r+s$. The squared cosine is at most $(r+s)/n\le2d^{-\epsilon}$, which suffices since $\epsilon<x\le M_0$. Interchange the axes if $x=0$. Assume both dimensions exceed one below.

For the first factorization place two internal sites at $\pm he$, $e=(xU+yV)/g_+$. Send each terminal label to the corresponding site and connect these sites by the field rank index. For $h=\epsilon/[2(x+y)]$ they are in the hull since $h(x+y)/g_+<1$ and $0$ belongs to the hull. The price divided by $\ln d$ is at most
\[
 2x\|U-he\|+2y\|V-he\|+2ha
 \le 2(x+y)-2h(g_+-a)+(x+y)h^2
 \le 2(x+y)-\frac{\epsilon^2}{4(x+y)}.
\]
For the separate term use the same displacement toward $xU-yV$, with $g_->b+\epsilon/2$. The sum and correlation rules prove \cref{eq:one}. The zero tensor has zero pairing throughout. For finite calculations one can replace $h$ by $(g_+-a)/({x+y})$ and evaluate the exact distances, and likewise for $g_-$. Optimizing the angle for these choices gives an explicit one-dimensional bound. A single active branch has the sharper elementary bound $\min(1,(r+s)/(np))$.

For the converse enumerate the $np$ terms in the larger branch if $x+y<\max(a,b)$. Otherwise $2(x^2+y^2)<a^2+b^2$ implies $a,b>0$. Slightly increase both side exponents to $x',y'$ keeping the inequality strict. For $S=(x')^2+(y')^2$ choose
\[
                 \max(-S,S-b^2)<z<\min(S,a^2-S).
\]
The shifted crossing in \cref{app:input} has enough labels. Restrict its four legs to the desired sizes. The strict margins give polynomial slack in both ranks. A finite cover by open neighborhoods with the same constructions proves uniformity. 
\end{proof}

\subsection{Sparse Corrections for Arbitrary Exceptional Values}\label{app:correction}

Use an asymptotic scale $d$, let $n=d^{x+o(1)}$, $p=d^{y+o(1)}$, $0<y\le x\le1$, and keep the terminal order $i,j,k,l$ from \cref{app:plane}. Exchanging $i$ with $j$ and $k$ with $l$ preserves both admissible cuts and the target. For a set $\Omega\subset[n]\times[p]$ write $M^\circ$ for the tensor with every block $M_{ij::}$ indexed by $\Omega$ set to zero. Define
\begin{equation}\label{eq:repair}
  B_{x,y}(\xi)=(x-y)^2+\frac{4x\xi(x+y)}{x+\xi},
  \qquad 0\le\xi\le y .
\end{equation}

\begin{lemma}[A sparse correction with two shared indices]\label{lem:sparse}
Let $|\Omega|\le np\,d^{-\xi+o(1)}$ with $0<\xi\le y$. Suppose $M$ is admissible with field rank at most $d^{a+o(1)}$ and separate rank at most $d^{b+o(1)}$. If
\begin{equation}\label{eq:triple}
       F_{a,b}(x,y)>0,\qquad b^2<B_{x,y}(\xi),
\end{equation}
then for some $c>0$ and all sufficiently large $d$,
\[
      |\langle C,M^\circ\rangle|\le d^{-c}\sqrt{np}\,\fn{M^\circ}.
\]
The power $c$ depends only on the exponents and slack. A uniform starting size also requires uniform control of the $o(1)$ terms. The blocks on $\Omega$ can have arbitrary values. Only the tensor \emph{before} deletion must have the prescribed ranks.
\end{lemma}

\begin{proof}
Choose $0<\xi'<\xi$ such that \cref{eq:triple} still holds with $\xi'$ in place of $\xi$. Put $K=\lceil n d^{-\xi'}\rceil$. First zero every column $j$ containing more than $K$ exceptions by a projection at its terminal, preserving the two ranks. These columns are a fraction at most $d^{-(\xi-\xi')+o(1)}$ of all columns. Their contribution to $\langle C,M^\circ\rangle$ is at most $d^{-(\xi-\xi')/2+o(1)}\sqrt{np}\,\fn{M^\circ}$ by Cauchy--Schwarz. Each retained column has at most $K$ exceptional rows.

\para{One partition for all columns.}
Randomly permute the row labels and split them into $K$ buckets of sizes at most $L=\lceil n/K\rceil$. For fixed column and bucket the probability of at least $t$ exceptions in their intersection is bounded by
\[
      \binom{K}{t}(L/n)^t\le(2\e/t)^t .
\]
Indeed any specified $t$ members fall there with probability at most $(L/n)^t$ by sampling without replacement. Taking $t=\lceil 10\ln d\rceil$ and summing over at most $pK$ choices proves existence of a partition with every load below $t$. Write a row as a bucket $h$ and a within-bucket coordinate $v$. On the exception set, $j,h$ and an ordinal $o\le t$ determine $v$. A single partition is important because the terminal $i$ will recover its label from $(h,v)$ without accessing $j$.

\para{Choosing the angle.}
Put the terminals at $U,V,-U,-V$ and write $u=\|U-V\|$. The identities
\[
       g_-^2=\|xU-yV\|^2=(x-y)^2+xyu^2,\qquad
       g_+^2=2(x^2+y^2)-g_-^2
\]
allow us to choose $0<u<2$ with $g_+>a$, $g_->b$ and $g_-^2<B_{x,y}(\xi')$. In fact the interval for $g_-^2$ has lower end $\max\{(x-y)^2,b^2\}$ and upper end $\min\{(x+y)^2,2(x^2+y^2)-a^2,B_{x,y}(\xi')\}$. The assumptions give a strict gap. Each of the original summands has a price strictly below $2(x+y)$ in units of $\ln d$, by the displacement in \cref{lem:rect}. In the square case at $\xi=1/3$, choose $\xi^{\prime}<1/3$ using strict exponent slack. A right angle at equality would fail to give a strict saving for the correction.

\para{Implementing the correction.}
At the origin store the negative coefficients of $M$ on the remaining exceptional pairs, indexed by $(j,h,o,k,l)$, padding unused ordinals with zeros. The decoder at $z$ uses $(j,h,o)$ to send $v$ to $U$. The labels $j$ and $h$ are each shared among three sites, respectively $(0,V,z)$ and $(0,U,z)$. At $U$ a fixed basis map reconstructs $i$ from $(h,v)$. Send $k,l$ directly from the origin to their terminals. At $z$ the map can be a zero-one incidence tensor. A coefficient is thus copied to its unique required location. No extra normalization or restriction on its sign is needed.

The label rates are $y$ for $j$, $x-\xi'$ for $h$, $\xi'$ for $v$ and zero for the ordinal, up to $o(1)$. With $\Delta_U(z)=(1+\|z\|+\|U-z\|)/2$ and similarly for $V$, the leading price bound is
\begin{equation}\label{eq:tri}
        x+y+y\Delta_V(z)+(x-\xi')\Delta_U(z)+\xi'\|U-z\|.
\end{equation}
At zero it equals $2(x+y)$. Move in the unit direction of $(x+\xi')U+yV$. The right derivative equals
\[
       \frac{x+y-\xi'-\|(x+\xi')U+yV\|}{2}.
\]
This is negative precisely when $u^2<4\xi'(x+y)/(y(x+\xi'))$, which is equivalent to $g_-^2<B_{x,y}(\xi')$. A fixed short step stays inside the hull and gives a strict price saving. Adding the three tensors costs at most $\Delta\ln 3=o(\ln d)$ extra. The resulting tensor is $M^\circ$ on retained columns and zero elsewhere. Its norm is at most $\fn{M^\circ}$. Apply \cref{eq:external} and add back the contribution of the removed columns.
\end{proof}

\subsection{Comparison of Sparse Corrections}\label{app:optimaldecoder}
We derive the three bounds in \cref{tab:repair} for the square case illustrated in \cref{fig:sharing8}. In the notation of \cref{lem:sparse}, both branch exponents $a$ and $b$ are at most the total width exponent $\lambda$.

For $x=y=1$ a rank bound on the correction alone replaces $a$ by $\max\{a,2-\xi\}$ and requires $b^2<4\xi-\xi^2$ in addition to the disk constraint. Sharing just $j$ with the decoder and sending a private ordinal of rate $1-\xi$ gives price $2+\Delta_V(z)+(1-\xi)\|z\|+\|U-z\|$. Its minimum right derivative at zero is $3/2-\xi-\|U+V/2\|$, leading to $b^2<6\xi-2\xi^2$. The two shared labels give $b^2<8\xi/(1+\xi)$. To cover every fixed $b<\sqrt2$, the corresponding sufficient deletion exponents are $2-\sqrt2$, $(3-\sqrt5)/2$ and $1/3$. The implication for likelihood uses half these exponents (\cref{app:decoding}).

%% file: paper/compact/cells8.tex
\section{The Cost of Omitting the Interaction}\label{app:cells8}

\subsection{Adding a Distractor and Refitting the Score}
In the uniform one-positive experiment, fix a score that is applied to each pair separately.
On a list of length $m+1$, write $P,Q$ for the target and model posteriors.
Given a putative positive slot, delete one of the other $m$ slots uniformly.
Under the two posteriors, the probabilities of deleting $i$ are
$P^-_i=(1-P_i)/m$ and $Q^-_i=(1-Q_i)/m$.
The KL divergence between the two joint laws of the positive and the
deleted slot equals $\KLd{P}{Q}$ since the deletion kernels coincide.
Conditioning first on the deletion instead gives $\KLd{P^-}{Q^-}$ plus
the expected divergence of the two posteriors restricted and renormalized
on the remaining slots. These are exactly the shorter-list posteriors.
Under the true law the remaining list has one positive at a uniform
position and $m-1$ independent background draws. Thus
\begin{equation}\label{eq:delete8}
 D_{m+1}(S)-D_m(S)=\E\KLd{P^-}{Q^-}\ge 0 .
\end{equation}
Equality requires $P=Q$ almost surely on the longer lists. In particular
the comparison holds for every width, provided the admissible score
class is unchanged across lengths.

Let $x=(K,L)$ run over $(+,+),(+,-),(-,+),(-,-)$, let $p_+$ be its
strictly positive law for a positive item and let $h=4p_+$.
Use $s_\theta(x)=\theta^\top x$ and
$g_\theta(x)=\exp(s_\theta(x))/\EE\exp(s_\theta(x))$.
The two-slot risk is coercive in $\theta$. Indeed the two cells with
largest and smallest scores have a gap $2\|\theta\|_1$. Their joint
occurrence has probability bounded below, and the target assigns a
uniformly positive mass to the lower-scoring slot. On this event the
cross-entropy grows at least linearly in the gap, while entropy is at
most $\ln 2$. Equation~\eqref{eq:delete8} extends coercivity to all
$m\ge2$. The Hessian is the expected model covariance of the slot
features. It is positive definite since every nonzero direction separates
a pair occurring with positive probability. Thus each minimum $A_m$ is
attained uniquely. If $\ln h$ is nonadditive, no additive score agrees
with every pairwise log odds. Applying \eqref{eq:delete8} at the
$(m+1)$-slot minimizer gives $A_{m+1}>A_m$.

For a list of independent background cells write $\bar h,\bar g_\theta$
for the averages of $h,g_\theta$. The actual list density is $\bar h$.
Expanding the log ratio gives
\[
 D_m(s_\theta)=
 \KLd{p_+}{g_\theta/4}-
 \EE\big[\bar h\ln(\bar h/\bar g_\theta)\big].
\]
The subtracted term is a divergence between list laws and is nonnegative.
It tends to zero by the law of large numbers and bounded convergence.
The convergence is uniform on compact parameter sets, since the score
functions are uniformly bounded there and the four empirical frequencies
converge to $1/4$ in mean. The distributions $g_\theta/4$ range over
all positive product laws on the signs. The divergence to such a law
equals $I_+=I_{p_+}(K;L)$ plus the two marginal divergences.
Consequently $A_m\le I_+$, so every minimizer belongs to the compact
set $\{\theta:D_2(s_\theta)\le I_+\}$. Taking minima yields
$A_m\to I_+$. The more elementary bound $C_m=D_m(0)\ge C_2$
follows directly from \eqref{eq:delete8}.

\subsection{Certified Thresholds and a Ranking Control}
For $R=(80,21,20,19)$, set $p_+=R/140$, so $h=R/35$.
For a background count vector $c$ of sum $m$, put
$\lambda_c=m!/(4^m\prod_i c_i!)$,
$U=\sum_i c_i R_i$, $G_i\propto\exp(\theta^\top x_i)$ and
$V=\sum_i c_i G_i$. Summing over the $\binom{m+3}{3}$ count vectors
gives the loss and its gradient in the active coordinates,
\[
 D_m(s_\theta)=\sum_c\frac{\lambda_c}{35m}
 \sum_i c_iR_i\ln\frac{R_iV}{UG_i},
 \qquad
 \nabla D_m(s_\theta)=\sum_c\frac{\lambda_c}{35m}
 \sum_i c_i x_i\left(\frac{UG_i}{V}-R_i\right).
\]
Repeated cells contribute with their multiplicities. The factor $U/(35m)$
converts background counts into actual list probabilities.

\begin{center}
\small
\begin{tabular}{@{}llrrl@{}}
\toprule
Features & $m$ & $10^{14}e^{\theta_1}$ & $10^{14}e^{\theta_2}$ & Minimum excess (nats)\\
\midrule
$K,L$ & 2 & 152722721106282 & 149706629339276 & $(.01944461,.01944463)$\\
$K,L$ & 3 & 155221780968445 & 152296795206514 & $(.02583453,.02583455)$\\
$K$   & 2 & 160926802918084 & 100000000000000 & $(.05268750,.05268751)$\\
$L$   & 2 & 100000000000000 & 158113883008419 & $(.05602278,.05602280)$\\
\bottomrule
\end{tabular}
\end{center}

The two integer columns specify trial points. Their active gradient
has $\ell_1$ norm below $10^{-12}$. In a Euclidean ball of radius
$10^{-6}$ about each trial, the largest ratio of model weights is
less than $9e^{4\cdot10^{-6}}<10$. The model probability of every
slot is at least $1/(10m)$. In any unit active direction $v$, the
Hessian quadratic form is the expectation of
$\sum_{i<j}Q_iQ_j(v^\top(x_i-x_j))^2$, now indexing slots.
Every squared difference has background expectation two and the
list density is at least $19/35$. The curvature is therefore at least
$(19/35)(m-1)/(100m)>10^{-3}$. Taylor's inequality puts the loss
on the boundary strictly above its value at the center. By convexity
the optimizer lies inside, and the tangent inequality bounds the loss
error by $10^{-18}$. For the two joint fits, $\theta_1-\theta_2>2\cdot
10^{-6}$ and $\theta_2>10^{-6}$ at the trial points. Both minimizers
therefore rank all four cells in the order of $R$, with equality
precisely within cells.

\para{Reproduction.}
Run \texttt{python experiments/cells/cells.py --check} from the source
root. The program verifies rational witnesses for $2\le m\le20$.
It rounds outwards to multiples of $10^{-32}$ internally and reports
interval endpoints on a $10^{-14}$ grid. For each logarithm it extracts
an integer power of two, then uses $u=(x-1)/(x+1)$ for $1\le x\le2$ and
\[
 0\le\ln x-2\sum_{j=0}^{27}\frac{u^{2j+1}}{2j+1}
 \le\frac{2u^{57}}{57(1-u^2)} .
\]
This follows by integrating the geometric series and bounding its tail.
The same arithmetic gives $.10346158<C_2<.10346159$ and
$.03648395<I_+<.03648396$. In particular the one-sign costs exceed
$I_+$. The bounds $0.0324236<A_7<0.0324237$ and
$0.0329794<A_8<0.0329795$ place the tolerance in \cref{sec:example}
strictly between the two optima. This crossing persists under small changes to the weights by uniform coercivity and continuity of the minima.

As a control, the positive weights $(6,3,2,1)$ induce the same
full ordering, including within-cell ties. Since $6\cdot1=3\cdot2$,
their log scores are additive and $A_m=0$ at every length.

\subsection{Prior Weights at Fixed List Length}\label{app:priors8}
For a deterministic prior $\pi$, fixed single-type law $h$ and fixed additive fit with normalized density $g$, write $\bar h_\pi=\sum_i\pi_i h_i$, and similarly $\bar g_\pi$. The same expansion as for uniform lists gives
\[
 D_\pi=\KLd{h/4}{g/4}
      -\EE\big[\bar h_\pi\ln(\bar h_\pi/\bar g_\pi)\big].
\]
The second term is convex in $\pi$ by joint convexity of relative entropy. Thus $D_\pi$ is symmetric and concave, and so is its infimum over additive fits, since the hypograph is an intersection of convex sets. The same reasoning applies to the null score.

Enumerate the $4^3$ sign triples with probability $1/64$ before tilting and use weights $\pi_jR_j,\pi_jG_j$ in the list sums. More explicitly let $Z=\sum_j\pi_jR_j$, $V=\sum_j\pi_jG_j$. The loss is the background mean of $\sum_j\pi_j R_j\ln(R_j V/(Z G_j))/35$ and the gradient the mean of $\sum_j\pi_j x_j(ZG_j/V-R_j)/35$.

\para{Matching the total competition.}
The two priors $(37,37,19)/93$ and $(25,25,43)/93$ both have squared norm $3099/8649$. The two trials in the integer units of the preceding table are $(154985795523952,152053417623324)$ and $(155040901433232,152111440115840)$. The loss intervals are $(.02498320,.02498321)$ and $(.02501228,.02501229)$. The $\ell_1$ gradient norm is below $10^{-12}$ for each trial. Throughout the same trial balls, each model probability is at least $\pi_i/10$. Summing over all slot pairs gives a curvature lower bound $(19/35)(1-3099/8649)/100>10^{-3}$. Both priors are convex combinations of permutations of $(.5,.5,0)$, so their null losses exceed $.103$. This example was selected to straddle the target and illustrates a distinction at fixed signal, even though the leading weak-signal loss is identical.

\subsection{The First Length Beyond a Fixed Width Budget}\label{app:horizon84}
Consider one square type, uniform priors and a fixed nonadditive log density. Let $g_*/4$ be the product of the positive marginals, $C_*=\EE(h-g_*)^2/2>0$. Then
\[
 A_m=I_+-C_*/m-C_*\beta_*/m^2+O(m^{-3}),
\]
where $\beta_*$ depends only on those four cells. Take $w_n=n^{\lambda+o(1)}$, $1<\lambda<\sqrt2$, and $\eps_n=I_+-\Delta_n$ with $\Delta_n\downarrow0$ and $\ln(1/\Delta_n)=o(\ln n)$. Under \cref{eq:block} the first length $M_n$ at which this budget fails satisfies
\[
 M_n=1+\left\lfloor C_*/\Delta_n+\beta_*+O(\Delta_n)\right\rfloor .
\]
The uniform error in \cref{thm:fixed8} is $o(\Delta_n^3)$. Thus the correction determines the integer except near a rounding boundary. The exact cutoffs in \cref{fig:threshold8} concern $A_m$. A finite model capturing part of the interaction can fail later.

Fix a positive four-cell law $h/4$ with nonadditive log density. Write $(p,q,t)=(\EE[hK],\EE[hL],\EE[hKL])$ for the three means, $u=pq$, $c=t-u\ne0$. The product of the two marginals has density $g_*=(1+pK)(1+qL)$, so $h-g_*=cKL$. Put
\[
 C_*=c^2/2,\qquad \beta_*=2(p^2+q^2)-u^2+(t+u)^2/2 .
\]
For the four weights these are $121/4802$ and $217537/240100$. We derive the correction because dropping it can move the predicted crossing by a whole slot.

Write $J(\theta)=\KLd{p_+}{g_\theta/4}$ and $C(\theta)=\EE(h-g_\theta)^2/2$. On the compact ball containing all additive minimizers and $\theta_*=\arg\min J$, let $X=h-1$, $Y=g_\theta-1$, $(U,V,W)=\EE[(X^2,Y^2,XY)]$. Expand $(1+\bar X)\ln((1+\bar X)/(1+\bar Y))$ in the list means through degree five. The linear term has mean zero and the quadratic contributes $C(\theta)/m$. In degree three only equal indices survive. In degree four the three pairings give the leading term, with all-equal indices contributing $O(m^{-3})$. In degrees five and six, a singleton index has zero expectation, leaving $O(m^2)$ and $O(m^3)$ terms respectively. The sixth derivatives are uniformly bounded by positivity and compactness, so the remainder is bounded in mean by a constant times $\EE[\bar X^6+\bar Y^6]$. Subtracting the list divergence gives
\[
 D_m(s_\theta)=J(\theta)-C(\theta)/m-B(\theta)/m^2+O(m^{-3}),\qquad
 B=\EE[-X^3/6+XY^2/2-Y^3/3]+U^2/4-WV+3V^2/4 .
\]
The Hessian of $J$ is uniformly positive definite on the ball. Comparing the minimizer with $\theta_*$ gives $a\|\theta-\theta_*\|^2\le b\|\theta-\theta_*\|/m+O(m^{-2})$ for constants $a,b>0$, hence distance $O(1/m)$. On this scale complete the square in $J-C/m$, testing $\theta_*+(J''_*)^{-1}\nabla C_*/m$ for the reverse inequality. Since $J_*=I_+$,
\[
 A_m=I_+-C_*/m-\big[B_*+\tfrac12\nabla C_*^\top(J''_*)^{-1}\nabla C_*\big]/m^2+O(m^{-3}) .
\]
Here stars denote evaluation at $\theta_*$. Substituting $X-Y=cKL$ gives $B_*=c^2V_*/2+(2uc+c^2)^2/4$, with $V_*=p^2+q^2+u^2$. Since $J''_*=\operatorname{diag}(1-p^2,1-q^2)$ and $\nabla C_*=-cJ''_*(q,p)^\top$, the bracket equals $C_*\beta_*$.

For the budget and tolerance above, consider the first length at which the budget fails. Uniformly in length \cref{thm:fixed8} puts the infimum under \cref{eq:block} within $O(n^{-\nu})=o(\Delta_n^3)$ of $A_m$. For $m=x_n+s$, $x_n=C_*/\Delta_n+\beta_*$ and $|s|\le2$, we have $A_m-\eps_n=s\Delta_n^2/C_*+O(\Delta_n^3)$. For sufficiently large fixed $K_0$ the budget therefore succeeds at $\lfloor x_n-K_0\Delta_n\rfloor$ and fails at $1+\lfloor x_n+K_0\Delta_n\rfloor$. Deletion in \cref{eq:delete8} brackets the first failure as claimed.

\para{Checking the predicted crossings.}
For each long list in \cref{fig:threshold8}, $M$ is the first $m$ with $A_m>\eps$. We bound both margins from below.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
$\eps$ & $M$ & $\eps-A_{M-1}$ exceeds & $A_M-\eps$ exceeds\\
\midrule
$.036$ & 53 & $9.08\cdot10^{-6}$ & $3.71\cdot10^{-7}$\\
$.0364$ & 302 & $8.44\cdot10^{-9}$ & $2.70\cdot10^{-7}$\\
$.03648$ & 6,369 & $5.74\cdot10^{-11}$ & $5.63\cdot10^{-10}$\\
$.036483$ & 26,319 & $1.84\cdot10^{-11}$ & $1.79\cdot10^{-11}$\\
$.0364839$ & 438,592 & $6.28\cdot10^{-14}$ & $6.80\cdot10^{-14}$\\
\bottomrule
\end{tabular}
\end{center}
The trials $(u,v)$ in \texttt{cells/horizon.csv} specify $g=(1+10^{-14}uK)(1+10^{-14}vL)$. For $Y=h$ and $Y=g$ evaluate $\EE\bar h\ln\bar Y$ with $x=1-\bar Y$ by the finite identity
\[
 \ln(1-x)=-\sum_{j=1}^{25}x^j/j-x^{26}\int_0^1\frac{t^{25}}{1-tx}\,\dd t,\qquad x<1 .
\]
The absolute weighted error is at most $\EE[\bar h x^{26}]/(26\min(1,\min Y))$. For either sign feature $z$, the gradient in logit coordinates is $\EE[\bar h\,\overline{gz}/\bar g]-\EE[h z]$. Expand $1/\bar g$ through degree 25 in $1-\bar g$. The error is at most $\EE[\bar h(1-\bar g)^{26}]$ by $|\overline{gz}|\le\bar g$.

To compute the moments, write $U_f(t)=\EE[f e^{t(1-Y)}]$ for one slot. Derivatives at zero of $U_h U_1^{m-1}$, divided by $m^j$ at order $j$, give $\EE[\bar h x^j]$. For the gradient use $(U_{hgz}U_1^{m-1}+(m-1)U_h U_{gz} U_1^{m-2})/m$ with $Y=g$, separating equal and distinct slots. Using the earlier log and curvature bounds, \texttt{cells/horizon.py} verifies all intervals and predictions with rational arithmetic. A gradient norm below $10^{-10}$ costs at most $10^{-16}$ in loss.

%% file: paper/compact/precision.tex
\section{Arbitrary Candidate Priors and Unbounded Scores}\label{app:precision}

\input{compact/many}

\subsection{Competition from an Additional Distractor}
Consider a first stage with one positive record from $P$ and $m-1$ independent distractors from $Q$, conditional on a common context. Assume $P\ll Q$ and randomize the slot order uniformly. Let $\ell=\dd P/\dd Q$ and let $\pi$ be the normalized likelihood ratios of these first-stage records. Conditional on the observed records the positive has this posterior. Thus, writing $c_+$ and $\ell_+$ for the type and likelihood ratio of the actual positive,
\[
 \omega_c(m)
 =\E\left[\ind_{\{c_+=c\}}\frac{\sum_{i=1}^{m-1}\ell_i}
                                     {\ell_++\sum_{i=1}^{m-1}\ell_i}\right].
\]
Indeed, averaging $1-\pi_j$ at the positive slot of type $c$ gives the defining sum of $\pi_j(1-\pi_j)$. This calculation uses the first-stage distribution before the additional fields are drawn. Conditional on the context and the positive, $a=\ell_+>0$ almost surely and $z/(a+z)$ is increasing and subadditive for $z\ge0$. For the latter property split the numerator $z+z'$ and decrease the denominator separately in the two terms. Coupling a second distractor with the first proves both inequalities in the two-to-three comparison. The dimension bound itself allows any law of $W$.

\subsection{Centering a Score Using Its Competitors}
Write $q$ for the full query and $\lambda_j=\ln h_{c_j}(K_j,L_j)$. Put $R_j=S_j-\lambda_j$ and
\[
 g_j(q,W)=
    \frac{\sum_{k\ne j}\pi_k\,\EE[R_k\mid q,W]}{1-\pi_j}
 \quad (\pi_j<1),\qquad
 \varphi(v)=
 \begin{cases}
    v^2,& |v|\le1,\\
    2|v|-1,&|v|>1.
 \end{cases}
\]
Use $g_j=0$ if $\pi_j=1$. Constants below may depend on the uniform upper bounds on the coefficients and on $\tau$. In particular $|\lambda_j|\le C\tau$ and $h_{c_j}$ is bounded above and away from zero. For arbitrary real scores,
\begin{equation}\label{eq:hub8}
      \EE\sum_j\pi_j(1-\pi_j)\varphi(R_j-g_j)\le C D_m(S).
\end{equation}
To prove this, let $p$ denote the true posterior and $u=\ln\sum_j p_j e^{R_j}$. Then
\[
 \KLd{p}{Q(S)}
 =\sum_j p_j\big(e^{R_j-u}-1-(R_j-u)\big)
 \ge \frac{1}{2\e}\sum_j p_j\varphi(R_j-u).
\]
The scalar inequality follows from the second derivative on $[-1,1]$ and the supporting lines at its endpoints. Multiply by the density $\sum_j\pi_j e^{\lambda_j}$ of the observed list relative to the reference law. The weight of slot $j$ becomes $\pi_j e^{\lambda_j}\ge c_0\pi_j$. Convexity, evenness and $\varphi(2v)\le4\varphi(v)$ imply $\varphi(a-b)\le2\varphi(a)+2\varphi(b)$. Hence
\[
 \EE\sum_{j,k}\pi_j\pi_k\varphi(R_j-R_k)\le C D_m(S).
\]
Given $q,W$ and item $j$, average over the other items and the index $k\ne j$ with weights $\pi_k/(1-\pi_j)$. The reference items are conditionally independent, so Jensen's inequality gives \cref{eq:hub8}. This centering only enters a lower bound.

\subsection{Proof of the Width Bound for Shrinking Tolerances}\label{app:rates}
\begin{proof}[Proof of \cref{thm:exponent}]
\emph{Construction.}
Use the exact log density on active types and zero on all others. Write $E_j$ for this score minus $\lambda_j$. Let $q_j(u)$ be proportional to $\pi_j\exp(\lambda_j+u E_j)$ with the probabilities summing to one. The second derivative of the log normalizer is the variance of $E$ under $q(u)$. Taylor's integral formula gives
\[
 \KLd{p}{Q(S)}
 =\int_0^1(1-u)\sum_{j<k}q_j(u)q_k(u)(E_j-E_k)^2\,\dd u .
\]
Since $q_j(u)\le C\pi_j$ and $|E_j|\le C\tau\ind_{\{e_{c_j}\ge\eta\}}$, the bounded density of the list gives
$D_m(S)\le C\tau^2\sum_{e_c\ge\eta}\omega_c\le \tau^2d^{-\eta+o(1)}$.
This includes the boundary $e_c=\eta$ because the accuracy requirement allows a subpolynomial factor.

For type $c$, the separate branch implements $K=BY_I$ and $L=BX_J$ by summing over the $n_c$ query or $N_c$ candidate addresses, respectively. A constant costs one coordinate. To fit $H=X_JY_I$, contract the $k,l$ indices of $C_{ijkl}$ from \cref{app:plane} against $Y_k,X_l$. The $ij\mid kl$ factors then give field coordinates and the $il\mid jk$ factors give separate coordinates. By \cref{lem:rect} any common rank exponent strictly above $\kappa_c$ suffices. Gate the outputs by the candidate type, concatenate the finitely many fits and let the exponent slack decrease to zero in the infimum. This proves the upper bounds, including the empty active set.

\emph{Necessity.}
Take an active type $c$ with $|t_c|\ge t_0>0$ and put $\Gamma_c=\delta+\eta-e_c$. Use the probability measure on slots and background experiments with weights $\ind_{\{c_j=c\}}\pi_j(1-\pi_j)/\omega_c$. Condition on $W$, the slot, all other query types' fields and $B_j$. The remaining pair has independent uniform addresses and independent sign vectors. By \cref{eq:hub8}, some such conditional experiment satisfies
\[
 \E'\varphi(S_j-g_j-\lambda_j)\le
 C D_m(S)/\omega_c\le \tau^2 d^{-(\eta-e_c)+o(1)},
\]
where $\E'$ denotes its expectation. Put $V=(S_j-g_j)/\tau$ and $F=\lambda_j/\tau$. At the fixed conditioning values, subtracting $g_j$ costs at most one extra separate coordinate and both cuts are preserved. The function $F$ is uniformly bounded and
\[
             \E'[HF]=t_c.
\]
Indeed $H$ is centered and orthogonal to both $K$ and $L$ even with $B_j$ fixed. Define $T=(V-F)\ind_{\{|\tau(V-F)|>1\}}$. The quadratic and linear parts of $\varphi$ give
\[
 \E'|V-T-F|^2\le d^{-(\eta-e_c)+o(1)},\qquad
 \E'|T|\le\tau d^{-(\eta-e_c)+o(1)}=d^{-\Gamma_c+o(1)} .
\]
Thus $\E'(V-T)^2=O(1)$ and $\E'[HV]=t_c+o(1)$.

Write $x=x_c$, $y=y_c$ and swap the address roles and their sign vectors if needed, which preserves both cuts. For field and separate rank exponents $a,b$ the correlation in the last display contradicts \cref{thm:robust} whenever
\[
 F_{a,b}(x,y)>0,\qquad b^2<B_{x,y}(\min\{y,2\Gamma_c\}).
\]
If $\Gamma_c\ge\gamma_c$, the argument of $B_{x,y}$ is at least $xy/(2x+y)$. At this value \cref{eq:repair} gives $x^2+y^2$ and $B_{x,y}$ is increasing. Any total exponent $b<\kappa_c$ therefore gives a contradiction upon setting $a=b$. Apply this to a maximizing type as in the statement.
\end{proof}

\para{Types with only main effects.}
Write $n_c=d^{u_c+o(1)}$, $N_c=d^{v_c+o(1)}$, so $x_c=\max(u_c,v_c)$ and $y_c=\min(u_c,v_c)$. For any types with $t_c=0$ throughout, the upper bound in \cref{thm:exponent} can use the smaller cost $\max\{u_c\ind_{\{a_c\ne0\}},v_c\ind_{\{b_c\ne0\}}\}$ in place of $\kappa_c$ for a fixed pattern of zero coefficients. The construction above gives these costs directly. If a maximizing active type is of this form and a coefficient attaining its positive cost is bounded away from zero, no additional threshold on $\Gamma_c$ is needed.

Indeed the same conditional experiment gives $\E'[VK]=a_c+o(1)$ and $\E'[VL]=b_c+o(1)$. For $K$, fix $X,J$ and let $P$ be the orthogonal projector onto the column space of the matrix $V(I,Y)$. It has rank at most $r+s+1$ by the two factorizations. On $\|PY\|_\infty\le 5\sqrt{\ln d}$ replace $Y$ by $PY$ in the inner product with $V(\cdot,Y)$, since this event does not depend on $I$. The $V-T$ contribution is $O(\sqrt{(r+s+1)/n_c})$ after averaging by Cauchy--Schwarz and $\E_Y\|PY\|^2=\rank P$. The tail costs at most $5\sqrt{\ln d}\,\E'|T|=o(1)$. On the complement use $Y$ itself. This costs $o(1)$ by the same moment bounds since each row of $P$ has norm at most one and the sign tail bound gives probability at most $2n_c d^{-25/2}$. Thus any width exponent below $u_c$ forces $\E'[VK]=o(1)$. For $L$ fix $I,Y$ and project $X$ in the matrix indexed by $J,X$ to obtain the analogous conclusion below $v_c$. Here $B_j$ is fixed in both calculations.

%% file: paper/compact/many.tex
\subsection{Width When the Accuracy Target Tightens}\label{app:tightening}

A width transition can persist without \cref{eq:block} when the accuracy requirement tightens with task size. We keep arbitrary lengths and priors and now allow \emph{all} real scores in \cref{eq:class}. The type set remains fixed and finite. Assume bounded coefficients and $0<\tau=d^{-\delta+o(1)}\le C$, $\delta\ge0$. Recall that the address sizes in decreasing order are $d^{x_c+o(1)},d^{y_c+o(1)}$ with $0<y_c\le x_c\le1$. Write $\omega_c=d^{-e_c+o(1)}$, allowing $e_c=\infty$ for zero or superpolynomially small weight.

For $\eta>0$, let $b_\eta$ be the infimum of $b\ge0$ for which scores of width at most $d^{b+o(1)}$ attain
\[
                D_m(S)\le\tau^2d^{-\eta+o(1)} .
\]
Ignoring type $c$ costs at most a constant times $\tau^2\omega_c$. Thus only types with $e_c<\eta$, called active, need be represented to meet this rate. Set
\[
 \kappa_c=\sqrt{x_c^2+y_c^2}, \qquad
 \gamma_c=\frac{x_cy_c}{4x_c+2y_c}.
\]

\begin{theorem}[Dimension from competition]\label{thm:exponent}
For arbitrary main effects and interactions as above,
\[
                 b_\eta\le\max_{e_c<\eta}\kappa_c .
\]
An empty maximum gives equality at zero. Otherwise equality holds if some maximizing active type has $|t_c|$ bounded away from zero and
\[
                    \delta+\eta-e_c\ge\gamma_c .
\]
\end{theorem}

On such a type the loss forces correlation with $H$ even after a query shift. For large errors it controls only the first absolute moment. Sharing two labels handles this tail at the stated threshold. The proof follows in \cref{app:rates}.

\para{A change in the active set.}
Choose a single type for the list by a fair coin. The two address sizes coincide within each type, at $\lceil\sqrt d\rceil$ and $d$, respectively. Use only the product effect, $t_c=1$, with fixed $\tau$. Choose a uniformly random anchor slot. Give it and each other retained slot equal prior mass, with zero elsewhere. Retain each other slot independently with probability one for type one and $1/d$ for type two. With $N$ retained distractors total competition is $N/(1+N)$, between $\ind_{\{N>0\}}/2$ and $\ind_{\{N>0\}}$. As $m$ rises from $\lceil\sqrt d\rceil$ to $d$, $e_1=0$ throughout while $e_2$ falls from $1/2$ to zero. At $\eta=1/6$ the second type becomes active and the minimum width exponent rises from $1/\sqrt2$ to $\sqrt2$.

\para{Why fixed accuracy also matters.}
Holding the positive and i.i.d.\ distractor laws fixed, likelihood-ratio priors give
$\omega_c(2)\le\omega_c(3)\le2\omega_c(2)$
(\cref{app:precision}). A factor of two leaves $e_c$ unchanged. Detecting the transition caused by one distractor in \cref{cor:threshold} requires the actual loss gap.

\para{A transition without a moment condition.}
Suppose $\delta>0$ and $\delta\ge\gamma_c$ for each nonzero interaction omitted at exponent $\lambda$. Away from the effect costs, let $A_c$ sum the squares of the coefficients among $a_c,b_c,t_c$ with cost greater than $\lambda$. At width $d^{\lambda+o(1)}$, \cref{app:weak8} gives
\[
 \inf_{r+s\le w}D_m(S)
 =\tfrac12\tau^2\sum_c\omega_c A_c+o(\tau^2\chi).
\]
For a square type, uniform priors and $(a,b,t)=(3,2,1)$ with $\delta\ge1/6$, the intermediate loss divided by $\tau^2$ tends to $(1-1/m)/2$ at each fixed length. A common tolerance $.29\tau^2$ gives a jump at three with unrestricted scores. The absolute tolerance here vanishes. The fixed-signal experiments in \cref{sec:learn90} use \cref{thm:fixed8}.

%% file: paper/compact/decoding.tex
\section{A Robust Correlation Bound for Nonlinear Features}\label{app:decoding}

Let $n=d^{x+o(1)}$, $p=d^{y+o(1)}$ with $0<y\le x\le 1$. Let $i,j$ be uniform in $[n],[p]$, respectively. Let $X,Y$ be vectors of $p,n$ independent fair signs, with all four fields independent. Write $D_*=\max(n,p)$ for a bound on both dimensions. In this section expectations use this product distribution. Write $Z=X_jY_i$. The two branches are arbitrary functions on these finite sets. In particular, their dependence on $X$ and $Y$ can be nonlinear.

\begin{theorem}[Correlation with an integrable error]\label{thm:robust}
Let $V$ be a two-branch function of widths $r\le d^{b+o(1)}$ and $s\le d^{a+o(1)}$. Suppose there is a decomposition
\begin{equation}\label{eq:decr}
             V=V_0+T,\qquad \E V_0^2\le C_0,\qquad
             \E|T|\le d^{-\gamma+o(1)}
\end{equation}
for fixed $C_0<\infty$ and $\gamma>0$. The two parts in \cref{eq:decr} need not have low rank. Set $\xi=\min(y,2\gamma)$. If \cref{eq:triple} holds then $|\E ZV|=o(1)$, uniformly for fixed slack and moment envelopes.
\end{theorem}

\begin{proof}
For a score $W$ define
\[
     (\proj W)_{ijkl}=\E_{X,Y}[W_{ij}(X,Y) X_lY_k].
\]
Projection preserves both ranks. For the separate branch, its two factors are projected against $X_l$ and $Y_k$ separately. For the field branch only the second factor changes. Also
$\E ZW=(np)^{-1}\langle C,\proj W\rangle$. Bessel's inequality would suffice if $T$ were controlled in second moment. We first bound the scores on a large product set, then control the number of blocks where the projected first moment is too large.

\subsection*{Step 1. A bounded modification preserving both ranks}
At fixed $X,Y$ view $V$ as a vector on the $np$ addresses. Let $P$ be orthogonal projection off the span of the $s$ field factors on $(i,j)$ and put $V^\perp=PV$. Since $\E|V|=O(1)$,
\[
       \E_{X,Y}\sum_{ij}|V^\perp_{ij}|\le
       \sqrt{np}\,\E_{X,Y}\sum_{ij}|V_{ij}|=O(d^{3+o(1)}).
\]
For fixed $X$ every $Y$-section of $V^\perp$ lies in the same linear space of dimension at most $pr\le d^3$ for large $d$. It is spanned by the separate candidate coordinates at all $j$.

By the envelope argument of \cref{app:fixed8}, there is a common $H(Y)\ge0$ with $\E H\le pr$ and $|f(Y)|\le H(Y)\|f\|_1$ on this space.

Retain the $X$ for which the sum of the section norms is at most $d^{15}$ and the $Y$ with $H(Y)\le d^{15}$. The product set $D$ omits probability $O(d^{-11})$. On $D$ all entries of $V^\perp$ have magnitude at most $d^{30}$. Let $B$ be the event $\max_{ij}|V_{ij}|>d^{68}$, of probability $O(d^{-65})$. Put
\[
     \widetilde V=\ind_D(V\ind_{B^c}+V^\perp\ind_B).
\]
Inside $D$ the change on $B$ subtracts a function in the field span, using coefficients depending only on the pair $(X,Y)$. It can be implemented by changing the existing field factors on that pair. Multiplication by $\ind_D$ preserves the separate factorization because $D$ is a product. Thus both widths are preserved. The projection $P$ itself need not preserve the separate rank. We only use it through this change in the other branch.

By Cauchy--Schwarz on $V_0$, the first moment bound on $T$, and $d^{30}\Pr(B)=O(d^{-35})$, we have
\begin{equation}\label{eq:ctarget}
                 |\E Z(\widetilde V-V)|=o(1).
\end{equation}

\subsection*{Step 2. From a scalar tail to a sparse set of blocks}
Write $\proj\widetilde V=M_0+G$, projecting
$\ind_D(V_0\ind_{B^c}+V^\perp\ind_B)$ and $\ind_{D\cap B^c}T$, respectively. With $\av=(np)^{-1}\sum_{ij}$, Bessel gives $\av\fn{(M_0)_{ij::}}^2=O(1)$, using $d^{60}\Pr(B)=O(d^{-5})$. We claim
\begin{equation}\label{eq:G}
        \av\fn{G_{ij::}}\ \le\ 512\ln d\,\E |T|+O(d^{-50}).
\end{equation}
For any $n$-by-$p$ matrix $D_0$ of Frobenius norm one, $\Pr(|Y^\top D_0X|>512\ln d)\le 4d^{-126}$. With failure probability at most $2d^{-127}$, each row dotted with $X$ has magnitude at most $18\sqrt{\ln d}$ times its norm, by the sign moment generating function. Then condition on $X$ and apply the same inequality to $Y$. The bilinear form is bounded by $\sqrt{np}\le D_*\le d^2$ deterministically for large $d$. On $D\cap B^c$, $|T|\le d^{68}+|V_0|$. Thus the exceptional contribution to a pairing at any address is at most
\[
        4d^{70-126}+2d^{2-63}\big(\E_{X,Y}|(V_0)_{ij}|^2\big)^{1/2}
            =O(d^{-50}),
\]
since the last norm is $O(\sqrt{np})=O(d^2)$. Taking the supremum over $D_0$ at each address gives \cref{eq:G}.

Choose $0<\xi_0<\xi$ so \cref{eq:triple} remains strict with $\xi_0$ in place of $\xi$. Delete the blocks with $\fn{G_{ij::}}>d^{\xi_0/2}$. Their fraction is $o(d^{-\xi_0})$ by \cref{eq:G}. The remaining average squared block norm of $G$ is $o(1)$. The deleted contribution to the normalized target pairing is $o(1)$ by \cref{eq:G} for $G$ and Cauchy--Schwarz for $M_0$. Apply \cref{lem:sparse} to the admissible tensor $\proj\widetilde V$, whose norm \emph{after} deletion is $O(\sqrt{np})$. Its remaining normalized pairing vanishes. Equation \eqref{eq:ctarget} completes the proof.
\end{proof}

%% file: paper/compact/weak8.tex
\section{Weak Signals Without a Score Bound}\label{app:weak8}

Use the model in \cref{sec:setup} with bounded coefficients, $\tau=d^{-\delta+o(1)}$, $\delta>0$, and any $m=m(d)\ge2$ and law of $W$. Write $\chi=\sum_c\omega_c$. For $w=d^{\lambda+o(1)}$ and $\lambda\ge0$ away from the effect costs, let $F_c=a_cK+b_cL+t_cH$ and let $R_c$ be the part of $F_c$ that costs more than $\lambda$. Thus
\[
 A_c=\EE R_c^2
 =a_c^2\ind_{\{\lambda<u_c\}}+b_c^2\ind_{\{\lambda<v_c\}}
       +t_c^2\ind_{\{\lambda<\kappa_c\}} .
\]
Here and below a one-item expectation for type $c$ uses its background law, including the full query. Suppose $\delta\ge\gamma_c=x_cy_c/(4x_c+2y_c)$ for each omitted interaction with $t_c$ not identically zero. Then
\begin{equation}\label{eq:weakgeneral84}
 \inf_{r+s\le w}D_m(S)
    =\frac{\tau^2}{2}\sum_c\omega_c A_c+o(\tau^2\chi).
\end{equation}
The error is uniform in list length and prior law, even when $\chi\to0$. At $\chi=0$ the loss is identically zero. At a cost, treating tied effects as retained for the lower bound and omitted for the upper gives the corresponding inequalities. Only the interactions omitted in the lower bound require the condition on $\delta$.

\para{Achievability.}
Use $\tau(F_c-R_c)$, implemented as in \cref{app:rates} with strict exponent slack, or zero if nothing is retained. Write $F_j,R_j$ for the effects at slot $j$. Since $\EE F_c=0$ and the coefficients are bounded, $\ln h_j=\tau F_j+O(\tau^2)$. In \cref{eq:curvature} all interpolated probabilities are $(1+O(\tau))\pi_j$ and the list density is $1+O(\tau)$. Each squared error difference equals $\tau^2(R_j-R_k)^2+O(\tau^3)$. Conditional on the query and $W$, these effects are independent across slots and centered. Taking expectations gives the leading term of \cref{eq:weakgeneral84} with error $O(\tau^3\chi)$ since $\EE\sum_{j<k}\pi_j\pi_k=\chi/2$. The zero score likewise costs $O(\tau^2\chi)$.

\para{The scale of each type.}
Restrict to scores no worse than zero and suppose $\chi>0$. For $\omega_c>0$ set $\theta_c=\omega_c/\chi$. Average the competitor means $g_j(q,W)$ of \cref{app:precision} over $W,j$ with weights $\pi_j(1-\pi_j)\ind_{\{c_j=c\}}/\omega_c$, obtaining a query function $g_c(q)$. The score and one-item background law at fixed type do not depend on the other slots. Thus Jensen's inequality in \cref{eq:hub8} gives
\[
 \theta_c\,\EE\varphi(S_c-g_c-\ln h_c)\le C\tau^2 .
\]
Average $S_c-g_c$ over unused query fields and divide by $\tau$, calling the result $V=V^{(c)}$. This averaging preserves both cuts by independence, and subtracting $g_c$ adds at most one dual coordinate. Jensen gives the same estimate with $\tau V$ replacing $S_c-g_c$. Put $E=V-\tau^{-1}\ln h_c$ and $T=E\ind_{\{|\tau E|>1\}}$. The two parts of $\varphi$ and boundedness of $\tau^{-1}\ln h_c$ imply
\[
 \EE|\theta_c T|\le C\tau,\qquad
 \EE[\theta_c^2(V-T)^2]\le C\theta_c .
\]
Weighting the score before applying the correlation estimates avoids any lower bound on the relative competition $\theta_c$.

\para{Excluded directions.}
Condition on either value of $B$. The two moment bounds increase by at most a factor of two. For $\lambda<\kappa_c$ and $\delta\ge\gamma_c$, apply \cref{thm:robust} to $\theta_c V$ after exchanging axes if necessary. Indeed $\xi=\min(y_c,2\delta)\ge x_cy_c/(2x_c+y_c)$, so $B_{x_c,y_c}(\xi)\ge\kappa_c^2>\lambda^2$ and $F_{\lambda,\lambda}(x_c,y_c)>0$. Hence $\EE[H\theta_c V]=o(1)$.

For $\lambda<u_c$, fix $X_c,J,B$ and project onto the column space of the matrix of $\theta_c V$ with rows $I_c$ and columns $Y$. Write $P$ for the projector. Both branches factor across this cut, so $\rank P\le w+1$. In the pairing with a column of $\theta_c V$ use $PY$ instead of $Y$ on $\|PY\|_\infty\le5\sqrt{\ln d}$, an event independent of $I_c$. On its complement use $Y$. By Cauchy--Schwarz, $\E_Y\|PY\|^2=\rank P$ and the sign tail bound,
\[
 |\EE[K\theta_c V]|
 \le C\left(\sqrt{(w+1)/n_c}+\sqrt{2n_c d^{-25/2}}+\tau(1+\sqrt{\ln d})\right)=o(1).
\]
For $\lambda<v_c$ fix $I_c,Y,B$ and project $X_c$ in the matrix with rows $J$ and columns $X_c$ to obtain $\EE[L\theta_c V]=o(1)$. Averaging over $B$ and using $\EE[R_c\mid q]=0$ yields
\[
 \sum_c\omega_c\,\EE[R_c S_c]=\tau\chi\sum_{c:\omega_c>0}\theta_c\,\EE[R_c V^{(c)}]=o(\tau\chi).
\]

\para{A lower bound without expanding the fitted scores.}
Let $\bar R=\sum_j\pi_jR_j$, $\Delta_j=R_j-\bar R$ and $h'_j=h_j-\tau \Delta_j$. For small enough $\tau$ these weights are positive and $\sum_j\pi_j h'_j=\bar h$. Subtract the nonnegative divergence for the auxiliary posterior $p'_j=\pi_jh'_j/\bar h$ at the same prediction, with the same list density. Writing $\ell(z)=z\ln z$ gives
\[
 D_m(S)\ge
 \EE\sum_j\pi_j[\ell(h_j)-\ell(h'_j)]-\tau\,\EE\sum_j\pi_j \Delta_j S_j .
\]
By conditional independence and centering, the last expectation is $\sum_c\omega_c\EE[R_cS_c]$. For the entropy term integrate $\ell'(h_j-v\tau \Delta_j)=1+\tau(F_j-v\Delta_j)+O(\tau^2)$ for $0\le v\le1$. Since $\sum_j\pi_j\Delta_j=0$ and $|\Delta_j|\le C(1-\pi_j)$, the first term in the bound equals
\[
 \tau^2\EE\sum_j\pi_j\big(\Delta_j F_j-\Delta_j^2/2\big)+O(\tau^3\chi)
 =\frac{\tau^2}{2}\sum_c\omega_c A_c+O(\tau^3\chi).
\]
The identity uses $\EE[R_c F_c]=\EE R_c^2$ by orthogonality and vanishing cross-slot expectations given the query and $W$. This proves \cref{eq:weakgeneral84} for unrestricted scores.

\para{A one-distractor transition.}
Take one square type, $d=n$, uniform priors, fixed coefficients $(a,b,t)$ and $\delta\ge1/6$. Now $\chi=1-1/m$, and \cref{eq:weakgeneral84} becomes
\begin{equation}\label{eq:weak8}
 \frac{\inf_{r+s\le w}D_m(S)}{\tau^2}
 =\frac{1-1/m}{2}
 \begin{cases}
 a^2+b^2+t^2,&0\le\lambda<1,\\
 t^2,&1<\lambda<\sqrt2,\\
 0,&\lambda>\sqrt2
 \end{cases}
 +o(1).
\end{equation}
We leave the exact losses at the two boundary exponents open.

For $(a,b,t)=(3,2,1)$ the four values of $F$ are $(6,0,-2,-4)$ in the order $(++,+-,-+,--)$, while $3K+2L$ gives $(5,1,-1,-5)$. The ranking agrees on every list. At $\eps_n=0.29\tau^2$, the middle loss in \eqref{eq:weak8} divided by $\tau^2$ tends to $1/4$ at two and is at least $1/3-o(1)$ from three onwards. Taking arbitrarily small fixed exponent slack on either side of each transition gives
\begin{equation}\label{eq:weakjump8}
 w_2^*(\eps_n)=n^{1+o(1)},\qquad
 w_m^*(\eps_n)=n^{\sqrt2+o(1)}\quad(m\ge3).
\end{equation}
For any fixed $M\ge3$, fixing $\eps_n/\tau^2$ at a constant strictly between $(1-1/(M-1))/2$ and $(1-1/M)/2$ moves the first jump to $M$. This comparison holds at a common tolerance for all lengths at each $n$. Its absolute tolerance vanishes as $n$ grows.

%% file: paper/compact/finite90.tex
\section{Finite Width Bounds with Both Branches Free}\label{app:full89}
We ask when a concrete budget first fails as the list grows. Keep the square lookup law with $h=(80,21,20,19)/35$ in $++,+-,-+,--$ order. Consider a list containing one front-runner, several unlikely slots and then a second front-runner. Normalize prefixes of the fixed sequence
\[
 (1,\delta,\delta/100,\delta/100,\delta/100,\delta/100,\delta/100,1,1,\ldots),
 \qquad \delta=.001,\qquad \eps=.0001 .
\]
The first seven slots retain their relative weights when the eighth arrives. Its large prior is part of the design. The score never sees the slot number. This example concerns finite impossibility and uses a different density and tolerance from \cref{sec:learn90}.

\para{Finite claim.}
For all integers $100\le n\le1600$ the minimum in \cref{eq:class} satisfies
\[
 w_m^*(\eps)\le n+1\quad(2\le m\le7),
 \qquad 1.29n<w_m^*(\eps)\le 2+\binom n2\quad(m\ge8).
\]
These bounds hold with unrestricted logits, and also with \cref{eq:block} at $\Vlim=\log_2 n$. Thus eight is the first length to break the budget $n+1$. The estimates allow earlier changes within that budget. At every length of this sequence $(2K+L)/2$ preserves the entire Bayes order with the prior included. Within a prior level this follows by inspection. Between levels the smallest prior ratio is $100$, larger than both $80/19$ and $\exp(3)$.

\para{Restricting the list.}
For a fixed subset of slots with prior mass $p_G>0$, the contribution to \cref{eq:risk} of the within-group conditional KL is exactly $p_G$ times the risk for that sublist with renormalized prior. Indeed $\bar h$ times the posterior group probability equals $\sum_{j\in G}\pi_j h_j$ and the other items integrate out. The remaining terms of the chain rule are nonnegative.

\para{Explicit factorizations.}\label{app:fit81}

Let $R_{ij}=\alpha BY_i+\beta BX_j+\gamma X_jY_i$ for the square model. The transpose
\[
 R_{ji}=X_i(\beta B+\gamma Y_j)+\alpha BY_j
\]
uses two dual coordinates. The skew part $R_{ij}-R_{ji}$ uses one field coordinate per unordered pair $k<l$, with factors
\[
 (\ind_{\{i=k,j=l\}}-\ind_{\{i=l,j=k\}})(R_{kl}-R_{lk}).
\]
Only the second factor sees the signs. Thus the exact Bayes score up to a shift fits at $2+\binom n2$. If $\gamma=0$, put $v_k=B(\alpha Y_k-\beta X_k)$. The skew part is $v_i-v_j$, represented by $n-1$ terms $(\ind_{\{i=k\}}-\ind_{\{j=k\}})(v_k-v_n)$ for $k<n$. Hence $n+1$ suffices for the additive optimum. The script \texttt{finite81/factor.py} checks the two identities on all inputs for $2\le n\le5$.

\para{Two attainable widths.}
For $g=a^K b^L$ write $e(x)=\ln(g(x)/h(x))$. Subtract $e(x_1)$ from all logit errors on a list and apply $\ln(1+u)\le u$ to the posterior mean of the exponentials. Independence under $\OO$ gives
\[
 D_m(\ln g)\le (1-\pi_1) C_h(a,b),\qquad
 C_h(a,b)=\frac1{16}\sum_{x,y}h(y)\big(\exp(e(y)-e(x))-1-e(y)+e(x)\big).
\]
Fix $a=1.51,b=1.48$. A sum over the sixteen pairs gives $C_h<.093185$, so the risk through seven is at most $1.05\delta C_h<.00009785$. At any length use the exact score $\ln h$ for the second upper bound. Both scores have absolute value below two after centering and satisfy the block condition. The script \verb|full89/finite90.py| bounds the logarithms by the positive odd-power expansion in $y=(z-1)/(z+1)$ for each ratio $z\ge1$, using 28 terms and the geometric tail, with reciprocal reduction for $z<1$.

\para{The two branches together after the crossing.}
We first use two slots with equal priors. Write $\ln h$ up to a constant as $\alpha K+\beta L+\tau H$, with $\alpha,\tau>.32$. Fix $X$ and the item address $j$. For the item vector $Z=(BY/\alpha,Y/\tau)$ define the two subspaces of $\mathbb R^{2n}$
\[
 U_j=\operatorname{span}\{\E_{Y,B}[Zg_a(j,Y,B)]:a\le r\},\qquad
 V_X=\operatorname{span}\{\E_{Y,B}[Z\psi_b(X,Y,B)]:b\le s\}.
\]
Put $Q_{Xj}$ equal to the orthogonal projection off their sum, $v_i=(e_i,X_j e_i)$ and $D=Z^\top Q_{Xj}v_I$. Then $\E[D S\mid I,X,J]=0$ and $D$ is centered given the query. Since $\E_{Y,B}[Z\ln h]=v_I$ and $\E_{Y,B}[ZZ^\top]\preceq .32^{-2}\mathrm{Id}$,
\[
 N=\EE[D\ln h]=\EE\|Q_{XJ}v_I\|^2,\qquad
 \EE D^2\le N/.32^2,\qquad |D|\le(1+\sqrt n)/.32 .
\]
For the pointwise bound use $2Q_{Xj}-\mathrm{Id}$ as a reflection and $|Z^\top v_i|\le 2/.32$.

For $z=\pm1$ let $T_z$ project onto $\{(u,zu):u\in\mathbb R^n\}$. Then $T_++T_-=\mathrm{Id}$ and $\sum_i v_iv_i^\top=2T_{X_j}$. Let $P_U,P_V$ be the projections onto $U_j,V_X$. With $P=\mathrm{Id}-Q_{Xj}$,
\[
 \operatorname{tr}(Q_{Xj}T_{X_j})=n-\rank P+\operatorname{tr}(P T_{-X_j})
 \ge n-\dim U_j-\dim V_X+\tfrac12\operatorname{tr}((P_U+P_V)T_{-X_j}).
\]
This argument permits arbitrary intersections and cancellation. Weight each $(X,j)$ by $a_{Xj}=\min(n_+,n_-)/n_{X_j}$, where $n_z$ counts the entries of $X$ of sign $z$. These weights are at most one. For fixed $X$ the two signs have equal total weight over $j$, and for fixed $j$ the weight is unchanged by negating $X$. Hence in the weighted average each trace term for $P_U$ or $P_V$ gives half its corresponding weighted dimension. Also $\EE a_{XJ}=1-\EE|\sum_j X_j|/n\ge1-1/\sqrt n$. Since each original trace is nonnegative, for any $w$ we obtain
\[
 N\ge 2(1-1/\sqrt n)(1-3w/(4n))_+ .
\]

Use $t=.172/(1+\sqrt n)$ and $h'_k=h_k-t(D_k-\bar D)$ for the two slots, with $\bar D=(D_1+D_2)/2$. These masses are positive and have the same sum. Write $\Delta_k=D_k-\bar D$. For each list, nonnegativity of KL from the normalized $h'$ to $Q(S)$ gives
\[
 \bar h\,\KLd p{Q(S)}
 \ge \frac12\sum_{k=1}^2 \big[h_k\ln h_k-h'_k\ln h'_k-t\Delta_k S_k\big].
\]
The last term has mean zero, by orthogonality within a slot and conditional centering across slots. For $z\le1$, $(1-z)\ln(1-z)+z\le z^2$ by $\ln(1-z)\le-z$. Apply this with $z=t\Delta_k/h_k$. Since $\sum_k\Delta_k=0$, $\EE[\Delta_k\ln h_k]=N/2$ and $\EE\Delta_k^2=\EE D^2/2$, we obtain
\[
 D_2(S)\ge\frac{t}{2}\left(1-\frac{t}{.32^2(19/35)}\right)N .
\]
Here $D_2$ uses equal priors. No bound on the fitted logits or their moments is used.

\para{How much competition suffices?}
Let $p_{\max}=\max_j\pi_j$ and $a(\pi)=\min(1,2(1-p_{\max}))$. For any fixed score, risk is concave in the prior (\cref{app:round84}) and invariant under permuting the slots in this single-type model. If $p_{\max}\le1/2$, the prior is a mixture of uniform pairs. Indeed, the vertices of the simplex cut out by $\pi_j\le1/2$ are exactly these pairs, since two entries strictly between zero and the cap can be perturbed in opposite directions. If $p_{\max}>1/2$, mix the point mass at the largest slot with uniform pairs containing it, giving pair $(\arg\max_i\pi_i,j)$ weight $2\pi_j$ for each other $j$. Thus $D_m(S)\ge a(\pi)D^{\rm unif}_2(S)$. In particular
\[
 D_m(S)\ge a(\pi)\,t
 \left(1-\frac{t}{.32^2(19/35)}\right)(1-1/\sqrt n)(1-3w/(4n))_+ .
\]
The sequence above has $a(\pi)=1$ from eight onward. 

\para{Numerical margins.}
For the stated sequence from eight onward, set $a(\pi)=1$ and denote the coefficient of the positive part by $c(n)$. For $100\le n\le b_0$, lower bound $1-1/\sqrt n$ by $.9$ and evaluate the quadratic in $t$ at $n=b_0$. This is valid because $t\le .172/11<.32^2(19/35)/2$. The resulting lower bound on $\frac43(1-\eps/c(n))$ exceeds $1.295$ at $b_0=1600$. At $b_0=65536$ the same ratio exceeds $1.109$, hence $w_m^*>1.10n$ throughout $100\le n\le65536$ for $m\ge8$. For individual sizes the script rounds $\sqrt n$ outward to a grid of mesh $10^{-8}$, using the lower $t$ in the first factor and the upper $t$ in the second. The integer bounds follow by excluding widths with strictly larger loss than $\eps$.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & 100&200&400&800&1600\\
\midrule
Attainable through seven &101&201&401&801&1601\\
Necessary from eight &133&264&526&1046&2077\\
Minimum increase guaranteed &32&63&125&245&476\\
\bottomrule
\end{tabular}
\end{center}

The projection inequality becomes vacuous at $4n/3$. It alone cannot separate powers. For the same prior sequence we can identify both asymptotic powers under \cref{eq:block}. Indeed, the null loss is the expected Jensen gap for $u\ln u$. Its second derivative is at least $1/\max h$ across the density range. Hence for $2\le m\le7$,
\[
 D_m(0)\ge(1-\|\pi\|_2^2)\frac{\Var_0(h)}{2\max h}
 \ge\frac{\delta\,(2702/4900)}{(1+\delta)^2(80/35)}>.00024,
\]
since $\pi_{\max}=1/(1+\delta)$ at two and splitting mass among the smaller slots decreases $\|\pi\|_2^2$. More explicitly, with extra unnormalized mass $a\le.05\delta$, $\|\pi\|_2^2\le(1+(\delta+a)^2)/(1+\delta+a)^2$, decreasing in $a$ in this range. The additive upper bound holds throughout. From eight onward $D_m(S)\ge D_2^{\rm unif}(S)$, whose additive minimum exceeds $.0194$ by \cref{app:cells8}. Thus \cref{thm:fixed8} gives exponents $1$ and $\sqrt2$ on the two sides.

\para{Why the uniform eight-slot example can still fit.}
Keep the original uniform priors, $(80,21,20,19)$, $\eps=.0327$ and $n=100$. There is an eight-slot fit in $n+1$ coordinates. Write $S_0=\alpha K+\beta L$ with
\[
 (\exp\alpha,\exp\beta)=(1.58834404219275,1.55988562422971).
\]
Enumerating the four-cell counts at eight slots gives $D_8(S_0)<.032979496$ and $g=\left.\partial_z D_8(S_0+zH)\right|_{z=0}<-.20394$.

Write $x,y$ for the means of the signs in $X,Y$ and put $d=.2$, $\lambda=.01$. Define
\[
 W=X_J y+x(Y_I-Y_J)/2,\qquad S=S_0+dW+\lambda\alpha B X_IY_J .
\]
For the dual coordinate use $f=1+\lambda X_I$, $g_D=(\beta B+dy)/\lambda+\alpha BY_J$. Subtract $(\beta B+dy)/\lambda$ with one field coordinate. Add the potential difference $v_I-v_J$ with $n-1$ more as in \cref{app:fit81}, using
\[
 v_i=\alpha BY_i-\beta BX_i-dX_i y+dxY_i/2 .
\]
Expansion gives $S$. Since $\alpha<.47$, $\beta<.45$, and $|W|\le2$, we have $|S|^2<2$, satisfying \cref{eq:block} with $\Vlim=\log_2 n$ and no exceptions.

For fixed addresses, sign independence gives
\[
 \EE[W^2\mid I,J]=\EE[WH\mid I,J]=1/n+\ind_{\{I\ne J\}}/(2n)\le q=3/(2n).
\]
Averaging either expression over addresses gives $p=(3n-1)/(2n^2)$. Since $W$ is bilinear in two independent sign vectors, its fourth moment is at most $9q^2$ by applying the linear fourth-moment bound twice with Cauchy--Schwarz. Thus $\EE|W|^3\le3q^{3/2}$. Flipping all signs of $X$ or all signs of $Y$ negates both $W,H$ and permutes the cells transitively. Hence conditional on a slot's cell its mean is $pH$, its second moment is $p$, and the same third absolute moment bound holds. This remains true given all cells since other slots have uniform independent cells given the query and that slot.

With $Q_0$ the prediction at $S_0$, use $\ln\sum_j Q_{0j}\exp(dW_j)\le\sum_j Q_{0j}(\exp(dW_j)-1)$ in the loss increment. The linear term averages to $dpg$ and $\EE\bar h=1$. For the last perturbation, negating $X$ and all slots' $Y,B$ together leaves every cell and $W$ unchanged and negates $BX_IY_J$. Its first-order term vanishes, and Hoeffding's lemma bounds the remainder. Thus
\[
 D_8(S)\le D_8(S_0)+dpg+d^2p/2+d^3\exp(2d)3q^{3/2}/6+(\lambda\alpha)^2/2<.032692 .
\]
More generally, for $n\ge100$ take $\lambda=.1/\sqrt n$. For this extension, the terms of the exponential tail starting at degree three have successive absolute ratios at most $2d/4=.1$. Thus $10/9$ can replace $\exp(2d)$ in the cubic remainder. Using $p\ge1.495/n$ and $\sqrt q<.123$ gives $D_8(S)\le D_8(S_0)-.029/n$. The script {\ttfamily uniform89.py} verifies the arithmetic. The additive threshold therefore need not be the first finite failure of even the $n+1$ budget.

The same construction works at seven by deletion. At the tighter tolerance $.0001$ the uniform law fails at both lengths with width 101, by the preceding lower bound with $a(\pi)=1$. For the unequal law the score $K\ln(1.51)+L\ln(1.48)$ passes both lengths at $.0327$. The script \verb|full89/finite90.py| enumerates the eight-slot loss by grouping the five identical weights. The strict finite separation at width 101 here uses both the prior and the tolerance.

\subsection{A Control Using TREC-COVID Relevance Judgments}\label{app:judgments90}
In this control the candidate features are ranks on fixed tables. For each of 50 TREC-COVID topics \citep{treccovid,beir}, sample without replacement 100 positive-grade and 100 zero-grade documents. Form sign tables $A,C$ by sorting the same pool by frozen MiniLM and BGE scores, breaking ties by document ID \citep{miniembed,bge}. Entry $+1$ denotes a positive grade. We use draws 0 through 19 on the same 66,334 judgments. The position scores and labels are observed. The following choice law is constructed after inspecting the data.

Draw query indices $I,X$ independently and uniformly in $[50]$, and background positions $U,J$ independently and uniformly in $[200]$ per slot. With uniform priors use $K=A_{IU}$, $L=C_{XJ}$ and $h=1+pK+qL+tKL$, where $(p,q,t)=(31,30,29)/70$. Row balance makes the two tests independent fair signs conditional on the query. The density levels are again $(80,21,20,19)/35$, so the additive loss still crosses $.0327$ at eight. The underlying fields no longer follow the independent sign-vector model of \cref{thm:fixed8}.

\para{A score that works at every length on one copy.}
Let $z_j$ be the column mean of $C$ and $r_j=(p+t z_j)/(1+q z_j)$. Use density
\[
   \widehat h=(1+qL)(1+r_J K).
\]
Its conditional mean is one by first averaging over $U$ and then $J$. Here $|r_j|\le .6$, so $1/5<\widehat h<3$ and the centered log score has norm less than two. Write
\[
 \ln\widehat h=K\operatorname{arctanh}r_J+
     \ln(1+q C_{XJ})+\tfrac12\ln(1-r_J^2).
\]
The first term uses 50 dual coordinates indexed by $I$ and the remaining terms use 50 indexed by $X$. For these upper bounds we use all the table entries, without a train/test split. This score can depend on rank even within a sign cell. The joint KL for the slot and list equals the single-positive KL because the remaining draws coincide. Dropping the marginal list KL gives
\[
 D_m(\ln\widehat h)\le \EE h\ln(h/\widehat h)
 =\frac1{200}\sum_{j=1}^{200}\sum_{a,b=\pm1}
 \frac{1+b z_j}{4}\,h(a,b)\ln\frac{h(a,b)}{(1+qb)(1+r_j a)} .
\]
The right side lies in $(.02711,.02799)$ over the 20 draws. Sorting $C$ by document ID gives $(.03575,.03598)$, an inconclusive upper bound at $.0327$. The script \texttt{onecopy85/check.py} uses the rational log enclosures of \cref{app:cells8}. In particular, failure of the additive score at eight does not exclude width 100.

%% file: paper/compact/protocol90.tex
\section{Changing the Prior Weight of One Candidate}\label{app:protocol90}
Sections~\ref{sec:learn90} and~\ref{sec:width94} use one pair of prior sequences for all three panels of \cref{fig:width90}. Here we give the population calculation, describe what each fitted model sees, and report sensitivity to task size. The computations for the theoretical width bounds use no learned coefficients.

\subsection{Population Thresholds for the Two Prior Sequences}
Let $z=.05(3K+2L+H)$, $h=\exp(z)/\EE\exp(z)$ and $F=800D_m$, with target $.51$. Write $w_j'$ for the unnormalized prior weight of slot $j$. The first weight is 20, the eighth is either 1 or 7, and all others are 1. In each prefix normalize by the sum of the weights that are present. Under $\OO$ the candidate fields are random and independent of these weights. The first item always has the highest posterior probability. Within a weight level, the ordered values of $z$ are $.30,0,-.10,-.20$, compared with $.25,.05,-.05,-.25$ for $u=.15K+.10L$. Thus $u$ preserves all within-level comparisons, and the prior ratios preserve all between-level comparisons for both scores.

\para{Adding one ordinary item.}
The best additive loss and the null loss are symmetric and concave in the slot prior by \cref{app:priors8}. If the current $m$ weights have sum $W_0$, append a zero to the normalized prior to get $p$. Let $P_j$ exchange positions $j$ and $m+1$. Appending a slot of weight one instead gives
\[
 \left(1-\frac{m}{W_0+1}\right)p+\frac{1}{W_0+1}\sum_{j=1}^m P_j p .
\]
The mixture coefficients are nonnegative since $W_0\ge m$. A zero slot has no effect, so neither loss can decrease. We treat the addition of weight seven separately.

\para{Locating the crossings.}
The two-slot null loss exceeds $1.3407$ in normalized units. With ordinary additions, $F(u)<.397107$ at seven and $F(u)<.439117$ at eight. At ten, $F(u)>.51062$, yet $F(.1534K+.1051L)<.50285$. At eleven every additive fit costs more than $.532$. With a strong eighth, every additive fit already costs more than $.55742$ at eight. The exact logit costs zero. Consequently, under \cref{eq:block}, \cref{thm:fixed8} gives exponent one up to and including ten or seven, respectively, and $\sqrt2$ thereafter. This concerns the optimum over all features. A frozen score and a numerical width search can have different first failures.

\para{Numerical cross-check.}
For comparison, \verb|check94.py| groups only the weight-one slots by counts and enumerates the other cells. Newton iteration on the exact finite sum evaluated in double precision gives $.502843$, $.532579$ and $.568408$ at ordinary ten, ordinary eleven and strong eight. With uniform priors and the different density of \cref{cor:threshold}, the same code gives $.032423649$ and $.032979496$ nats at seven and eight for the example following the corollary. We use separate inequalities for certification.

\para{Checking the margins.}
Write $f(a,b)=F(aK+bL)$. For eleven ordinary slots take the four corners $v$ of $[.153,.154]\times[.105,.106]$. For a strong eighth take $[.15,.16]\times[.10,.11]$. In each rectangle with center $c$, the signs of the two components of $\nabla f(v)$ match those of $v-c$. For a point $x$, choose the corner in its quadrant relative to $c$. Convexity gives
\[
 f(x)\ge f(v)+\nabla f(v)^\top(c-v)
\]
because $\nabla f(v)^\top(x-c)\ge0$. The four right sides exceed the respective lower bounds above. Scripts \verb|new90/theory_check.py| and \verb|new90/population91.py| verify the signs and margins.

For reproducibility set $U=\sum_j w_j'e^{z_j}$, $V=\sum_j w_j'e^{S_j}$. Average the following quantities under the independent uniform signs, multiplying both by $800/(\EE[e^z]\sum_j w_j')$:
\[
 \sum_j w_j'e^{z_j}(z_j-S_j)+U\ln(V/U),
 \qquad \sum_j w_j'\left(Ue^{S_j}/V-e^{z_j}\right)(K_j,L_j).
\]
These are the loss and gradient before normalization. Group equal weights by four-cell counts with multinomial multiplicities. The script \verb|new90/theory_check.py| uses outward rounding on a $10^{-30}$ grid. For the exponential the error after degree 28 is at most twice the first omitted absolute term. For the logarithm it bounds the geometric tail after 36 odd terms in $(V-U)/(V+U)$.

\subsection{Training Inputs and Evaluation Protocols}
\para{Refitting two coefficients (Figure~\ref{fig:width90}A).}
At each length and prior, generate $2^{20}$ independent labeled lists per run. Draw the positive position from $\pi$ and its sign pair from $h/4$. Draw every other pair uniformly. These are the exact induced features $(K,L)$ from \cref{eq:fields}, whose joint law given the positive position is independent of $n$. The learner sees the sign pairs and the sampled positive position. Fit $aK+bL$ by minimizing the negative log probability of the labeled slot with the known prior. Starting from zero, take full Newton steps until the maximum absolute gradient component is below $10^{-10}$ (at most 20 steps). Grouping identical sufficient statistics only accelerates the sum.

For each of three runs, test on $2^{18}$ fresh background lists, weighting posterior KL by $\bar h$ as in \cref{eq:risk}. The two priors share the test fields at each length. This follow-up was designed after seeing the frozen scores and population margins. No population optimizer or width formula enters the fit. The test uses a separate sample from every other study. Every run crosses at eleven in the ordinary sequence and eight in the other. By \cref{app:fit81} all of these additive scores have a realization in $n+1$ coordinates.

\para{Learning two inner products (Figure~\ref{fig:width90}B,C).}
Each training run samples $2^{24}$ positive cell categories in one multinomial call, retaining only their four counts. The learner knows the sign lookup functions and background law. It estimates the log density by the log empirical frequencies up to an additive constant. Let $T$ be its coefficient table divided by $.05$, centered by removing the common constant. Within each address pair use the product of the bases
\[
 (1,X_1,\ldots,X_n),\qquad
 (B,Y_1,\ldots,Y_n,BY_1,\ldots,BY_n).
\]
These functions are orthonormal under the background law. With indices $(i,x,j,y)$ for the two addresses and basis indices, fit a sum $Z$ of two matrices of ranks at most $r,s$ reshaped from $ix\mid jy$ and $ij\mid xy$. The squared error $\fn{T-Z}^2/n^2$ equals the population distillation error in these units. Contracting the learned factors against the bases and multiplying by $.05$ yields \cref{eq:class}. The training objective uses no threshold or exponent. The basis keeps the target exactly but we make no equivalence claim for arbitrary KL minimizers.

At each width $w$ we try $r$ nearest to $w/4$ or $w/2$ (ties to even), clipped to $[1,w-1]$, and $s=w-r$. Start the left factors from independent Gaussian matrices. For each branch, unfold the target minus the other branch as $R$ and update its left factor $L$ to an orthonormal basis from a QR factorization of $R(R^\top L)$. The right factor becomes $L^\top R$. Use 60 sweeps, starting with the dual branch in the first split and the field branch in the second. Retain the lower training error. Across both branches and 57 runs, the maximum branch root mean square is $.31865$ for the wider strong-eighth fits and $.40227$ for the ordinary-eighth fits.

\para{Selection and testing.}
For each of three independent runs per size, sample 8,192 background validation lists for the earlier scan with weights $4,1,3$ at slots $1,2,8$ and 16,384 for each design with first weight 20. Reuse the same underlying lists across widths and prefixes. Evaluate $\bar h$ times posterior KL, as in \cref{eq:risk}, and multiply by 800. Double widths from two up to $n(n+1)$ or until all conditions pass. Bisect around the smallest observed pass at seven and eight, then at two and sixteen for the earlier scan or at ordinary eight for the matched priors. Stop at a gap of $\max(1,\lfloor.06w\rfloor)$ or less at the passing endpoint $w$. A pass requires a validation median at most $.99\cdot.51$. Retain the smallest passing width visited for each length, including lengths without their own bisection. A failure at a smaller width cannot rule out other fits.

Lock all choices for a size before generating its test lists. Draw 32,768 fresh background lists per run. At least two test means out of three must meet $.51$ for a size to pass. For the two eight-slot tests of a frozen seven-slot predictor, hold the fitted factors, query, addresses and sign fields fixed. Recompute the prior, posterior and importance weight $\bar h$ for the new list law. The same background draws give paired measurements of different population risks.

\para{Checking total scores in the selected fits.}
The orthonormal basis gives the background second moment of the score as $.05^2\fn Z^2/n^2$ in the normalization above. Over 57 selected runs per condition on the paired grid, the largest values are below $.03243$ for seven and ordinary eight and $.03326$ for strong eight (\verb|check94.py|). Thus these finite fits pass the simple second moment test with $g=0$ and no exceptional pairs for $\Vlim=\ln(2+n)$. The calculation checks the sum including cancellation. It makes no inference about scores outside this search or at untested sizes.

\para{Following the frozen model beyond eight.}
We also reconstruct the seven-slot factors at each of the original 15 sizes, checking their training counts, ranks and objectives against the locked records. For each run draw 32,768 new background lists of length 16. Score all prefixes from two through sixteen with those same factors. The table compares the median across sizes of the three-run median with the independent additive refit. All scores are normalized losses. No further width is selected in this test.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Length & 2 & 7 & 8 & 9 & 10 & 11 & 16\\
\midrule
Frozen, ordinary & .094 & .413 & .457 & .497 & .533 & .565 & .688\\
Frozen, strong eighth & .094 & .413 & .602 & .627 & .649 & .670 & .753\\
Refit, ordinary & .090 & .395 & .434 & .472 & .504 & .533 & .645\\
Refit, strong eighth & .090 & .395 & .570 & .594 & .612 & .632 & .706\\
\bottomrule
\end{tabular}
\end{center}
At $n=6$, the ordinary nine-slot median is $.51031$, exceeding the threshold by less than the Monte Carlo standard error of the run yielding that median ($.00190$). We retain this borderline miss. At ten, fourteen of the fifteen frozen models fail by the median rule under ordinary additions. All fifteen fail at eleven. Thus testing one fit would locate the need for more expressive features too early. Scripts \verb|continuation/continue91.py| and \verb|refit/learn91.py| use independent evaluation streams.

\para{Widths before and after the extension.}
The first fifteen sizes of the paired comparison reuse training counts and initializations from the earlier length scan described below. The paired validation and test streams are new. We then fixed four larger sizes, fresh streams, the original search budget and the size-cutoff analyses before fitting those sizes. For the main comparison the table gives the smallest visited validation passes.
\begin{center}
\small
\begin{tabular}{@{}l*{15}{r}@{}}
\toprule
$n$&6&7&9&10&12&13&15&16&18&19&21&22&24&25&27\\
\midrule
Seven or ordinary eight &7&8&10&11&13&14&16&17&19&20&22&23&25&26&28\\
Strong eight &8&9&13&14&17&20&25&28&34&40&44&48&54&58&68\\
\bottomrule
\end{tabular}
\end{center}
At each new size we trained fresh models, locked our choices and evaluated them on new test sets. The table gives the widths and predictions of two fits to the original fifteen strong-eighth widths. The power fit minimizes squared log errors. The two-term fit minimizes squared width errors over $a n+b n^2$. Neither forecast enters the width search.
\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$n$ & Seven or ordinary eight & Strong eight & Power forecast & Two-term forecast & Strong passes\\
\midrule
30 & 31 & 80 & 73.42 & 80.22 & 3/3\\
33 & 34 & 92 & 84.37 & 94.54 & 3/3\\
36 & 38 & 104 & 95.79 & 110.01 & 3/3\\
40 & 42 & 124 & 111.70 & 132.42 & 3/3\\
\bottomrule
\end{tabular}
\end{center}
Across the new sizes, mean absolute errors are $8.68$ and $4.30$ coordinates, respectively. Changing the fitting criterion reverses the comparison. As a post hoc check we also minimize squared errors in raw width for a power $c n^b$, using the same 15 points. We solve for $c$ at each $b$ and refine the best grid point on $[0,3]$ (mesh $.001$) by ternary search. This yields $b\simeq1.594$ and mean absolute error $.82$ on the same four sizes. The data show a steeper width curve but do not distinguish a limiting power.

\para{Dependence on task size.}
Fit an intercept and a slope by ordinary least squares to log width versus log size, with one point per size. We retain validation choices even after a test miss. The four new sizes span only a factor $4/3$ in $n$, so the slope over those sizes alone is sensitive to rounding and the search grid.
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Sizes & Seven or ordinary eight & Strong eight\\
\midrule
Original 15 & .925 & 1.459\\
Extension alone & 1.074 & 1.515\\
Full comparison & .943 & 1.504\\
Omit only $n=6$ & .950 & 1.548\\
Keep $n\ge12$ & .969 & 1.640\\
Omit any one size & $[.937,.950]$ & $[1.494,1.548]$\\
\bottomrule
\end{tabular}
\end{center}
The last row reports extrema across the 19 leave-one-out fits. We report the full comparison irrespective of its proximity to the predicted exponents. With the ordinary eighth the same width was selected as at seven at every size. Combining all 27 distinct sizes under these same priors, including the eight fresh sizes below, gives $.935,1.431$ retrospectively. This sensitivity check was specified after inspecting the results at 30 and 33.

\para{Other designs and failures.}
An initial uniform-prior exploration at a different signal and tolerance gave slopes $.874,.923$. The first weighted scan used weights $4,1,3$ at slots $1,2,8$ and $.01$ elsewhere through slot sixteen. The table gives selected widths from this earlier scan, including the failed case. At $n=16$ the selected width 30 missed at lengths eight and nine (test medians $.5105,.5114$). No width was reselected after a miss.
\begin{center}
\small
\begin{tabular}{@{}l*{7}{r}@{}}
\toprule
Length & 2 & 5 & 7 & 8 & 9 & 10 & 16\\
\midrule
$n=12$ &13&13&13&20&20&20&20\\
$n=16$ &17&17&17&30&30&32&32\\
$n=18$ &19&19&19&40&40&40&40\\
$n=27$ &27&28&28&72&72&72&72\\
$n=30$ &30&30&30&88&88&88&92\\
\bottomrule
\end{tabular}
\end{center}
 With these weights, restricting to slots one and two gives $F(0)>(5/5.05)4.7142>4.66$ through seven. Along the interpolation from $z$ to $u$, each probability is bounded by $e^{.1}p_j$. In \cref{eq:curvature} bound the variance by the second moment about the first slot's error. For $j>1$, $\EE[h_j(H_j-H_1)^2]=2$ by conditional independence and centering of $H_1$. Hence $F(u)\le2e^{.1}(1-\pi_1)<.459577$. From eight through sixteen the conditional loss on slots $1,2,8$ has weight at least $8/8.13$. Applying the strong-eighth rectangle above to the three slots gives a normalized additive minimum above $.56769$, hence $F>.5586$ on the full list.

After this scan we used the new prior sequence with first weight 20 at $n=5,8,11,14,17,20,23,26$. Fresh training selected $6,9,12,15,18,21,24,27$ at seven and ordinary eight, and $8,12,16,24,34,42,52,62$ with the strong eighth. We chose to match the first scan's sizes and starts after examining part of this study. The table records all original comparisons. The final column counts sizes passing with the stronger eighth.
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Study & Seven & Strong eight & Strong eight without smallest size & Passes\\
\midrule
First scan & .925 & 1.505 & 1.548 & 14/15\\
Fresh training & .915 & 1.289 & 1.450 & 8/8\\
Original paired & .925 & 1.459 & 1.516 & 15/15\\
\bottomrule
\end{tabular}
\end{center}
The original descriptive criterion required slopes within $.10$ of $1$ and $\sqrt2$ and a gap of at least $.25$. Fresh training missed the second target. Dropping its smallest point would change that verdict. Pooling its eight sizes with the fifteen original paired sizes gives $.921,1.382$ retrospectively. At additional sizes $30,32$ the first scan selected $30,32$ at seven and $88,96$ at eight. Its original log--log fit predicts $81.61,89.94$ at eight. Regressing width divided by $n$ on $n$ predicts $85.94,95.91$. The extension above instead preselected least squares in raw width for the two-term comparison.

On the original 45 paired strong-eighth tests, removing either summand from the trained wider fit gives zero passes. This is an ablation without refitting. Median paired improvement after widening was $.1013$. One run had a small increase ($.00015$ at $n=6$, paired Monte Carlo standard error $.00271$). The other studies and this follow-up were chosen after exploration. Test losses never change their own width selection.

\para{Can training find it?}
We trained the first correction on fresh labeled lists. At $n=13$ all three fits missed despite a certified feasible score. For the revised features we compared least squares on empirical log density with list cross-entropy across 40 sizes through 4096. At width $n+1$, 62 versus 73 of 200 runs passed all three tests. At 19 the count rose from zero to three of five. The run giving the median $.50996$ had Monte Carlo standard error $.00164$. Extra random starts and up to 120 sweeps of alternating least squares failed at 19 (\cref{app:budget91,app:study92,app:dense92}).

\para{If the entrant arrives at random.}
Let one weight-seven item arrive uniformly in slots six through twelve. At $n=40$ a frozen width-41 predictor at eight has median loss $.4115$ before arrival and $.5408$ after it. The unconditional $.4670$ conceals a failure in the latter group (\cref{app:arrival92}).

\input{compact/pairs92}
\input{compact/budget91}
\input{compact/study92}

\input{compact/dense92}
\input{compact/arrival92}
\input{compact/slopes93}

\subsection{An Explicit Width Comparison Under the Experimental Distribution}\label{app:scale90}
Here we evaluate \cref{eq:finitegeneral} for the paired priors at a purely symbolic size. Put $b=100000$, $n=d=2^b$ and $\Vlim=\ln(2+n)$. Write $w_{\rm reg}^*$ and $w_{\rm str}^*$ for the two eight-slot minima at the same tolerance $.51/800$. We obtain
\[
 n^{.999}\le w_7^*,w_{\rm reg}^*\le n+1,\qquad
 n^{1.36}\le w_{\rm str}^*\le n^{1.42344}.
\]
These intervals illustrate the scale of the finite proof. No fitted slope or observed width enters them.

\para{Lower endpoints.}
Take $R=n^3$ in \cref{app:general85}. Then $E(8)<2^{-100}$ and $F_c<6.61\cdot10^9$ by $h_+<2$, $L_0<1$ and $\sqrt{\Vlim}<317$. For integer $w<n^{1.36}$ take $a=2^{100}$, $K_0=n^{.67}$ and $t=10b$. Then $\eta<2^{-16}$ and $nK_0(2\e/t)^t<1$. Choose unit vectors with $\|U-V\|^2=1.91$, set $z=.005(4U+3V)$ and take $z_\pm=.02(U\pm V)/\|U\pm V\|$. The sites lie in the hull. In units of $\ln n$, the two branch prices and correction price are bounded above by
\[
 4\sqrt{1-.02\sqrt{1.91}+.02^2}+.04(1.361),\qquad
 2+\Delta_V(z)+.67\Delta_U(z)+.33\|U-z\|+20\|z\|/b .
\]
Both are below $4-9/b$ by outward square-root rounding (\verb|finite81/lower.py|). Thus $q\le 2^{-8}+\sqrt{3/8}<2/3$, giving $\rho_c<2^{-50}$. For $w<n^{.999}$ the two main-effect factors are also at most $2^{-50}$. Even discarding all three effects, the total loss error is below $.000036$. This is smaller than the strong additive gap $(.55742-.51)/800$ and the null gap at seven and with an ordinary eighth. The lower endpoints follow (\verb|new90/scale90.py|). Without sharing both labels the single-label comparison in \cref{tab:repair} only reaches $4/3<1.36$.

\para{Upper endpoints.}
For seven slots and ordinary eight use $u=.15K+.10L$ and the $n+1$ construction in \cref{app:fit81}. For the strong list use the exact logit $.05(3K+2L+H)$. By \citet[Theorem 1]{pokutta81}, if at least $n$ subsets of the nonnegative integers have the same positive integer energy $H=\sum_{i\in A}(i+1/2)$, each crossing rank is at most $Q(2H)$, where $Q(T)$ counts all subsets of energy at most $T$, including half-integer levels. Set $L=b/8$. In each block $[jL,(j+1)L)$, $0\le j<48$, choose $c_j$ indices as in \verb|finite81/levels.json|. The total cardinality is positive and even. Reflecting each block pairs energies around $H_0=L\sum_j(2j+1)c_j/2=1479425000$. At least half the choices have integer energy at most $H_0$. The product $\prod_j\binom{L}{c_j}$ is at least $2^{b+1}(H_0+1)$, giving the required level by pigeonholing. For $v>0$, convex midpoint integration gives
\[
 \ln Q(2H_0)\le 2vH_0+\sum_{j\ge0}\ln(1+\e^{-v(j+1/2)})
 \le 2vH_0+\pi^2/(12v).
\]
The integral follows by expanding the logarithm and summing the alternating inverse squares. Minimizing gives $\pi\sqrt{2H_0/3}$. With $\pi<3.1416$ and $\ln2>.69314$, \verb|finite81/upper.py| checks $2n+2Q(2H_0)\le 2^{142344}$, including the two main effects. Both constructed scores meet the total score condition.

%% file: paper/compact/pairs92.tex
\subsection{A Common Narrow Score for Both Eighth-Position Priors}\label{app:same92}
In the paired experiment let $F=800D_m$, $S_0=\alpha K+\beta L$, $\alpha=.153$, $\beta=.105$. We give one score at each size that satisfies $F<.51$ simultaneously at seven slots, ordinary eight and strong eight, for $2\le n\le19$. All coefficients are chosen using the population law. This provides a feasible width independently of optimization.

\para{Construction.}
Write $x,y$ for the means of $X,Y$, $a_i=X_i-x$, $b_i=Y_i-y$. A first correction uses
\[
 W_0=X_Jy+x(Y_I-Y_J)/2,\qquad
 v_i^0=\alpha BY_i-\beta BX_i-u X_i y+u xY_i/2 .
\]
Indeed $S_0+uW_0=\alpha BY_J+X_I(\beta B+uy)+v_I^0-v_J^0$. We improve the correction by rescaling the potential difference and recovering part of the remaining centered interaction. Take
\[
 \lambda=1/16,\quad c=1/(n-1),\quad d=\lambda(1-c),\qquad
 W=X_Jy+x b_I+c a_I b_J-d x b_J .
\]
With $v_i=\alpha B b_i-(\beta B+uy)a_i/\lambda+u x b_i$, expansion gives
\[
 S_0+uW=\alpha B(y+\lambda b_J)
 +(x+a_I/\lambda)(\beta B+uy+\lambda c u b_J)+v_I-\lambda v_J .
\]
The first two terms use two dual coordinates. Since $\sum_i v_i=0$, the last difference uses $n-1$ field coordinates, pairing $e_I-\lambda e_J$ with $v$ in a basis orthogonal to the all-ones vector. For $v^0$ first subtract its mean. With $u=.049$ the revised score has absolute value below $.608$ because $|W|\le R=3+4c+2\lambda$. Intermediate terms can be much larger.

\para{Moments.}
For either correction $T$ write $P=\EE[HT]$, $M=\EE T^2$. For $W_0$, both are $(3n-1)/(2n^2)$ by independence of the signs and $\Pr_0(I=J)=1/n$. For $W$,
\[
 P=2/n,\qquad M=P+d^2(n-1)/n^2,\qquad
 \EE W^4\le L_4=9M(M+2d/n^2) .
\]
Indeed, for fixed $I,J$ write $e=\ind_{\{I=J\}}-1/n$. Centered coordinates have covariance $e$, and are orthogonal to their mean. Pairing $W$ with $H=X_JY_I$ gives $1/n+(n-1)/n^2+c e^2-d e/n$. At those addresses $W$ has squared norm $M-2d e/n$. Average using $\EE e=0$ and $\EE e^2=(n-1)/n^2$. For the fourth moment, condition on $X$ and use the fourth moment bound of three times the squared variance for a linear sign sum (by expansion). Cauchy--Schwarz on pairs of squared coefficients and the same linear bound for $X$ give the factor nine for the square of the conditional second moment. The second moment conditional on the two addresses has mean $M$ and maximum at most $M+2d/n^2$.

\para{Risk expansion.}
Use $q_j=Q_j(S_0)$, $h_*=\sum_j q_j H_j$ and
\[
 G=\left.\partial_t F(S_0+tH)\right|_{t=0},\qquad
 A=\EE[\bar h\sum_j q_j^2],\qquad B_*=\EE[\bar h h_*^2].
\]
Under $\OO$, condition on the query and all sign pairs $(K_j,L_j)$. Then $T_j=H_j V_j$ with the $V_j$ conditionally iid and their law depending only on the query. Indeed $J_j$ stays uniform, $B_j=L_jX_{J_j}$, $Y_{j,I}=H_jX_{J_j}$, and the remaining entries of $H_j Y_j$ are independent fair signs. Both corrections are linear in $Y$. Since the query is independent of the sign pairs, the linear term in $F$ is $uPG$. Put $U_j=T_j-\sum_i q_iT_i$. With $\mu=\E[V_1\mid I,X]$,
\[
 \EE[\bar h\sum_j q_j U_j^2]=(1-A)M+(A-B_*)\EE\mu^2\le (1-\min(A,B_*))M=:C .
\]
Here we used $\EE\bar h=1$ and $\EE\mu^2\le M$. The remainder after the linear term is exactly $800\EE[\bar h\ln\sum_j q_j\exp(uU_j)]$. For $W_0$ we have $|U_j|\le4$. Using $\ln v\le v-1$ and the exponential series gives the bound
\[
 F(S_0+uW_0)\le F(S_0)+uPG+50(\exp(4u)-1-4u)C .
\]

\para{Sharper remainder for $W$.}
Define $D_k=\sum_j q_j^k H_j$, $A_2=\sum_j q_j^2$ so $D_1=h_*$. Expanding the centered cube and grouping triples of slot indices by coincidence gives
\[
 \EE[\bar h\sum_j q_j U_j^3]
 =k_1\EE V_1^3+k_2\EE[V_1^2 V_2]+k_3\EE[V_1 V_2 V_3],
\]
where the three coefficients are the $\bar h$-weighted means under $\OO$ of
\[
 D_1-3D_2+2D_3,\qquad
 -3((1-2A_2)D_1-D_2+2D_3),\qquad
 2(D_1^3-3A_2D_1+2D_3).
\]
At length seven or eight, $\sum_i |k_i|<.023$ for each of the three specified priors. Each moment on the right has absolute value at most $\sqrt{M L_4}$ by H\"older and Cauchy--Schwarz.

For any real random variable $T$ with moments $m_j$, its fourth central moment is at most $7m_4/3$. Indeed $|m_3-m_1m_2|\le\sqrt{(m_2-m_1^2)(m_4-m_2^2)}$. Expanding and using $2|m_1|\sqrt{m_2-m_1^2}\le m_2$ bounds the centered moment by $m_4+m_2^2/3+2m_2\sqrt{m_4-m_2^2}\le7m_4/3$. Apply this with probabilities $q$. As the conditional fourth moment of $T_j$ depends only on the query, $\EE[\bar h\sum_j q_j U_j^4]\le7L_4/3$. For $|uU_j|\le 2uR$, terms of order four and higher in the exponential are bounded by a geometric series with ratio $2uR/5<1$. Thus
\[
 F(S_0+uW)\le F(S_0)+uPG+400u^2 C+
 \frac{800u^3}{6}\left(.023\sqrt{M L_4}+
 \frac{7uL_4}{12(1-2uR/5)}\right).
\]

\para{Verification.}
The script \verb|pairs92.py| enumerates all sign pairs, grouping slots by the sums of the first three powers of their prior weights in each of four cells. This suffices for $F(S_0),G,A,B_*$ and the three cubic coefficients. It rounds outward on a $10^{-32}$ grid, bounding the exponential tail after degree 33 by twice its first omitted absolute term for arguments within $[-1/2,1/2]$. For the logarithm of a ratio $r\in[1/2,2]$ it uses 38 odd terms in $(r-1)/(r+1)$ with a geometric remainder. Square roots round up. At $u=.046$ the first construction gives strong-eighth upper bounds $.44419,.46105,.48399,.49214,.50449,.50928$ for $n=6,7,9,10,12,13$. The revised construction with $u=.049$ passes all three tests for every $2\le n\le19$, with strong-eighth bound $.509666$ at 19. At 20 the bound $.512602$ is inconclusive. Neither calculation excludes better scores.

%% file: paper/compact/budget91.tex
\subsection{Learning the First Correction from Labeled Choices}\label{app:budget91}
We compare the fixed coefficients $(.153,.105,.046)$ of the $W_0$ construction in \cref{app:same92} with estimates from choices in the family $aK+bL+tW_0$.
\para{Learning the three coefficients.}
We fixed this family and all 19 sizes before drawing fresh samples. For each size and each of three runs, fit $(a,b,t)$ from zero on $2^{17}$ labeled strong-eighth lists by Newton updates of the negative log likelihood. We use all address and sign fields. For the positive slot draw $(K,L)$ from $h/4$, set $B=L X_J$ and $Y_I=KB$, and leave all other signs independent and fair. All fits reached gradient maximum norm below $10^{-10}$ within 20 steps. Freeze the fit and test all three priors on the same $2^{17}$ new background lists per run, using the corresponding prefix and $\bar h$ for each. There is no validation or width search in this follow-up.

\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
& & \multicolumn{3}{c}{Strong eighth, test means} & Strong eighth & All three\\
$n$ & Width & Run 1 & Run 2 & Run 3 & Population upper bound & Test passes\\
\midrule
6 & 7 & .43925 & .45037 & .44397 & .44419 & 3/3\\
7 & 8 & .45754 & .47445 & .45437 & .46105 & 3/3\\
9 & 10 & .48339 & .48261 & .48564 & .48399 & 3/3\\
10 & 11 & .49916 & .49021 & .48756 & .49214 & 3/3\\
12 & 13 & .50373 & .50853 & .52885 & .50449 & 2/3\\
13 & 14 & .53826 & .51224 & .52789 & .50928 & 0/3\\
\bottomrule
\end{tabular}
\end{center}
Entries are rounded up. The upper bounds concern the fixed analytic coefficients, while test means concern learned coefficients. All 57 fits passed at seven and at ordinary eight. Under strong competition, 14 passed and five sizes met the two-of-three rule. At $n=12$ the second run's standard error was $.00087$. At $n=13$ even the best run missed, despite the population guarantee for a different coefficient vector. None passed at the remaining 13 sizes. The complete records in \verb|new90/same91| include all failures. These results do not locate a minimum width or prove that any larger size must fail.

%% file: paper/compact/study92.tex
\subsection{Fitting the Corrective Features on Fresh Samples}\label{app:study92}
We used all 27 sizes from the two paired-law studies and their extension, together with $48,64,96,128,192,256,384,512,768,1024,1536,2048,4096$. The protocol and code hashes are in \verb|focus92|. The population analysis motivated the features. No population coefficient, width bound or slope was used to fit them. For each of five new seeds per size, draw $2^{24}$ positives as a multinomial histogram and form the empirical density $\hat h$ relative to uniform cells. Draw 8192 independent background training lists. Least squares regresses the centered $\ln\hat h$ on the chosen columns. The alternative minimizes
\[
  \sum_{\rm lists}\left[\left(\sum_j\pi_j\hat h_j\right)\ln\sum_j\pi_j e^{S_j}
       -\sum_j\pi_j\hat h_j S_j\right]
\]
under the strong prior with up to seven Newton steps from zero. This is list cross-entropy for the empirical teacher. Test losses use the true posterior on 32768 new background lists per seed with the corresponding density weight. A joint pass requires all three test means at most $.51$ in a single run. A size passes with at least three such runs. A pass is an observation, with sampling uncertainty especially near the threshold.

\para{Fixed width.}
We fit the two main effects alone, then add one column $W_0$, $W$ with $c=0$, or $W$ with $c=1/(n-1)$, as defined in \cref{app:same92}. The $c=0$ column uses $d=\lambda$. Each fits in $n+1$ coordinates. We retain all outcomes across 200 runs per method. The size columns give the last passing size. Every size from five through the reported endpoint passes and none passes afterwards.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
 &\multicolumn{2}{c}{Least squares}&\multicolumn{2}{c}{List cross-entropy}\\
Additional column&Runs&Size&Runs&Size\\
\midrule
None&0&--&0&--\\
$W_0$&40&12&48&14\\
$W$, $c=0$&61&16&70&18\\
$W$, $c=1/(n-1)$&62&16&73&19\\
\bottomrule
\end{tabular}
\end{center}
With the last list fit the strong medians are $.50996$ at 19 and $.51083$ at 20. The respective runs giving those medians have within-run Monte Carlo standard errors $.00164$ and $.00163$. This small difference cannot locate a critical size. The population result through 19 is for a separate fixed score.

\para{A scalable search with a specified basis.}
For each budget $k$ add one tied-coefficient column $H\ind_{\{n(I-1)+J\le k\}}$ to the last design. We evaluate the sum directly and charge $k$ address-specific field coordinates, one per selected pair, counting $n+1+k$ even if a cheaper implementation exists. Only the accessed sign bits need to be drawn. Repeated query addresses share one bit, and unobserved sign sums use independent binomials. On 8192 separate validation lists evaluate the median least-squares fit against $.5049$ with the strong prior. If zero passes use it, else bisect between zero and $n^2$ to resolution $\max(1,\operatorname{round}(.002n^2))$, retaining a passing endpoint. This search makes no inference about skipped budgets. Lock it before testing either method. There are 199 and 200 joint passes out of 200 respectively. The least-squares miss is at $n=256$, width 7809 and strong test loss $.51067$ in run four. At $n=40,128,4096$ the budgets are $175,1985,2166785$. The full log slope is $2.028$ and the last six sizes give $2.007$. Allocating nearly a constant fraction of all pairs makes such a slope unsurprising. This implementation permits neither an unrestricted rank search nor efficient cancellation across all address pairs.

%% file: paper/compact/dense92.tex
\subsection{Search Strategies at Fixed Width}\label{app:dense92}
Does a more extensive search recover the performance of a structured start? We reuse the paired generator with three fresh repetitions per size and fix the width at $n+1$. Each repetition draws $2^{24}$ positive cells and estimates the score table from the empirical log density ratio. All fits share these counts, 16,384 reference validation lists and 32,768 independent reference test lists. We compare the original two Gaussian starts (dual widths near a quarter and a half of the total, respectively dual first and field first) with an enlarged pool adding dual widths $1,2,3$ updated dual first. At each of 20, 60 and 120 sweeps we choose the smallest empirical squared error within each pool. A third fit initializes the two dual and $n-1$ field factors by Appendix~\ref{app:same92} with $\lambda=1/16$, substituting the three empirical log-ratio coefficients for $\alpha,\beta,u$. It then updates both branches freely, keeping their widths fixed. We retain its initialization as well. All selections precede the test draws.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{rcccccc}
\toprule
&\multicolumn{2}{c}{Original}&\multicolumn{2}{c}{Enlarged}&\multicolumn{2}{c}{Structured}\\
$n$&60&120&60&120&0&120\\
\midrule
6 &.6562&.5943&.6469&.5501&.3866&.3866\\
12&.5727&.5559&.5707&.5525&.4816&.4816\\
19&.6020&.5792&.5309&.5303&.5163&.5163\\
24&.6042&.5831&.5394&.5390&.5286&.5287\\
\bottomrule
\end{tabular}
\end{center}
Entries are median strong-eight test $800D_8$ by sweep count. Neither random pool meets $.51$ on any repetition at these budgets. The structured score meets it in all three repetitions at each of $n=6,12$ and none at $19,24$. Selecting by strong-eight validation loss across all 19 snapshots in each repetition always chooses the structured initialization. After 120 sweeps from this start the absolute test loss change is below $.00003$ in every repetition. The initialization projects an estimated pointwise target. Its failure at $n=19$ despite a feasible population score at this width illustrates the cost of using pointwise coefficients for a list objective.

%% file: paper/compact/arrival92.tex
\subsection{Conditional Loss Under Random Arrival}\label{app:arrival92}
In the experiment of \cref{sec:arrival}, the arrival position $t_{\mathrm{s}}$ is uniform on $\{6,\ldots,12\}$ and independent of the reference fields. The first slot has weight 20, slot $t_{\mathrm{s}}$ has weight 7, and all others have weight 1. At each prefix $m=2,\ldots,16$ we normalized the visible weights. Each horizon defines its own posterior prediction task on the shared reference lists.

In each of five runs per size we fitted the three coefficients of $K,L,W$ from Appendix~\ref{app:same92} at width $n+1$ using weights $(20,1,1,1,1,1,1)$. We minimized empirical list cross-entropy with up to seven Newton steps from zero, using $2^{24}$ positive cell draws and $8192$ training reference lists. We froze the score, applied the visible prior externally, and averaged $800D_m$ over all seven arrival times on the same $32768$ fresh reference lists per run, retaining the likelihood-ratio weighting. At $m=8$, the overall risk weights $t_{\mathrm{s}}\le8$ by $3/7$ before taking medians across runs.
\begin{center}
\small
\begin{tabular}{rccc}
\toprule
$n$ & $t_{\mathrm{s}}>8$ & $t_{\mathrm{s}}\le8$ & Overall\\
\midrule
12   & .3618 & .4749 & .4102\\
40   & .4115 & .5408 & .4670\\
100  & .4237 & .5563 & .4805\\
4096 & .4334 & .5681 & .4911\\
\bottomrule
\end{tabular}
\end{center}
Each displayed median has a five-run range of length below $.0037$ and each within-run Monte Carlo standard error is below $.0015$. For the three larger sizes every run passed $.51$ overall at eight slots and missed it conditional on arrival. The first overall miss occurred at nine slots in all these runs and at eleven for $n=12$. These are crossings of the frozen predictor's estimated risk. They leave open what refitting at the same width can achieve.

%% file: paper/compact/slopes93.tex
\subsection{Predicting Width at Unseen Task Sizes}\label{app:slopes93}
We evaluate validation-selected widths for the strong eighth slot. A size receives one vote, including when a subsequent test misses. We minimize the sum of squared errors in natural log width and report its root mean square on the indicated sizes. The affine fit may have a negative intercept but stays positive on the data range. The two mixtures have nonnegative coefficients. We fit a common scale in log space for each shape, then search the mixture proportion on a grid of step $.001$ and refine local minima.

\para{Product-basis search.}
We use the original 15 paired sizes and their four-size extension, excluding the separate eight-size study below. We use one slope per condition, with an intercept, retaining all test failures. The seven and strong-eight slopes are $.942694$ and $1.503572$. Applying the same regression to the analytic reference $n+1$ gives $.935559$. The latter is a scale comparison only. The following sensitivities concern strong eight. Dropping the smallest one, three or five sizes gives $1.548,1.618,1.626$. Overlapping windows of six sizes give $1.174$ to $1.779$. On the same visited grids, selecting by a single seed gives $1.516,1.517$ and $1.531$ (last seed missing $n=6$). At 20 instead of 60 sweeps the slope is $1.584$ on 16 sizes, with no validation pass at $6,36,40$. Replacing the validation cutoff by $.99$ times $.49,.50,.51,.52,.53$ gives slopes $1.615,1.603,1.504,1.452,1.431$ on $17,18,19,19,19$ sizes. The first two omit $25,40$ and $40$, respectively. Incomplete fits describe only the observed subset. The eight other sizes overlap the training range except at $n=5$. Both comparisons from the original 15 sizes are retrospective.

\para{New sizes for a restricted fit.}
We separately extend the address-specific fit. Add a common coefficient times $H\ind_{\{nI+J<k\}}$ to a fitted combination of $K,L,W$ from \cref{app:same92}, numbering addresses from zero. Charge one field coordinate per retained pair, for $n+1+k$ in total. We froze forecasts using all 40 previous sizes or the 13 with $n\ge48$ before drawing the new samples. At each new size, five runs use $2^{24}$ positive draws and $8192$ background training lists for least squares on centered empirical log density. Bisect $k$ on $[0,n^2]$ to within $.002n^2$ using the median strong-eighth loss on $8192$ validation lists per run, retaining the passing endpoint at $.5049$. Lock before testing on $32768$ fresh lists per run.

\begin{center}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$n$ &6144&8192&12288&16384&24576&32768\\
\midrule
Width &4798465&8265729&18886657&33046529&76701697&138444801\\
Median test loss &.5054&.5073&.5043&.5056&.5055&.5013\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Log width RMSE & $an$ & $an+b$ & $an^p$ & $an+bn^2$ & $an^2$ & $an^{\sqrt2}$ & $an+bn^{\sqrt2}$\\
\midrule
Product basis, 19 in sample &.2761&.1536&.0638&.0420&.2724&.0796&.0796\\
Original 15 to other 8 &.1837&.2295&.1511&.1239&.4044&.1366&.1366\\
Original 15 to larger 4 &.4815&.2947&.0902&.0195&.3724&.1280&.1280\\
Address fit, 40 to new 6 &5.9275&5.5840&.0178&.2271&.1596&3.5380&3.5380\\
Address fit, 13 to new 6 &3.6929&3.2375&.0567&.0350&.0350&2.1762&2.1762\\
\bottomrule
\end{tabular}
\end{center}
All 30 primary runs pass at $.51$ under all three priors. The six-size slope is $2.013$. Quartering or quadrupling both training counts gives $2.017$ or $2.015$, and changing only the search resolution to $.008$ or $.0005$ gives $2.016$ or $2.013$. Only the smaller training budget loses a run ($n=12288$, loss $.51224$, standard error $.00181$). The address fit buys a nearly constant fraction of $n^2$ pairs. Its slope measures that allocation rule. Even within this family the best forecast changes with the fitting range.

%% file: paper/compact/evidence88.tex
\section{Evidence Prediction with Frozen Encoders}\label{app:evidence88}

Can a predictor fitted on one collection meet the short-list loss target, lose that possibility at the same width on a longer list, then meet it again after widening? We test a position readout using actual evidence annotations. The lower bound covers every refit on the evaluation table, whereas each feasible predictor uses only training counts.

\para{What is visible.}
We use HotpotQA (hard distractor subset) and 2WikiMultihopQA \citep{hotpot,twowiki}. We take the encoder views from MiniLM and BGE \citep{miniembed,bge}. Each retained question has ten distinct paragraph titles in dataset order and two distinct supporting titles in this list. For each frozen encoder $X$ (MiniLM or BGE) let $I$ be the position of the highest-scoring paragraph among all ten, taking the first in a tie. This ten-way summary is available even on the short list. It can point outside the prefix. The experiment measures the cost of turning this summary into probabilities on a prefix, excluding the cost of computing it. The order and summary are fixed as the prefix grows.

Write position $a=2(U-1)+J$ with $J\in\{1,2\}$. The query is $(I,X)$ and the item is $(J,U)$. Use \cref{eq:class} with uniform priors. Each annotated evidence position contributes one occurrence in each encoder view. Condition on the occurrence lying among the first $m$ positions. A question can contribute zero, one or two annotations per view. All retained counts are positive. The validation counts $C_{ixa}$ record these occurrences. With $C_{ix+}=\sum_{a\le m}C_{ixa}$ and $N_m=\sum_{ix} C_{ix+}$, our criterion is
\[
 p_{ixa}=C_{ixa}/C_{ix+},\qquad
 D_m(S)=\frac{1}{N_m}\sum_{ix}\sum_{a\le m}C_{ixa}\ln\frac{p_{ixa}}{Q_{ixa}(S)}.
\]
This is mean validation log loss above the empirical conditional entropy given $(I,X)$. It weights occurrences, not rows equally. The entropy uses validation annotations only for evaluation. The two views share questions and are not independent samples. These finite conditional laws need no independent-distractor assumption.

\para{Training and transfer.}
Each source supplies 15,551 training questions. There are 7,345 and 9,438 validation questions on HotpotQA and 2Wiki, respectively. Training excludes normalized question matches to validation within each collection. We retain all eligible HotpotQA training questions and take the smallest 15,551 eligible example-ID digests on 2Wiki. The collections have disjoint archived ID digests, which does not exclude shared topics or text. Let $T_{ixa}$ denote the training counts on all ten positions. We use all ten when fitting the winner bonus, even for shorter prefixes. We chose the task and tolerance after inspecting multiple lengths and orders and developed the tied predictor after preliminary transfers. The raw splits are disjoint within each collection. This retrospective comparison estimates minima on the two empirical tables.

\para{Loss identity.}
Write $z_{ixa}=\ln Q_{ixa}-\ln p_{ixa}$. Since the two distributions sum to one in each row, we have
\[
 N_mD_m(S)=\sum_{ixa} C_{ixa}(\exp(z_{ixa})-1-z_{ixa}).
\]
Each summand is nonnegative. This lets us replace observed counts by smaller common weights before grouping the terms in pairs.

\para{Numerical verification.}
The script {\ttfamily evidence88/verify.py} checks the archives, counts and frozen losses. To enclose every needed logarithm of a positive integer, remove powers of two to leave $b\in[1,2]$. For both $b$ and $2$ put $y=(b-1)/(b+1)$ with the respective argument. Round the first 22 terms of $2\sum_{k\ge0}y^{2k+1}/(2k+1)$ down to $10^{-20}$ and allow 23 units for rounding and the tail, since $0\le y\le1/3$.

\input{compact/paired88}

%% file: paper/compact/paired88.tex
\subsection{Exact Widths from Paired Positions}\label{app:paired88}

We now use the two fields of a position jointly. We include every even prefix so that each pair of positions is complete.

\begin{theorem}\label{thm:paired88}
On each of the two empirical laws of \cref{app:evidence88}, with uniform priors and the two branches of \cref{eq:class}, the least total width at $.006$ nats is $m/2$ for $m\in\{2,4,6,8,10\}$. A single fit to HotpotQA training counts attains these widths on both validation tables by truncation.
\end{theorem}

\begin{proof}
Write $k=m/2$. Fix an encoder $x$ and subtract the even score from the odd score in each pair $u$. The resulting $10\times k$ matrix has entries
\[
 P_{iu}=f(i,x)^\top[g(1,u)-g(2,u)]
       +[\phi(i,1)-\phi(i,2)]^\top\psi(x,u).
\]
Thus $\rank P\le w$ for every allocation across branches. Put $L_{iu}=\ln(C_{ix,2u-1}/C_{ix,2u})$, $c_i=\min_{a\le m} C_{ixa}$, $c=\min_i c_i>0$, $W=\operatorname{diag}(c_i/c)$ and $\rho=\sigma_{\min}(W^{1/2}L)$. If $w<k$, a unit vector in the kernel of $P$ gives $\fn{W^{1/2}(P-L)}\ge\rho$.

For $z=\ln Q-\ln p$ the paired differences equal $P-L$, since the row normalizers cancel. At fixed difference $a-b=t$, the minimum of $\exp(a)+\exp(b)-2-a-b$ occurs at $\exp(a)+\exp(b)=2$ and equals $G(t^2)$, where $G(v)=2\ln\cosh(\sqrt v/2)$. This function is increasing and concave since $G'(v)=\tanh(\sqrt v/2)/(2\sqrt v)$ decreases. As $G(0)=0$, it is subadditive and $G(dv)\le dG(v)$ for $d\ge1$. Applying the nonnegative loss identity of \cref{app:evidence88} to pairs and using $c_i$ as a common lower weight, the numerator for view $x$ is at least
\[
 \sum_{iu}c_i G((P_{iu}-L_{iu})^2)
 \ \ge\ cG\big(\fn{W^{1/2}(P-L)}^2\big)\ \ge\ cG(\rho^2).
\]
Sum over both views and divide by $N_m$.

For the upper bound, count $A_x=\sum_i T_{ixi}$ training occurrences at the winning position out of $B_x=\sum_{ia}T_{ixa}=31102$ over all ten positions. Assign the same weight to each of the nine alternatives. With $\beta_x=\ln(9A_x/(B_x-A_x))$, the score $\beta_x\ind_{\{i=a\}}$ uses only the second branch,
\[
 \phi(i,j)=(\ind_{\{i=2u-2+j\}})_{u=1}^k,\qquad
 \psi(x,u)=\beta_x e_u .
\]
If $i>m$ the prediction is uniform. The table gives lower bounds for all $w<k$ rounded down and frozen losses at $k$ rounded to nearest, grouped by validation collection. The last two columns in each group name the training source.
\begin{center}
\small
\begin{tabular}{@{}rr rrr rrr@{}}
\toprule
 & & \multicolumn{3}{c}{HotpotQA validation} & \multicolumn{3}{c}{2Wiki validation}\\
\midrule
$m$ & $k$ & $w<k$ & HotpotQA & 2Wiki & $w<k$ & HotpotQA & 2Wiki\\
\midrule
 2 & 1 & .044080 & .001267 & .002127 & .046053 & .001434 & .001159\\
 4 & 2 & .019048 & .002054 & .003459 & .021528 & .002375 & .001520\\
 6 & 3 & .012602 & .002509 & .005356 & .012595 & .003569 & .002577\\
 8 & 4 & .008826 & .002640 & .006446 & .008768 & .003690 & .002635\\
10 & 5 & .006474 & .002838 & .007004 & .006472 & .004074 & .002667\\
\bottomrule
\end{tabular}
\end{center}
Both within-collection fits and HotpotQA to 2Wiki meet the target throughout. The reverse transfer fails at eight and ten, even at the optimal width. The exact minima and the successful HotpotQA transfer hold throughout $[.0041,.0064]$ nats by the same bounds.
\end{proof}

\para{Arithmetic.}
{\ttfamily evidence88/paired88.py} uses the log bounds above. Rounding each log count down to multiples of $10^{-12}$ gives paired differences $\widetilde L$ with weighted Frobenius error at most $10^{-12}\sqrt{k\sum_i c_i/c}\le10^{-11}$. For each proposed lower bound $r$ on $\rho$ we check positive pivots of $\widetilde L^\top W\widetilde L-(r+10^{-11})^2\mathrm{Id}$ exactly. With $y=(r/2)^2/2+(r/2)^4/24$ and $z=y/(2+y)$, the positive series for $\cosh$ and $\operatorname{arctanh}$ give $G(r^2)\ge2\ln(1+y)\ge4(z+z^3/3)$. Frozen probabilities use integer weights $9A_x$ and $B_x-A_x$.

\para{Exchanging the two position fields.}
Keep all observations, coefficients, splits, priors and losses. Now let $J$ be the pair index and $U$ the parity. With $m\ge4$, set $\phi(i,j)=(\ind_{\{i=2j-1\}},\ind_{\{i=2j\}})$ and $\psi(x,u)=\beta_x e_u$. This implements the identical winner score at width two. At $m=2$, the difference of the two scores is $\beta_x(\ind_{\{i=1\}}-\ind_{\{i=2\}})$, which takes one coordinate up to a row shift. Width zero still fails by the original null comparison.

For the converse at $m\ge4$, use differences between positions $(1,3)$ and $(2,4)$ for each fixed $x$. Their matrix on winners versus parity again has rank at most $w$ since both columns compare the same two pair indices. Use the previous proof on these four positions, dropping other nonnegative terms and dividing by $N_{10}\ge N_m$. Lower bounds for the two singular values, one per encoder, are $(2.88,3.02)$ on HotpotQA and $(3.00,3.35)$ on 2Wiki, checked by the same rational calculation in {\ttfamily paired88.py}. This gives losses above $.008218$ and $.008184$ respectively for every width below two. The resulting minimum is therefore $\min(m/2,2)$ across the same tolerance interval.

\para{What survives scalar calibration?}
On these same validation tables at $.006$, allow a shared nondecreasing function of the score before softmax. With the original fields the five minima become $1,1,2,2,2$. To see sufficiency, set $v_a=(\cos(\pi a/5),\sin(\pi a/5))$ and use two dual coordinates for
\[
 z=(1+\beta_x/16)\langle v_i,v_a\rangle,\qquad g(z)=16(z-1)_+ .
\]
The HotpotQA bonuses lie in $(0,2.2)$. Every nonwinner gives $z\le(1+2.2/16)\cos(\pi/5)<1$, so $g$ reproduces the frozen logits. Through four positions one field coordinate suffices. Put $\sigma_1=1,\sigma_2=-1$ and $\sigma_u=0$ for $u>2$. Use $\phi(i,j)=\ind_{\{i\equiv j\bmod 2\}}\sigma_{\lceil i/2\rceil}$ and $\psi(x,u)=(1+\beta_x/16)\sigma_u$.

Width zero still fails. At fixed encoder, a single dual coordinate has at most two possible strict winner positions, the two extremes of the item scalar. One field coordinate has at most two per parity, by the same argument on $\psi(x,u)$. Calibration cannot create a strict winner. At $m\ge6$ at least two rows $i\le m$ per encoder therefore have another position tying or beating $i$. The validation counts satisfy $a=C_{ixi}\ge565$ and $b=C_{ixj}\le140$ for $j\ne i$. Grouping the two positions and applying the binary Pinsker inequality costs at least $(a-b)^2/(2(a+b))$ in the loss numerator. This bound increases in $a$ and decreases in $b$ for $a>b$. The four affected rows cost at least $4(565-140)^2/(2(565+140)\cdot37752)>.0135$ after normalization. A strictly increasing map also suffices for the upper bounds by giving the flat segment arbitrarily small positive slope, using the strict loss margins and continuity on the finite tables.

%% file: paper/compact/appendix92.tex
\subsection{Predicting Evidence from the Visible Prefix}\label{app:prefix92}
This follow-up uses the same stored question IDs, labels, and per-paragraph scores as \cref{app:evidence88}. For each $m=2,\ldots,10$, recompute the highest-scoring position $I$ among the first $m$ paragraphs, taking the first tie. The query is $(I,X)$ with encoder $X$. Each position $a$ supplies $U=a$ with $J$ constant. Thus for fixed encoder $x$ the $m\times m$ score matrix
\[
 S_{ia}=f(i,x)^\top g(a)+\phi(i)^\top\psi(x,a)
\]
has rank at most $w=r+s$. This interface charges for producing logits from separate winner and position representations. Allowing a direct equality test, for example by placing the entire position in $J$ instead, implements the winner bonus below in one coordinate. We retain the previous paired-field control to show this dependence.

\para{Protocol.}
In each collection sort the 15,551 training questions by archived ID digest. Fit on the first 12,440 and select on the remaining 3,111. The previous validation questions form a disjoint test split in this follow-up, with 7,345 HotpotQA and 9,438 2Wiki questions. Both encoder views stay together. This is a retrospective reuse of data previously inspected for the full-list experiment. We use the occurrence-weighted criterion of \cref{app:evidence88} with the new winner, uniform priors and the same $.006$ target. Only evidence positions in the current prefix count. The archive includes the plan, training and validation counts, and choices locked before this evaluation of the new predictors.

For each encoder let $A$ be the number of training occurrences at the winner among $B$ in the prefix. The maximum-likelihood winner bonus is $\beta=\ln((m-1)A/(B-A))$. The score $\beta\ind_{\{i=a\}}$ uses $m-1$ coordinates up to a row shift, by subtracting the last column and representing the remaining columns by the standard basis. Compare the bonus learned at two and held fixed, the bonus refitted at each length, and the log of each training count plus a half inside the logarithm. Validation chooses the smallest loss, breaking ties in that order. It selects the frozen bonus at two and the refit thereafter on HotpotQA, the smoothed table through four and the refit thereafter on 2Wiki. All selected predictors and all refitted bonuses reach the target. The table gives test losses in $10^{-3}$ nats, rounded to nearest. Transfer of the refitted bonuses from HotpotQA succeeds throughout on 2Wiki, while the reverse transfer misses at nine and ten.
\begin{center}
\small
\begin{tabular}{@{}ll*{9}{r}@{}}
\toprule
Collection & Fit & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
\midrule
HotpotQA & Frozen bonus & 0.42 & 2.18 & 6.53 & 10.63 & 14.31 & 16.95 & 18.55 & 20.18 & 21.72\\
HotpotQA & Refitted bonus & 0.42 & 0.55 & 0.56 & 1.07 & 1.30 & 1.48 & 1.90 & 2.31 & 2.85\\
HotpotQA & Smoothed table & 0.58 & 0.61 & 0.79 & 1.81 & 2.62 & 3.08 & 4.13 & 5.37 & 5.63\\
2Wiki & Frozen bonus & 5.31 & 2.23 & 2.03 & 3.92 & 6.26 & 8.81 & 10.67 & 12.93 & 14.81\\
2Wiki & Refitted bonus & 5.31 & 4.18 & 2.87 & 2.61 & 2.09 & 1.66 & 1.87 & 2.22 & 2.64\\
2Wiki & Smoothed table & 5.55 & 4.54 & 3.15 & 3.57 & 3.31 & 2.74 & 2.92 & 3.60 & 3.86\\
\bottomrule
\end{tabular}
\end{center}

\para{Lower bound for every refit.}
Fix one encoder, write $C_{ia}$ for its positive test counts, $L_{ia}=\ln C_{ia}$ and $N$ for the total number of occurrences across both views. If $w<m-1$, there exists a unit $v\perp\mathbf1$ with $Sv=0$. For $Z_{ia}=\ln Q_{ia}-\ln p_{ia}$ row normalization cancels, so $v^\top Z v=-v^\top L v$. With $\Phi(z)=e^z-1-z$, the contribution to $ND_m$ is $\sum C_{ia}\Phi(Z_{ia})$. Put $\Psi(t)=(1-t)\ln(1-t)+t$ for $t<1$. Fenchel's inequality at dual coefficients $-100v_iv_a$ gives
\[
 \sum_{ia} C_{ia}\Phi(Z_{ia})
 \ge 100v^\top L v-\sum_{ia} C_{ia}\Psi(100v_iv_a/C_{ia}).
\]
Indeed $\sup_z(-tz-\Phi(z))=\Psi(t)$. Let $M_{ia}=(1+\ind_{\{i=a\}})/2-1/m$. For distinct indices, $4v_iv_a\le(v_i+v_a)^2\le2-4/m$ by projection onto $\mathbf1^\perp$. For equal indices projection gives $v_i^2\le1-1/m$. Hence $v_iv_a\le M_{ia}$, and $100M_{ia}<C_{ia}$ in every table. Since $\Psi(t)/t^2=\int_0^1(1-z)/(1-zt)\,\dd z$ is increasing, the penalty is at most $u^\top D u$ where
\[
 u_i=v_i^2,\qquad D_{ia}=C_{ia}\Psi(100M_{ia}/C_{ia})/M_{ia}^2 ,
\]
using $5000/C_{ia}$ if $M_{ia}=0$. With $\operatorname{sym}(A)=(A+A^\top)/2$ and $E$ having columns $e_j-e_m$ for $j<m$, the two certificates per view are
\[
 E^\top(\operatorname{sym}(L)-\rho\,\mathrm{Id})E\succ0,\qquad
 (100\rho-.00315N)\mathbf1\mathbf1^\top-\operatorname{sym}(D)\succ0 .
\]
As $\sum_i u_i=1$, each view contributes more than $.00315N$. Summing gives $D_m>.0063$. In contrast the refitted bonuses all cost less than $.00532$. This proves the exact minimum $m-1$.

\para{Arithmetic.}
The script \verb|real92/certificate.py| gives all 36 rational choices of $\rho$. Using the log enclosures in \cref{app:evidence88}, it rounds $L$ down at mesh $10^{-12}$ and increases $\rho$ in the first test by $m10^{-12}$ to cover the operator norm error. It rounds $D$ upward entrywise at that mesh, valid because $u$ is nonnegative. After clearing denominators it checks all pivots exactly. Table losses are enclosed from the integer weights $(m-1)A,B-A$ using the same log bounds.

\para{Shared monotone calibration.}
With $b_a=(\cos(\pi a/5),\sin(\pi a/5))$, two coordinates give $z=(1+\beta/16)b_i^\top b_a$. The fitted bonuses lie in $(0,2.2)$, so $16(z-1)_+$ recovers them exactly and vanishes off the winner. Conversely at fixed encoder a rank-one score has at most two possible strict winners, the extremes of its item vector, even after monotone calibration. For $m\ge3$ in at least $m-2$ rows per encoder some other position ties or beats the annotated modal position $i$. Put $a=C_{ii}$ and $b=\max_{j\ne i}C_{ij}<a$. Grouping those two positions and applying binary Pinsker gives row cost at least $(a-b)^2/(2(a+b))$ in the numerator. Summing $m-2$ times the smallest such bound per encoder and dividing by $N$ gives more than $.064$ in each case. At two, width zero remains uniform and fails. The calibrated minimum is therefore $\min(2,m-1)$. A strictly increasing map can replace the flat part by an arbitrarily small positive slope because all upper bounds have strict slack.

%% file: paper/compact/fusion93.tex
\subsection{Refitting Frozen Paragraph Similarities}\label{app:fusion93}

How much can a retriever recover by changing only the scale of its logits? We use the annotated supporting paragraphs of HotpotQA and 2WikiMultihopQA and the disjoint question splits of \cref{app:prefix92}. Each paragraph supplies only its own MiniLM and BGE similarities to the question. The archived integer dot products divided by $8192^2$ approximate cosine similarities. We use no position feature, winning index or paragraph outside the prefix. This is a retrospective study of previously inspected archives.

\para{Endpoint.}
For each question $i$ and prefix length $m$, let $y_{ia}$ indicate an annotated support at paragraph $a\le m$, and $k_i=\sum_{a\le m}y_{ia}$. With uniform priors use
\[
 L_m=-\frac{\sum_i\sum_{a\le m} y_{ia}\ln Q_{ia}}{\sum_i k_i}.
\]
Each support counts once, including both if visible. Questions with no visible support contribute zero to both sums. We compare scores on identical labels at the same length. Increasing $m$ also changes which labels are visible, so differences across lengths do not isolate an effect of adding candidates. This raw cross-entropy has no conditional entropy subtraction.

\para{Training and evaluation.}
For each collection, fit on 12,440 questions, choose between the two single-signal fits on 3,111 validation questions and lock the choices before testing. There are 7,345 and 9,438 test questions, respectively. Fit one inverse temperature per signal separately, or both coefficients jointly in a linear combination, minimizing $L_m$ on $[0,100]$ per coefficient. All 54 fits reached projected gradient below $10^{-8}$ within 60 Newton steps. Validation chose BGE at every length. We compare its scale learned at two paragraphs with the one refitted at each length. Both BGE scales are positive, so every comparison and tie is preserved.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r*{10}{r}@{}}
\toprule
 & \multicolumn{5}{c}{HotpotQA} & \multicolumn{5}{c}{2WikiMultihopQA}\\
\cmidrule(lr){2-6}\cmidrule(lr){7-11}
$m$ & Labels & Frozen & Refit & Gain & SE & Labels & Frozen & Refit & Gain & SE\\
\midrule
2 & 2910 & .32189 & .32189 & 0.00 & 0.00 & 3769 & .35848 & .35848 & 0.00 & 0.00\\
3 & 4374 & .55906 & .55885 & .22 & .14 & 5632 & .60955 & .60730 & 2.25 & .55\\
4 & 5822 & .76333 & .76141 & 1.92 & .53 & 7545 & .80392 & .79979 & 4.12 & .90\\
5 & 7273 & .93830 & .93390 & 4.39 & .79 & 9534 & .97119 & .96488 & 6.32 & 1.06\\
6 & 8776 & 1.08338 & 1.07634 & 7.04 & .96 & 11418 & 1.11195 & 1.10374 & 8.21 & 1.17\\
7 & 10246 & 1.21502 & 1.20498 & 10.05 & 1.06 & 13305 & 1.24087 & 1.22969 & 11.18 & 1.26\\
8 & 11753 & 1.33343 & 1.31944 & 14.00 & 1.16 & 15165 & 1.35877 & 1.34434 & 14.43 & 1.28\\
9 & 13250 & 1.43930 & 1.42129 & 18.01 & 1.25 & 17077 & 1.46486 & 1.44608 & 18.78 & 1.27\\
10 & 14690 & 1.53879 & 1.51570 & 23.09 & 1.31 & 18876 & 1.55891 & 1.53718 & 21.73 & 1.26\\
\bottomrule
\end{tabular}
\end{center}
Frozen and refitted losses are in nats. Gain (frozen minus refitted) and its standard error are in $10^{-3}$ nats. For $N$ test questions and per-question summed differences $d_i$, the paired gain $D=\sum_i d_i/\sum_i k_i$ has estimated standard error $\sqrt{N\sum_i(d_i-Dk_i)^2/(N-1)}/\sum_i k_i$. This clusters both labels by question, conditioning on the fitted models. At ten paragraphs the pointwise normal 95\% intervals for the gains are $[.02053,.02565]$ and $[.01926,.02419]$ nats. At three on HotpotQA the interval includes zero.

\para{Does the second signal help?}
At ten the fitted BGE inverse temperature falls from the two-paragraph value of $18.71$ to $15.77$ on HotpotQA and from $14.36$ to $11.40$ on 2Wiki. All 18 fitted nonnegative combinations assign zero weight to MiniLM. The paired loss difference from refitted BGE is below $10^{-8}$ nats in absolute value in all 18 comparisons. Thus a single score adjustment helps on these labels while adding the other frozen score yields no further gain under this rule. The archive \verb|fusion93| includes all fits, paired intervals and per-question contributions. This comparison does not bound the width of a retrained encoder.

%% file: paper/compact/limits92.tex
\section{Width Under Separate Branch Constraints}\label{app:limits92}

\subsection{A Continuum of Branch Budgets}\label{app:budget92}
Consider one square type with a fixed positive four-cell law. Put
$R_D^2=\EE S_D^2$, $R_F^2=\EE S_F^2$, $R^2=R_D^2+R_F^2$ for the two contributions to \cref{eq:class}. Unlike a bound on the norm of the sum, this charges large intermediate values even when they cancel. Suppose $A_m-\eps\ge g>0$ uniformly along the sequence. Here $A_m$ uses the actual prior law.
\begin{proposition}\label{prop:trade92}
With the constraint $R\le n^{b+o(1)}$, the least achievable width exponent is $2-2b$ for
$0\le b\le b_0=\frac14\log_2(8/5)$. This holds with or without \cref{eq:block}. For $b>b_0$ the same expression remains a lower bound. Under \cref{eq:block}, the lower bound becomes $\max(\sqrt2,2-2b)$ and the exponent is at most $2-2b_0$.
\end{proposition}
\begin{proof}
Conditional Jensen given the cells replaces $S$ by its four conditional means. Indeed, conditional on a query each other slot has uniform cell probabilities, so it leaks no information about the first slot. Dropping the $H$ coefficient changes any log probability by at most twice its absolute value. Therefore $g\le 2|\EE[SH]|$. In either cut the crossing matrix is a permutation. Each projected branch matrix has Frobenius norm at most $nR_i$ by Bessel and nuclear norm at most this times the square root of its rank. Taking traces against the permutation and applying Cauchy--Schwarz gives
\[
 g/2\le|\EE[SH]|\le(\sqrt r R_D+\sqrt s R_F)/n\le\sqrt w R/n .
\]
This elementary estimate uses the same trace principle as the tensor norm bounds of \citet{houlberg,pei}. The further lower bound under \cref{eq:block} follows from \cref{thm:fixed8}.

For the upper bound pad $n$ to the next power of two $N<2n$ (allow equality $N=n$). Use the real exact crossing construction of \citet[Sections 1--3]{pei} with norm ratio $K_0=N^{\min(b,b_0)}$. For clarity, the underlying argument is short. On $\log_2 N$ bit pairs write $F_z$ for the operator swapping the pairs selected by a mask $z$. For $K_0<4$ the identity alone has rank $N^2=O(N^2/K_0^2)$. Otherwise choose the largest power of two $M$ with $2\sqrt{2M}\le K_0$. We use an unsigned average, allowing a factor of two in its trace estimate. A random binary linear map from $\log_2 M$ bits to masks has
$\E\sum_{a\ne0}4^{-|\!Ga\!|}=(M-1)(5/8)^{\log_2 N}\le 1/M$ whenever $M^2\le(8/5)^{\log_2 N}$. Here $|Ga|$ counts ones. Choose a realization at most this mean. The average $P=M^{-1}\sum_a F_{Ga}$ is an orthogonal projection. Its trace is at most $2N^2/M$ by Cauchy--Schwarz applied to $\sum_{a\ne0}2^{-|Ga|}$. Represent the identity as $MP$ minus the nonidentity terms. Partial transposition sends each swapped pair to a rank-one matrix, so the second rank is at most $N^2/M$. The sum of the norms is bounded by $2\sqrt{2M}N$ since $\|MP-I\|_F^2=(M^2-2M)\operatorname{tr}P+N^2\le 2MN^2$. Since $M>K_0^2/16$, the ranks are $O(N^2/K_0^2)$ and the sum of norms is at most $K_0 N$.

Restrict all four legs to $n$ labels. This only decreases each norm and rank. Contract with $Y_kX_l$ as in \cref{sec:repair8}. Independence of the signs makes each resulting root mean square exactly the restricted Frobenius norm divided by $n$. This realizes $H$ exactly. Add the main effects at width $2n$ and bounded additional root mean square. The sum equals a bounded Bayes logit up to a constant. This proves the upper bound with the required moment control.
\end{proof}

For $w=o(n^2)$, the gap forces $R\to\infty$. If also $\EE S^2=O(1)$, then the two norms diverge at the same rate and their normalized inner product tends to $-1$. Indeed, writing $\rho=\EE[S_DS_F]/(R_DR_F)$ gives
$\EE S^2=(R_D-R_F)^2+2R_DR_F(1+\rho)$ when both norms are positive, as they eventually must be. This last premise concerns the entire sum and need not follow from \cref{eq:block}. To attain exponent $\sqrt2$ one needs $b\ge1-1/\sqrt2$, beyond the proved matching interval.

%% file: paper/compact/calibration93.tex
\section{Width Requirements Under Monotone Calibration}\label{app:calibration93}
Allow one nondecreasing function $G$ shared across queries and items, with predicted probabilities proportional to $\pi_j\exp(G(S_j))$. The prior is applied last. We allow a new $G$ and new features at each length. We first classify scores using only two coefficients. We then give two finite examples allowing all the maps in \cref{eq:class}.

\subsection{Exact Calibration of the Two Main Effects}
For one type write $h_{kl}=h(k,l)$. Suppose at least two slots have positive prior with positive probability. There exist $a,b$ and $G$ giving the exact posterior from $aK+bL$ if and only if
\[
 (h_{++}-h_{-+})(h_{+-}-h_{--})\ge0,\qquad
 (h_{++}-h_{+-})(h_{-+}-h_{--})\ge0 .
\]
Indeed any two cells can co-occur in those slots. Comparing their odds forces $G(ak+bl)=\ln h_{kl}+c$ for one constant $c$. A nondecreasing map cannot give opposite strict effects for one sign at the two values of the other. Conversely, reverse the signs of the coordinates as necessary so that the table is nondecreasing in each. This puts $--$ first in increasing order and $++$ last. Use $(a,b)=(2,1)$ if $h_{+-}\ge h_{-+}$ in this orientation and $(1,2)$ otherwise. Interpolate the log densities in that order, assigning a flat segment for every tie. Undoing the sign changes gives the desired coefficients.

If $G$ must be strictly increasing, the only allowed ties after orientation are a tie of the two middle cells alone, two constant levels depending on just one sign, or a constant table. These follow by listing the equalities among $\pm a\pm b$ for $a,b\ge0$, and are realized by $(1,1)$, $(1,0)$ or $(0,1)$, and $(0,0)$, respectively. Of the 75 weak orders of the four labeled cells, 41 admit nondecreasing calibration and 17 admit strictly increasing calibration. The script \verb|calibration93/check.py| enumerates the additive orders and all mergers of consecutive levels and verifies the margins below. If the prior is always a point mass, every score is exact.

\para{A quantitative obstruction.}
If a displayed product is negative, take $\Delta>0$ to be the smaller absolute difference in that product and $h_+=\max h$. For every calibrated additive score, one of those two comparisons ties or reverses. On a uniform two-slot list its two cells occur in either order with total background probability $1/8$. For densities $u>v$ in this comparison, the closest prediction in binary KL subject to the wrong order is uniform. Its density-weighted cost is
\[
 \tfrac12(\varphi(u)+\varphi(v))-\varphi((u+v)/2)
 \ge \Delta^2/(8h_+),\qquad \varphi(z)=z\ln z ,
\]
by $\varphi''\ge1/h_+$. Sampling two prior indices and merging repeats as in \cref{app:round84} therefore gives $D_m(G\circ S)\ge\chi\Delta^2/(64h_+)$. This exclusion applies to the two main effects alone.

\subsection{A Calibrated Width Increase with Fixed Rankings}\label{app:order93}
Use the original square law with $n=2$, $h=1+H/2$ and tolerance $.001$ nats. Normalize each prefix of these weights.
\[
 w'_1=1,\qquad w'_j=4^{2-j}/300\quad(2\le j\le7),\qquad w'_8=1/4 .
\]
The stronger of two prior weights is always at least four times the weaker, whereas the largest likelihood ratio is three. Even a zero score reproduces every Bayes comparison at both lengths. We show that the minimum calibrated widths at seven and eight are exactly one and two.

\para{Seven slots.}
Let $s=1-\pi_1$ at seven, so $.004<s<1/225$. Under the background law write $\bar h=(1-s)h_1+sV$, where $V$ is the prior-weighted average of the remaining densities with weights renormalized. It is independent of $h_1$ with mean one. We have $D_7(0)=\EE[\varphi(h_1)-\varphi(\bar h)]$. Taylor expansion at $h_1$ gives
\[
 s(\ln3)/4-s^2\le D_7(0)\le s(\ln3)/4 .
\]
Indeed $\EE[(h_1-V)\varphi'(h_1)]=(\ln3)/4$, $|h_1-V|\le1$, and $0<\varphi''\le2$ on $[1/2,3/2]$. Hence $D_7(0)>.00107$ using $1.09<\ln3<1.10$. A constant calibrated logit has this same loss. One dual coordinate gives
\[
 S=\tfrac12(\ln3)\ind_{\{I=1,\ X_1=X_2\}}X_1Y_1 .
\]
On the indicated quarter of queries this is the exact log density up to a shift. Elsewhere it is zero. The null risk conditional on the query is constant, so the loss is $3D_7(0)/4<.00092$.

\para{Eight slots.}
Group slots one and eight. By the KL chain rule their conditional risk enters with their prior mass, greater than $.99$, and their within-pair prior is $(p,1-p)=(4/5,1/5)$. Whenever their signs $H$ differ and the raw score ties or favors the smaller $H$, monotonicity prevents moving the odds from the prior toward the posterior. The minimum binary KL on the permitted side occurs at the prior. With $u,v$ the two densities in slot order, the density-weighted cost on this event is at least
\[
 p\varphi(u)+(1-p)\varphi(v)-\varphi(pu+(1-p)v)
 \ \ge\ p(1-p)(u-v)^2/3=4/75 .
\]

Condition on $X$ and on the two addresses being equal, an event of probability $1/2$, and fix their common value $J$. Consider the two possible query addresses $i=1,2$ on the same items. At width one, either branch alone has raw scores $a_i b_j$ across these rows and the two slots. This uses equality of the item addresses for the field branch. The signs of the $a_i$ are fixed by the conditioning. The four target signs $X_JY_{j,i}$ are independent and fair. Multiply each row of target signs by the sign of $a_i$, taking the sign of zero to be positive. With probability $1/8$ these two rows are $(+,-)$ and $(-,+)$ in either order. No ordering of the two $b_j$ satisfies both strict comparisons. A zero multiplier also fails its strict comparison. Since $I$ is uniform, the error event has probability at least $1/32$ before conditioning. Thus width one costs more than $.99(4/75)/32=.00165$ nats.

Finally the identity
\[
 H=X_IY_J+
 (\ind_{\{I=1,J=2\}}-\ind_{\{I=2,J=1\}})(X_2Y_1-X_1Y_2)
\]
uses one coordinate per branch. Multiplying by $(\ln3)/2$ gives exact logits up to a shift. Both upper bounds use the identity calibration. The same minima hold for every tolerance in $[.00092,.00107]$.

\subsection{A Larger Calibrated Increase with Uniform Priors}\label{app:profile93}
Consider a constructed position task. A user profile $I$ specifies which of eight topics match the user's interests, with independent fair bits $I_a$. Position $a$ offers topic $a$. Under uniform priors the choice probabilities on a prefix are proportional to $3^{I_a}$. Take $X$ and $J$ constant and $U=a$ in \cref{eq:class}. Thus both branches together give a matrix of raw scores with rows indexed by profiles and columns by positions, of rank at most $w$. This changes the data law from the independent lookup model. For every $2\le m\le8$ the minimum calibrated width at $.0001$ nats is $m-1$. Subtracting the last logit from each row gives the upper bound with a dual encoder.

For the converse, if $w<m-1$ there is a nonzero $v\perp\mathbf1$ annihilated by the raw score matrix. Each row therefore has equal weighted mean scores on the positive and negative supports of $v$, using weights proportional to $|v_a|$ within each support. On profiles matching every positive position and no negative position, some match must tie or lose to a nonmatch even after calibration. The reverse profiles give the same obstruction. Their combined probability is at least $2^{1-m}$. The two affected positions have total probability at least $4/(3m)$ and conditional target $(3/4,1/4)$. Grouping them and applying binary Pinsker costs at least $4/(3m)\cdot2(1/4)^2=1/(6m)$. Thus the loss is at least $2^{1-m}/(6m)\ge1/6144>.0001$. The argument even permits a separate nondecreasing function for each query.

\para{Why monotonicity matters.}
If arbitrary scalar maps are free, one dual coordinate already suffices for any finite table of logits indexed by query and item. Number the queries by $i$ and items by $0\le a<M$. The product $2^{Mi}2^a$ uniquely identifies the pair. A continuous piecewise linear function can interpolate any prescribed logits on these distinct inputs. This uses unrestricted precision and places no budget on the scalar map.

%% file: paper/compact/reversal93.tex
\subsection{A Reversal Under Bounded Changes of Scale}\label{app:cal92}
A practical alternative to a free monotone map is a piecewise linear logit recalibration with controlled ratio between the steepest and shallowest slopes. For any fixed $L_0\ge1$, allow every increasing map satisfying
\[
  v-u\le f_0(v)-f_0(u)\le L_0(v-u)\qquad (u<v).
\]
The lower slope fixes raw units by positive rescaling. Apply the score condition in those units. Let $z=K+\xi H$, $h\propto\exp z$ for a sufficiently small \emph{fixed} $\xi>0$ depending on $L_0$. Here the preferred value of $L$ reverses with $K$. Use the first seven and eight slots of \cref{app:full89} with $\delta=\xi^2$ and tolerance $\xi^3$. Then the least width exponents are $1$ and $\sqrt2$ even with this calibration, under \cref{eq:block} on the raw score. For necessity it suffices to impose the projected condition of \cref{app:parity92} on $K$ before and $H$ after the arrival.

\begin{proof}
The raw score $K$ with identity calibration costs at most $(1-\pi_1)2\xi^2 e^{2\xi}=O(\xi^4)$ in loss at seven by the exponential remainder in \cref{app:full89}. At eight the exact crossing construction suffices.

If the width exponent is strictly below the claimed one, use the retained background law in \cref{app:parity92} for the indicated single character. The argument there before rounding gives $\E[eS]=o(1)$ under that law for $e=K$ or $H$ respectively. At fixed length, the restricted risk is at most $(1+o(1))\xi^3$ by domination. The cells remain conditionally independent and uniform. For slots $1,j$ with $j=2$ before and $j=8$ after arrival let
$d=f_0(S_1)-f_0(S_j)-(z_1-z_j)$. Conditional binary KL for this pair gives
\[
 \E\min(d^2,|d|)\le C\xi^3/(\pi_1\pi_j).
\]
Indeed the pair has mass bounded below, and along the first unit of error the binary log normalizer has curvature at least $c\pi_1\pi_j$ because $|z_i|\le2$. Integrate the Taylor remainder over $[0,\min(1/2,1/(2|d|))]$, taking the upper endpoint $1/2$ at zero, and use the sublist identity. All constants here are independent of $\xi$. Splitting at one gives $\E|d|=O(\sqrt\xi)$ before and $O(\xi^{3/2})$ after.

When $K_1\ne K_2$, inversion gives $K_1(S_1-S_2)\ge2(1-\xi)/L_0-|d|$. This follows by first inverting the exact target difference from the second score, then using the unit Lipschitz bound on the inverse. The event has probability $1/2$, and the expectation of its indicator times the left side equals $\E[KS]$ by exchangeability and conditional fairness. After arrival use $K_1=K_8$, $H_1\ne H_8$, an event of probability $1/4$. Now $H_1(S_1-S_8)\ge 2\xi/L_0-|d|$ there and the indicator-weighted expectation is $\E[HS]/2$. In each case a strictly positive constant remains for small enough fixed $\xi$, a contradiction.
\end{proof}
This argument uses both bounds on the change of scale. It leaves arbitrary monotone maps on unrestricted raw scores open.